\documentclass[11pt,a4paper]{article}
\newif\ifcomplete
\newif\ifproofextract
\ifdefined\ProofOnly\proofextracttrue\def\GapOnly{1}\fi
\ifdefined\GapOnly\completefalse\else\completetrue\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,longtable,enumitem,geometry,tikz}
\usepackage{fancyhdr,needspace}
\definecolor{ink}{HTML}{153451}
\definecolor{accent}{HTML}{00635F}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
  pdfauthor={Krystal Guo},
  pdftitle={A gap below Higman's bound and line covers of generalized quadrangles},
  bookmarksnumbered=true]{hyperref}
\newcommand\cA{{\mathcal A}}

\newcommand\cP{{\mathcal P}}

\newcommand\cR{{\mathcal R}}

\newcommand\fld{{\mathbb F}}

\newcommand\Zu{{\mathbf u}}

\newcommand\Zy{{\mathbf y}}

\newcommand\Zb{{\mathbf b}}

\newcommand\opk[1]{\mathop{\mathrm{#1}}\nolimits}

\newcommand\diff{\mathbin{\mkern-1.5mu\setminus\mkern-1.5mu}}

\newcommand\im{\opk{im}}

\newcommand\pmat[1]{\begin{pmatrix} #1 \end{pmatrix}}

\newcommand\one{{\bf1}}

\newcommand\grp[1]{\langle #1\rangle}

\DeclareMathOperator{\GQ}{GQ}

\newcommand{\codelink}{\url{https://doi.org/10.5281/zenodo.25986789}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\setlist{topsep=4pt,itemsep=2pt,parsep=2pt,leftmargin=*}
\ifcomplete\else\fi
\ifproofextract
\hypersetup{pdftitle={A gap below Higman's bound for generalized quadrangles}}
\title{\bfseries\color{ink}A gap below Higman's bound\\for generalized quadrangles}
\else\ifcomplete
\hypersetup{pdftitle={A gap below Higman's bound and the classification of small generalized quadrangles}}
\title{\bfseries\color{ink}A gap below Higman's bound and the\\classification of small generalized quadrangles}
\else
\title{\bfseries\color{ink}A gap below Higman's bound and\\line covers of generalized quadrangles}
\fi\fi
\author{Krystal Guo\thanks{Korteweg-de Vries Institute for Mathematics,
University of Amsterdam, Amsterdam, The Netherlands.
Email \protect\url{k.guo@uva.nl}.}}
\date{\small\ifproofextract Proof extract\else\ifcomplete\else Part I\fi\fi}
\begin{document}
\maketitle
\vspace{-1.7em}
\begin{abstract}
We prove that if a finite thick generalized quadrangle of order $(s,t)$
with $s\ge4$ does not attain Higman's bound $t\le s^2$, then
$t\le s^2-2s$. Equality holds for the Hermitian quadrangle $H(4,4)$
of order $(4,8)$. Divisibility leaves only the orders $(s,s^2-s)$ and
$(s,s^2-s-1)$ strictly between these bounds.
Swartz (arXiv:2612.45508) proved that there is no generalized
quadrangle of order $(s,s^2-s)$ for $s\ge3$, and we give a short new
proof. We show that there is none of order $(s,s^2-s-1)$ for $s\ge4$,
by counting intersections of ovoids.
\ifcomplete\else
In both arguments commuting projections give a basis indexed by
ovoids. For order $(s,s^2-s-1)$ three distinct ovoids through a point
meet in $(s-1)^2/(s+1)$ points, forcing $s=3$.
\fi
\ifproofextract
At order $(3,5)$ the ovoids recover the quadrangle from
a six-coordinate array over the field of four elements.
\fi
The bound and both nonexistence results have been verified in Lean.
\ifcomplete
With the aid of a computer, we also prove that $\mathrm{AS}(5)$,
$H(4,4)$ and $Q^-(5,4)$ are, up to isomorphism, the only generalized
quadrangles of orders $(4,6)$, $(4,8)$ and $(4,16)$, respectively.
Together with earlier results, this completes the classification
for $\min\{s,t\}\le4$.
For order $(5,5)$ we show, again with a computer, that $W(5)$ and its
dual $Q(4,5)$ are the only ones.
\fi
\ifproofextract\else
Each line of a generalized quadrangle gives a cover of a complete
multipartite graph. We show that the monodromy group of this cover is
primitive for every line when $t=s^2-2s$, and we determine the
generalized quadrangles where it is generalized dihedral of odd degree
for some line. It is open whether $t=s^2-2s$ can hold for $s\ge5$;
if it does, then all but $O(s^2)$ points fail a commutation property
that holds at every point of $H(4,4)$.
\fi
\end{abstract}
\ifproofextract\else
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.3em}}
\makeatother
\ifcomplete\small\else\renewcommand{\baselinestretch}{.95}\small\fi
\tableofcontents
\endgroup
\clearpage
\fi
\ifcomplete\part{Orders near Higman's bound}\fi
\section{Introduction}

How close can the second parameter of a finite generalized quadrangle come
to Higman's upper bound $t\le s^2$ without attaining it?
The quadrangle of order $(3,5)$ comes within four of the bound.
The Hermitian quadrangle of order $(4,8)$ comes within eight.
We prove that for $s\ge4$ the difference must be at least twice the
first parameter.

\begin{theorem}\label{thm:gap}
Let $\GQ(s,t)$ be a finite thick generalized quadrangle with $s\ge4$.
If $t<s^2$, then $t\le s^2-2s$.
\end{theorem}

Each line has $s+1$ points and each point lies on $t+1$ lines.
Thickness means $s,t\ge2$. Duality interchanges $s$ and $t$.
There is no assumption that $s\le t$ in Theorem~\ref{thm:gap}.
For the standard parameter restrictions and the examples above see
Payne and Thas~\cite[Sections 1.2 and 3.1]{PT}.

The proof of Payne and Thas~\cite[1.2.5]{PT} already isolates the
two possibilities in the open interval $s^2-2s<t<s^2$.
They are $t=s^2-s$ and $t=s^2-s-1$.
Plummer and Kova\v l~\cite{PK} excluded $(4,12)$.
Swartz~\cite[Theorem~1.1]{Swartz} proved that no quadrangle of order
$(s,s^2-s)$ exists for any $s\ge3$.
The next value passes the same divisibility test for every $s$.
It is here that we need a geometric argument.

\begin{theorem}\label{thm:family}
For every integer $s\ge4$ there is no finite generalized quadrangle of
order $(s,s^2-s-1)$ or of its dual order $(s^2-s-1,s)$.
\end{theorem}

This excludes $(4,11)$, $(5,19)$ and $(6,29)$, among others.
The order $(3,5)$ shows why the hypothesis $s\ge4$ is needed in both
theorems. The obstruction uses the lines of a quadrangle. It gives
no exclusion of nongeometric strongly regular graphs with the same
parameters.

\begin{proof}[Proof of Theorem~\ref{thm:gap} from Theorem~\ref{thm:family}]
Set $d=s+t$, $k=s^2-s-t$ and $F(X)=X^2(X^2-1)$.
Reducing first $t$ to $-s$ and then $s^2$ to $k$ modulo $d$ gives
\begin{equation}\label{eq:divisibility}
 d\mid st(s+1)(t+1)
 \quad\Longleftrightarrow\quad d\mid F(s)
 \quad\Longleftrightarrow\quad d\mid k(k-1).
\end{equation}
The Feit--Higman condition \cite[1.2.2]{PT} gives the first
divisibility. Thus
\begin{equation}\label{eq:level}
 m=\frac{k(k-1)}{d}=1+\frac{k^2-s^2}{d}
\end{equation}
is a nonnegative integer. It vanishes only at $k=0,1$, excluded
by Swartz's theorem and Theorem~\ref{thm:family}, respectively.
Hence $m\ge1$ and $|k|\ge s$. Since $t<s^2$ gives $k>-s$,
we have $k\ge s$, as required.
\end{proof}

\ifcomplete
\subsection{Small orders}

For $s=4$, Payne and Thas~\cite[Section~6.3]{PT} list six
possibilities with $t\ge4$. At the time, uniqueness was known
only at $t=4$ and existence was undecided at $t=11,12$.
The gap removes eleven and twelve. We can now give the full list
for five points on a line, and also settle the next equal order.

\begin{theorem}[computer-assisted]\label{main:class}
The table lists all finite thick generalized quadrangles with
$s=4$ or $(s,t)=(5,5)$ up to isomorphism. The two types in the
last row are dual and nonisomorphic.
\[
\begin{array}{cl@{\qquad}l}
\toprule
\text{Order} &\text{Isomorphism types}&\text{Reference}\\
\midrule
(4,2)&H(3,4)&\text{\cite[5.3.2(ii)]{PT} and duality}\\
(4,4)&W(4)&\text{Payne \cite[6.3.1]{PT}}\\
(4,6)&\mathrm{AS}(5)&\text{Theorem~\ref{m:final}}\\
(4,8)&H(4,4)&\text{Theorem~\ref{m:final}}\\
(4,16)&Q^-(5,4)&\text{Theorem~\ref{q:classical}}\\
(5,5)&W(5),\ Q(4,5)&\text{Theorem~\ref{f:class}}\\
\bottomrule
\end{array}
\]
\end{theorem}

Theorem~\ref{main:class} answers two questions of
Payne~\cite[Problem~4(i) and (iii)]{Payne}, who asked for all
quadrangles of orders $(5,5)$ and $(4,16)$.
Makhnev and Paduchikh~\cite{MP} stated uniqueness at $(4,16)$, but
their proof relies on a lemma from a preprint of
Inoue~\cite{Inoue12} that was withdrawn because of an error in the
proof of this lemma. Our proof is independent of both papers; see
Section~\ref{sec:small}.

Together with the classifications for $s=2,3$
\cite[5.2.3, 5.3.2 and 6.2.1--6.2.4]{PT} and duality, this
settles every order with $\min\{s,t\}\le4$. For $5=s\le t$,
divisibility and the gap leave $5,7,10,15,25$. We classify only
the first of these.

The proofs in Part~II start with two skew lines and two of
their common transversals. Call the first pair rows and the
second columns. Each pair determines the remaining lines in
the other direction. At $s=4$, if the extra rows meet the extra
columns in fewer than three points, completing one line at a
time forces the entire Ahrens--Szekeres quadrangle. At $(5,5)$
the comparison restricts how often two words in a line cover
can agree. Without a grid in either dual
geometry the $125$ words would split into triples and sets of six.
Appendix~\ref{sec:tests} gives the finite tests used in Part~II.
The proof of the gap and all other results proved in Part~I are
independent of those tests. The programs and the Lean proofs are
available at \codelink.
\fi

\subsection{Two ways to obtain ovoids}

An \emph{ovoid} is a set of points meeting each line once. To see
why ovoids arise here, suppose that each point $x$ acts on a
Euclidean space by an orthogonal projection $M_x$, with
$\sum_{x\in L}M_x=I$ on every line $L$. If the projections commute,
each common eigenvector chooses an ovoid. It chooses the points
where its eigenvalue is one.

We obtain such projections from the space $B$ of real functions
on points that sum to zero on every line. Swartz's residual space
$R_p$ consists of the functions in $B$ that vanish at $p$ and its
neighbours. Write $F_p$ for projection onto $R_p$. On the functions
vanishing on a line $\ell$ we have
\[
 \sum_{p\in\ell}F_p=\frac{s^2-t}{s}\,I .
\]
The scalar on the right tells us how to proceed.

At $t=s^2-s$ the scalar is one. The residual spaces on a line
are orthogonal. Adjoining the constant functions to $B$ gives
a product for which multiplication by each evaluation vector is
a projection. Its image consists precisely of the functions
vanishing on the neighbours of the point.

At $t=s^2-s-1$ the scalar is $1+1/s$. For example, at $(4,11)$
we have five spaces of dimension eleven in dimension $44$.
The projection sum determines a relation among the five from any
one of its entries. Thus any four spaces give a direct sum, and
projection between any two spaces scales lengths by $1/4$. The same argument works at general $s$, even
after adjoining the direction of evaluation at each point.
Each enlarged space $Q_p$ is closed under the Norton product on $B$.
Within $Q_p$ we shift the evaluations so that they sum to its identity
on every line. Two traces of multiplication show that each shifted
evaluation acts by projection.

In both cases multiplication preserves the space on which all
evaluations at the neighbours of a point vanish, using the shifted
evaluations in the second case. Thus the projection images are ideals, and the
projections commute (Lemma~\ref{alg:ovoid}). At the first order,
counting ovoids through two opposite points finishes the proof.
At the second order, we count the points in three ovoids.
Section~\ref{sec:family} also gives a second obstruction in terms of
common neighbours and explains the exceptional example at $s=3$.

\ifproofextract\else
\subsection{The arithmetic and geometry of equality}

Section~\ref{sec:parameters} describes all orders passing the
elementary parameter tests, up to duality. There are four monic
quadratic families $t=P(s)$. The two excluded orders are the
middle two. More generally the integer $m$ in \eqref{eq:level}
is bounded precisely on sequences with $s^2-t=O(s)$. For $m>1$
its level sets are given by generalized Pell equations.
Among nonnegative integers only $4$ and $9$ fail to occur as levels
of arithmetically feasible pairs.

The two remaining monic families have quite different geometry.
At $t=s^2$ all residual spaces vanish, which determines the number
of common neighbours of any triple. At $t=s^2-2s$ the residual
projections on a line sum to twice the identity on its vanishing
space. They commute in the Hermitian example at $s=4$. For
$s\ge5$, Theorem~\ref{alg:failures} shows that all but $O(s^2)$ of
the $(s+1)(st+1)$ points have a neighbour with a noncommuting
projection. At $(5,15)$ at least $401$ points and $2567$ unordered
pairs are involved.

Sections~\ref{sec:lines} and~\ref{sec:reflections} make this
test explicit using the matchings between lines meeting a fixed
line $\ell$. We use the cover of a complete multipartite graph introduced in
the companion paper~\cite[Theorem~2.1]{Guo}. Besides the projection
test, the cover gives two ways to study the geometry.
Recording the fibres met by each line skew to $\ell$ gives an
array of words. In Sections~\ref{sec:words} and~\ref{sec:arcs}
we use its agreements to recover subquadrangles, including grids.
Transport around a closed walk in the base permutes the points of
the initial fibre, called its sheets. These permutations form the
\emph{monodromy group}. The \emph{deck group} consists of the
automorphisms of the cover preserving each fibre setwise.

\begin{theorem}\label{thm:boundary}
Let $s\ge4$ and $t=s^2-2s$. At every line of a $\GQ(s,t)$ the deck
group is trivial and the monodromy group is primitive. It is doubly
transitive for even or prime $s$. For odd composite $s$ it is
doubly transitive or
a sheet stabilizer has two orbits of size $(s-1)/2$ on the other
sheets. At every line of the Hermitian quadrangle $H(4,4)$ the
monodromy group is $S_4$.
\end{theorem}

Using the classification of $\tfrac32$-transitive groups,
Proposition~\ref{g:rankthree} reduces the possible degrees in
rank three to $49$ and powers of three at least nine. Outside
$49$ and $81$ the action in rank three is determined by the degree.
We make no assumption on the automorphism group of the quadrangle.
In Section~\ref{sec:groups} we show that the denominator of
$(k+m)/(s-1)$ divides the size of every orbit of a sheet stabilizer
on the remaining sheets. If $0<k=o(s^{14/13})$, then every line has
primitive monodromy for all sufficiently large $s$
by Theorem~\ref{g:primitive}. This includes every fixed positive
level below $t=s^2$. Section~\ref{sec:dihedral} goes in the other
direction. We recover the entire quadrangle from the hypothesis
of generalized dihedral monodromy of odd degree at one line.
Section~\ref{sec:models} gives the actions of the classical examples
and completes the proof of Theorem~\ref{thm:boundary}.
\fi
\section{Projections at the points of a line}\label{sec:setup}

Throughout, all generalized quadrangles are finite and thick.
We use the notation of Payne and Thas~\cite[Sections~1.1 and~1.2]{PT}.
Write $\cP$ for the point set and $X$ for the point graph.
We write $x\sim y$ if $x,y$ are distinct collinear points, and say
that $x$ \emph{sees} $y$. Put $x^\perp=\{x\}\cup N_X(x)$.
Two distinct noncollinear points are \emph{opposite}.

A point off a line sees exactly one point on the line, its
\emph{projection}. In particular every triangle lies on a line.
The parameters of the point graph, in the order number of vertices,
degree, common neighbours of adjacent points and common neighbours of
opposite points, are
\begin{equation}\label{c:counts}
  \big((s+1)(st+1),\ s(t+1),\ s-1,\ t+1\big).
\end{equation}

\subsection{Evaluation vectors}

Following Swartz~\cite[Section~2]{Swartz}, let $B$ be the space of real
functions on $\cP$ that sum to zero on each line. This is the least
eigenspace of $X$, since the point by line incidence matrix $N$
satisfies $NN^\top=A(X)+(t+1)I$ and $B=\ker N^\top$.
We normalize the inner product so that evaluation at $p$ is represented
by a vector $e_p$ with value $-1$ on the neighbours of $p$. Put
\[
 \Delta=\frac{(s+1)(s+t)}s,\qquad
 \langle f,g\rangle=\frac1\Delta\sum_{y\in\cP} f(y)g(y),\qquad
 e_p(y)=
 \begin{cases}
 s & y=p,\\
 -1 & y\sim p,\\
 1/s & y\notin p^\perp .
 \end{cases}
\]
Unique projection gives $e_p\in B$. Each $f\in B$ has total sum zero,
and summing on the lines through $p$ gives
$\sum_{y\sim p}f(y)=-(t+1)f(p)$. Hence $\langle e_p,f\rangle=f(p)$.
Writing $u\otimes v$ for $f\mapsto\langle v,f\rangle u$, we have
\begin{equation}\label{eq:framevectors}
 \sum_{y\in\cP}e_y\otimes e_y=\Delta I_B,\qquad
 \sum_{y\in\ell}e_y=0\quad\text{for every line }\ell .
\end{equation}
Pairing with functions in $B$ proves both identities. Taking the
trace of the first gives $\dim B=s|\cP|/\Delta$. On a line $\ell$,
the Gram matrix of the $e_y$ is $(s+1)I-J$, of rank $s$.
Thus the space $U$ of functions in $B$ vanishing on $\ell$ has
codimension $s$.

Let $F_p$ be orthogonal projection onto the residual space
\[
 R_p=\{f\in B:f|_{p^\perp}=0\}.
\]
The following formula will serve for both exceptional orders.
\begin{equation}\label{eq:residual}
 (s+1)(I_B-F_p)=\sum_{y\in p^\perp} e_y\otimes e_y
                  -\frac ts\,e_p\otimes e_p .
\end{equation}
Indeed the right side vanishes on $R_p$. The space $R_p^\perp$
in $B$ is spanned by $e_p$ and the differences $e_y-e_z$ for $y,z$
on a common line through $p$, both different from $p$. This follows
from the line sums. The right side sends $e_p$ to $(s+1)e_p$ since
$\sum_{y\sim p}e_y=-(t+1)e_p$. On $p^\perp$ each difference has
only two nonzero entries, $s+1$ and $-(s+1)$, so it too is multiplied
by $s+1$.

\begin{lemma}\label{prop:resolution}
Put $b_{px}=F_p e_x$ and $\mu=(s^2-t)/s^2$. For opposite $p,x$,
\begin{align}
 b_{px}&=e_x+\frac{t}{s^2}e_p+\frac1s\sum_{y\in p^\perp\cap x^\perp} e_y,
       \label{eq:opposite}\\
 b_{px}-b_{xp}&=\mu(e_x-e_p),\qquad
 \|b_{px}\|^2=\mu(s-1/s). \label{eq:swap-b}
\end{align}
On a line $\ell$ we have
\begin{equation}\label{eq:sumF}
 \sum_{p\in\ell} F_p|_U=\frac{s^2-t}{s}I_U,\qquad
 \dim R_p=\frac{(s-1)t(s^2-t)}{s+t}.
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{eq:residual} to $e_x$ and use
$\sum_{y\in p^\perp}e_y=-t e_p$. Interchanging $p,x$ cancels
the sum in \eqref{eq:opposite}. Evaluating the difference at $x$
gives the squared norm since $b_{xp}(x)=0$.

For $f\in U$, sum \eqref{eq:residual} over $p\in\ell$.
Each point outside $\ell$ occurs once, so the right side gives
$\Delta f$ by \eqref{eq:framevectors}. Finally
$\Delta\dim R_p=\sum_x\|b_{px}\|^2$ by taking a trace.
Only the $s^2t$ points opposite $p$ contribute.
\end{proof}

For the dimension calculation see also Levstein and
Maldonado~\cite[p.~65]{LM} and the line extension argument in
\cite[Section~3.1]{Guo}. In particular $R_p=0$ at $t=s^2$.

\subsection{A multiplication operator}

For $f,g\in B$ let $f*g$ be $s$ times the projection of their
entrywise product onto $B$, a scaled Norton product~\cite{Huang}.
Write $L_f g=f*g$. In evaluation coordinates,
\begin{equation}\label{eq:product}
 L_f=\frac{s}{\Delta}\sum_{y\in\cP} f(y)\,e_y\otimes e_y,\qquad
 \langle f*g,h\rangle=\frac{s}{\Delta}\sum_{y\in\cP}f(y)g(y)h(y).
\end{equation}
In particular $L_f$ is self-adjoint, and the three factors in the
second formula are interchangeable.

\begin{proposition}\label{ev:operator}
Write $E_p=e_p\otimes e_p/s$ for projection onto $\mathbb Re_p$.
Put
\[
 \alpha=\frac{s^2-t}{s+1},\qquad H_p=F_p+\alpha E_p,\qquad
 \gamma=\frac{s(s+1)}{s+t}.
\]
Then
\begin{equation}\label{eq:operator}
 I_B-L_{e_p}=\gamma(I_B-H_p),\qquad
 \sum_{p\in\ell}H_p=\frac{s^2-t}{s}I_B.
\end{equation}
At $t=s^2$ the product vanishes identically. At $t=s^2-s-1$
each $H_p$ is an orthogonal projection.
\end{proposition}
\begin{proof}
The function $1-se_p$ is supported on $p^\perp$. Substituting its
values in \eqref{eq:product} and using \eqref{eq:residual} gives
\[
 I_B-L_{e_p}=\frac{s+1}{\Delta}
 \left(\sum_{y\in p^\perp}e_y\otimes e_y-s e_p\otimes e_p\right)
 =\gamma(I_B-H_p).
\]
Sum over a line and use $\sum_{p\in\ell}e_p=0$.
At $t=s^2$ we have $H_p=0$, $\gamma=1$ and the $e_p$ span $B$.
At the other order $\alpha=1$ and $E_pF_p=0$.
\end{proof}

Here is the trace calculation we will use on several spaces.
If $W\subseteq B$ is closed under $*$, let $u_y$ denote the
orthogonal projection of $e_y$ onto $W$. Compressing
\eqref{eq:product} and taking the trace gives, for $f,g\in W$,
\begin{equation}\label{eq:trace}
 \operatorname{tr}_W(L_f L_g)
 =\frac{s}{\Delta}\sum_y f(y)\langle u_y*u_y,g\rangle .
\end{equation}
On $B$ the $e_y$ have equal norms, and \eqref{eq:operator} gives
$e_y*e_y=\rho e_y$ with $\rho=(s-1)(s^2-t)/(s+t)$. Thus
\begin{equation}\label{eq:global-trace}
 \operatorname{tr}_B L_f=0,\qquad
 \operatorname{tr}_B(L_f L_g)=s\rho\langle f,g\rangle .
\end{equation}

A \emph{triad} consists of three pairwise opposite points. The
common neighbours of its three points are its \emph{centres}.
We can read their number from the residual projections. Put
\[
  \delta=s^2-t,\qquad a_p=\frac{\mathbf1+e_p}{s+1}.
\]
Thus $a_p$ has line sum one. Its values at $p$, the neighbours of
$p$ and the points opposite $p$ are $1,0,1/s$, respectively.

\begin{corollary}\label{ev:triple}
For opposite $p,x$, give $p,x$ weight $\delta$, their neighbours
weight zero, and each point $y$ opposite both weight $s+1$ minus
the number of centres of $p,x,y$. The resulting function satisfies
\begin{equation}\label{eq:weights}
 w_{px}=\delta a_p+\frac{s^2}{s+1}b_{px},
 \qquad \sum_{y\in L} w_{px}(y)=\delta\quad\text{on every line }L .
\end{equation}
In a $\GQ(s,s^2)$ the number $N(e)$ of common neighbours of
three distinct points inducing $e$ edges is
\[
 N(0)=s+1,\qquad N(1)=1,\qquad N(2)=0,\qquad N(3)=s-2.
\]
\end{corollary}
\begin{proof}
By \eqref{eq:opposite} the right side of the first identity is
\[
 \frac{\delta}{s+1}\mathbf1+
 \frac{s}{s+1}\left(s(e_p+e_x)+
                   \sum_{z\in p^\perp\cap x^\perp} e_z\right).
\]
It has line sum $\delta$. On $p^\perp$ it agrees with $\delta a_p$
since $b_{px}\in R_p$, and similarly at $x$ by symmetry. At $y$
opposite both, the sum in parentheses over the $t+1$ common
neighbours contributes $(t+1)/s-(1+1/s)h$ if the triad has $h$
centres. The whole expression is $s+1-h$.

At $t=s^2$ both terms in \eqref{eq:weights} vanish, giving $N(0)$.
For one or two edges, project the third point onto the line of
an edge. Only in the first case does it project to a common
neighbour. For three edges, count on their line.
\end{proof}

Thus the matrix $(w_{px}(y))_{x,y}$ on the points opposite $p$
is positive semidefinite. In fact it is
\[
 \frac{\delta}{s}J+
 \frac{s^2}{s+1}\big(\langle b_{px},b_{py}\rangle\big)_{x,y}
 =\frac{\delta}{s}J+s(s+t)F_p ,
\]
where on the right $F_p$ projects onto $R_p$ in the coordinates
off $p^\perp$. Indeed $b_{px}(y)=\langle b_{px},b_{py}\rangle$
and the evaluation frame \eqref{eq:framevectors} restricted to
$R_p$ still has frame constant $\Delta$.

\subsection{Adjoining the constants}\label{sec:unit}

Suppose $t<s^2$. The space $\cA=\mathbb R\mathbf1\oplus B$ consists
of all functions with constant line sum. Take
\[
 (a\mathbf1+f,b\mathbf1+g)=(s+1)(ab+\langle f,g\rangle)
 \qquad(f,g\in B).
\]
Now $a_p$ represents evaluation, so $(a_p,a_x)=a_p(x)$.
The regular simplex on each line has become an orthonormal set
with sum $\mathbf1$. We make its members idempotents.
Extend $F_p$ by zero on the constants.

\begin{proposition}\label{alg:unit}
There is a commutative product $\circ$ on $\cA$ with identity
$\mathbf1$ and self-adjoint multiplications $T_u v=u\circ v$, given by
\begin{equation}\label{eq:unit}
 T_{a_p} v=(a_p,v)a_p+\lambda F_p v,\qquad
             \lambda=\frac{s}{s^2-t}.
\end{equation}
For $f,g\in B$,
\[
 f\circ g=\langle f,g\rangle\mathbf1+\frac{s+t}{s^2-t}\,f*g .
\]
For opposite $p,x$ the weights of Corollary~\ref{ev:triple} give
the product of the evaluations,
\begin{equation}\label{eq:pair-product}
                  s\delta\, (a_p\circ a_x)=w_{px}.
\end{equation}
\end{proposition}
\begin{proof}
Define the product on $B$ by the formula for $f\circ g$ above
and extend it by taking $\mathbf1$ as the identity.
Symmetry of $(u\circ v,w)$ in the three variables follows from
\eqref{eq:product} on $B$, and from the coefficient of $\mathbf1$
when one factor is constant. On $B$, \eqref{eq:operator} gives
\[
 \frac{s+t}{s^2-t}\,L_{e_p}
  =-I_B+e_p\otimes e_p+(s+1)\lambda F_p.
\]
This gives \eqref{eq:unit} on $B$, and both sides send $\mathbf1$
to $a_p$. For opposite points use $a_x(p)=1/s$ and
$F_pa_x=b_{px}/(s+1)$ in \eqref{eq:unit}.
\end{proof}

For $f\in B$ we also have
\begin{equation}\label{eq:unital-trace}
 \operatorname{tr}_{\cA} T_f=0,\qquad
 \operatorname{tr}_{\cA} T_f^2=(\lambda s(s-1)-s+2)(f,f).
\end{equation}
Indeed on $\mathbb R\mathbf1\oplus B$ the off-diagonal blocks
of $T_f$ send $\mathbf1$ to $f$ and act by the adjoint map in the
opposite direction. By \eqref{eq:global-trace} the second trace is
\[
 2\langle f,f\rangle+
 \left(\frac{s+t}{s^2-t}\right)^2s\rho\langle f,f\rangle .
\]
This gives the formula since $(f,f)=(s+1)\langle f,f\rangle$.

\subsection{When evaluation acts by projection}

In each exceptional order we will find a space in which the points
act by orthogonal projections. The following lemma turns the ranks
of these projections into counts of ovoids. It works for any
nonempty finite point set covered by lines, with $z\sim x$ when $z\ne x$
and they share a line.

\begin{lemma}\label{alg:ovoid}
Let $V$ be a finite-dimensional real inner product space with a
commutative product, identity $u$ and self-adjoint multiplications.
Let $h_x$ span $V$ and sum to $u$ on every line.
Suppose multiplication by each $h_x$ is an orthogonal projection
$M_x$ and
\begin{equation}\label{eq:ideal}
 \langle h_z,v\rangle=0\ \text{for all }z\sim x
 \quad\Longrightarrow\quad M_xv=v .
\end{equation}
Then the images of the $M_x$ are ideals and the projections commute.

Call an ovoid $O$ represented if some $v_O\in V$ satisfies
$\langle h_x,v_O\rangle=\mathbf1_O(x)$ for every $x$.
The represented ovoids index an orthogonal basis of coordinate
units $u_O=v_O/\|v_O\|^2$ in which multiplication is coordinatewise
and
\[
              u=\sum_O u_O,\qquad h_x=\sum_{O\ni x}u_O .
\]
In particular $\operatorname{rank}M_x$ counts the represented
ovoids through $x$. For $c>0$ we have
\[
 \operatorname{rank}M_x=c\langle u,h_x\rangle\quad\text{for all }x
 \quad\Longleftrightarrow\quad
 \|v_O\|^2=c\quad\text{for all represented }O .
\]
Under either condition $v_O=c u_O$ and
\begin{equation}\label{eq:joint-count}
 \#\{O\text{ represented}:x,y\in O\}
   =\operatorname{tr}(M_xM_y)=c\langle h_x,h_y\rangle .
\end{equation}
\end{lemma}
\begin{proof}
On a line the projections sum to the identity, so their images
are mutually orthogonal. Indeed a vector in one image already
accounts for its whole squared norm in the sum of squared
projection lengths. Thus for $v\in\im M_x$, $w\in V$ and $z\sim x$,
\[
 \langle h_z,vw\rangle=\langle M_zv,w\rangle=0 .
\]
By \eqref{eq:ideal}, every multiplication preserves $\im M_x$,
and by self-adjointness also its orthogonal complement.
This proves the ideal and commutation assertions.

Decompose $u$ into its projections onto the simultaneous
eigenspaces. Each eigenspace selects an ovoid $O$, since its
eigenvalues are zero or one and sum to one on every line.
Write $u_O$ for the corresponding component of $u$. As
$h_x=M_xu$, its component there is $\mathbf1_O(x)u_O$.
The $h_x$ span $V$, so $u_O$ spans the entire eigenspace
and $u_O/\|u_O\|^2$ represents $O$. Conversely, for a represented
ovoid, \eqref{eq:ideal} puts $v_O$ in each image on $O$.
Orthogonality on a line puts it in the kernel at every other
point. This gives exactly the asserted basis and expansions.

Write $L_v$ for multiplication by $v$. On the generators,
$L_{u_O}h_x=M_xu_O=\mathbf1_O(x)u_O$. This is precisely the
component of $h_x$ on $\mathbb R u_O$. Thus $L_{u_O}$ projects
onto this axis and the product is coordinatewise.

There are two ways to test the linear identity
$\operatorname{tr}L_v=c\langle u,v\rangle$. On the spanning
vectors $h_x$ it is the rank condition. On the basis vectors
$u_O$ it reads $1=c\|u_O\|^2$, or $\|v_O\|^2=c$.
Now $M_xM_y$ selects the common coordinates, and each contributes
$1/c$ to $\langle h_x,h_y\rangle$. This proves \eqref{eq:joint-count}.
\end{proof}

\subsection{The first exceptional order}

\begin{proposition}[Swartz {\cite[Theorem~1.1]{Swartz}}]\label{prop:swartz}
There is no $\GQ(s,s^2-s)$ for $s\ge3$.
\end{proposition}
\begin{proof}
Here $\lambda=1$. Multiplication by $a_p$ projects onto
$\mathbb R a_p\oplus R_p$, exactly the functions in $\cA$ vanishing
on the neighbours of $p$. Indeed for such a function $f$ the
common line sum is $f(p)$, so $f-f(p)a_p$ belongs to $R_p$.

Apply Lemma~\ref{alg:ovoid} with $h_p=a_p$ and $u=\mathbf1$.
Every ovoid is represented by its indicator, and the indicators
all have the same norm since each ovoid has $|\cP|/(s+1)$ points.
As $(\mathbf1,a_p)=1$, their common squared norm is the rank
$r=1+\dim R_p=1+(s-1)^2$.
Hence for opposite $p,x$ the number of ovoids on both is
\[
                    r(a_p,a_x)=\frac{1+(s-1)^2}{s}.
\]
Thus $s\mid2$.
\end{proof}

In these coordinates $a_p\circ a_x$ is the sum of the coordinate
units belonging to both points. Thus at the first exceptional
order $w_{px}(y)/s^2$ is the fraction of the $r$ ovoids through
$p$ that also contain $x,y$.

The ovoid coordinates also give the angles between residual spaces.
Let $A_p$ be the set of ovoids through $p$. Then $R_p$ consists
of the coefficient vectors supported on $A_p$ with sum zero. For opposite $p,x$ put $C=A_p\cap A_x$.
The common zero-sum space on $C$ has dimension
$|C|-1=r/s-1=s-3+2/s$. On the remaining directions $F_x$ kills
the zero-sum space on $A_p\setminus C$ and sends
\[
 \mathbf1_C-\tfrac1s\mathbf1_{A_p}
 \ \longmapsto\ (1-\tfrac1s)(\mathbf1_C-\tfrac1s\mathbf1_{A_x})
\]
by subtracting the mean on $A_x$. Hence $F_pF_xF_p$ on $R_p$ has
just one eigenvalue strictly between zero and one, namely $(1-1/s)^2$.
\section{The second exceptional order}\label{sec:family}

Now suppose that $s\ge3$ and
\[
 t=s^2-s-1,\qquad r=t+1=s(s-1),\qquad
 |\cP|=(s^2-1)^2=r\Delta .
\]
The residual projections at a line now sum to $(1+1/s)I_U$. The same
scalar occurs in the regular simplex formed by the $e_p$ on the line.
We use this coincidence to add one dimension at each point.
Put
\[
 Q_p=\mathbb R e_p\oplus R_p,\qquad P_p=F_p+\frac1s e_p\otimes e_p.
\]
Thus $P_p$ projects onto the functions in $B$ constant on the
neighbours of $p$. In fact this constant must be $-f(p)/s$, so
$f-f(p)e_p/s$ vanishes on $p^\perp$. Our dimensions are now
\[
 \dim R_p=t,\qquad \dim U=st,\qquad \dim Q_p=t+1,\qquad \dim B=s(t+1).
\]

\subsection{The angle and the local identity}

The relation $\sum_{i\in\ell}e_i=0$ extends to the spaces $Q_i$.
We can prescribe one entry of a relation and recover all the others.

\begin{lemma}\label{lem:angle}
Let $p\in\ell$. Each $v_p\in Q_p$ extends uniquely to a relation
\[
 \sum_{i\in\ell}v_i=0,\qquad v_i\in Q_i .
\]
Its other entries are $v_q=-sP_q v_p$. In particular for $q\ne p$
on $\ell$,
\[
 P_pP_qP_p=P_p/s^2,\qquad F_pF_qF_p=F_p/s^2 .
\]
\end{lemma}
\begin{proof}
The only input is $\sum_{i\in\ell}P_i=(1+1/s)I_B$ from
Proposition~\ref{ev:operator}. It gives the proposed extension
since $\sum_{q\ne p}P_qv_p=v_p/s$.
Conversely, in any relation, for each $p$ we have
\[
 \sum_{q\ne p}\|v_q+sP_qv_p\|^2
   =\sum_{i\in\ell}\|v_i\|^2-(s+1)\|v_p\|^2 .
\]
Indeed the cross terms sum to $-2s\|v_p\|^2$ and the last
squares to $s\|v_p\|^2$. Summing over $p$ gives zero, so every
square vanishes. Reading the relation from $q$ gives
$v_p=-sP_pv_q$, proving the first formula. Restrict to $U$ for
the second.
\end{proof}

Thus any $s$ of the spaces sum directly to $B$. They span by
the projection sum and the extension formula, and a relation with
one entry zero vanishes. The maps $-sP_q:Q_p\to Q_q$ are
isometries. Going through a third point gives the same map,
since all three entries belong to the same relation.

\begin{lemma}\label{lem:point}
For every $p$,
\begin{equation}\label{eq:point}
 L_{e_p}=\frac{sP_p-I_B}{s-1}.
\end{equation}
The space $Q_p$ is closed under $*$ and has identity element $e_p$.
\end{lemma}
\begin{proof}
Here $\alpha=1$ in Proposition~\ref{ev:operator}, so $H_p=P_p$ and
$\gamma=s/(s-1)$. This proves \eqref{eq:point} and the identity action
on $Q_p$.
For $f,g\in Q_p$ and $q\sim p$, Lemma~\ref{lem:angle} gives
\[
 (f*g)(q)=\langle L_{e_q} f,g\rangle=-\frac1s\langle f,g\rangle .
\]
This value is independent of the neighbour $q$, proving closure.
\end{proof}

\subsection{Evaluations that sum to the identity}

We seek a second application of Lemma~\ref{alg:ovoid}.
For an ovoid $O$ through $p$, the function $f$ equal to $1$ on $O$
and $-1/s$ elsewhere belongs to $Q_p$. We can recover membership in $O$ by
the linear functional
\[
 f\longmapsto \frac{s f(y)+f(p)}{s+1}.
\]
We will prove that $Q_p$ has a basis of functions of this form.

Fix $p$, write $e=e_p$, and for every point $y$ put
\begin{equation}\label{eq:h}
 q_y=P_pe_y,\qquad h_y=h_{py}=\frac{s q_y+e}{s+1}.
\end{equation}
We have $h_p=e$ and $h_y=0$ for $y\sim p$.
For $f\in Q_p$ and any line $L$ we have
\begin{equation}\label{eq:shifted}
 \langle h_y,f\rangle=\frac{s f(y)+f(p)}{s+1},
 \qquad \sum_{y\in L}h_y=e .
\end{equation}
The shift also has a global meaning. It keeps the balanced part
of the product of two evaluations. Indeed \eqref{eq:unit} gives
\[
 h_{py}=a_p(y)e_p+\frac{s}{s+1}b_{py}
       =(s+1)(a_p\circ a_y)-a_p(y)\mathbf1.
\]
Equivalently $(s+1)h_{py}=e_p+e_y+(s-1)e_p*e_y$ by
\eqref{eq:point}. Thus $h_{py}=h_{yp}$ lies in $Q_p\cap Q_y$.

Write $M_y=L_{h_y}|_{Q_p}$. The shift has a simple effect on
the angle between $Q_p$ and $Q_y$.

\begin{lemma}\label{lem:idempotent}
On $Q_p$,
\begin{equation}\label{eq:compression}
 M_y=\frac{s^2P_pP_yP_p-I_{Q_p}}{s^2-1}.
\end{equation}
Both $q_y$ and $h_y$ act as the identity on $Q_p\cap Q_y$.
In particular $q_y*h_y=h_y*h_y=h_y$.
\end{lemma}
\begin{proof}
For $u\in Q_p$, multiplication by $u$ preserves $Q_p$ by closure
and commutes with $P_p$ by self-adjointness. Thus
\[
 q_y*u=L_u P_p e_y=P_p L_{e_y}u .
\]
This equals $u$ on the intersection, as does $h_y*u$. Substituting
\eqref{eq:point} gives \eqref{eq:compression}. Finally $h_y$ itself
lies in the intersection.
\end{proof}

Take $x$ opposite $p$ and put $h=h_x$. Since $\delta=s+1$,
\eqref{eq:pair-product} gives $\mathbf1+s h=w_{px}$.
In particular $h(p)=h(x)=1$. Thus \eqref{eq:shifted} gives
\begin{equation}\label{eq:values}
 (s+1)\langle h,h_y\rangle=1+s h(y)=w_{px}(y),\qquad
 \|h\|^2=1 .
\end{equation}

\subsection{One trace calculation on two spaces}

\begin{lemma}\label{lem:traces}
For $f,g\in B$ we have $\operatorname{tr}_B L_f=0$ and
$\operatorname{tr}_B(L_fL_g)=s\langle f,g\rangle$.
For $f,g\in Q_p$,
\[
 \operatorname{tr}_{Q_p}(L_fL_g)=(s-1)\langle f,g\rangle .
\]
\end{lemma}
\begin{proof}
Here $\rho=1$ in \eqref{eq:global-trace}. On $Q_p$ the projected
evaluations in \eqref{eq:trace} are the $q_y$.
Multiply $(s+1)h_y=sq_y+e$ by $q_y$. Since $q_y*h_y=h_y$
by Lemma~\ref{lem:idempotent}, we obtain
\[
 q_y*q_y=\frac{s-1}{s}q_y+\frac1s e .
\]
The constant term disappears in \eqref{eq:trace}. Now
$\langle q_y,g\rangle=g(y)$ gives the second trace form.
\end{proof}

\begin{proposition}\label{prop:projection}
For $x$ opposite $p$, the restriction of $L_{h_{px}}$ to $Q_p$
is the orthogonal projection onto $Q_p\cap Q_x$, of rank $s-1$.
\end{proposition}
\begin{proof}
Put $T=L_{h_{px}}$ and $j=\dim(Q_p\cap Q_x)$.
Since $\|h_{px}\|^2=h_{px}(p)=h_{px}(x)=1$, the traces are
\[
\begin{array}{c|ccc}
 &B& Q_p\ \text{or}\ Q_x & Q_p\cap Q_x\\ \hline
 T &0 &s-1 & j\\
 T^2 &s &s-1 & j
\end{array}
\]
For the middle column use Lemma~\ref{lem:traces} with the identity
element of the respective space. The last column follows from
Lemma~\ref{lem:idempotent}.

On $Q_p+Q_x$ both traces are $2(s-1)-j$ by additivity on invariant
subspaces. Indeed the sum map from $Q_p\oplus Q_x$ has kernel a
copy of the intersection. Since $T$ is self-adjoint,
\[
 j\le s-1,\qquad 2(s-1)-j\le s.
\]
Equality in the second inequality would make $T$ zero on the
orthogonal complement of the sum, giving $\operatorname{tr}_B T=s$.
Thus $j=s-1$. Equality in the first inequality makes $T$ zero on
the complement of the intersection in $Q_p$, as required.
\end{proof}

\subsection{Why the projections commute}

We now know all the angles. For every $y$, $M_y$ projects onto
$Q_p\cap Q_y$. Indeed $M_p=I$ and if $y\sim p$ then $M_y=0$
and $Q_p\cap Q_y=0$ by Lemma~\ref{lem:angle}. Thus
\eqref{eq:compression} says that every principal angle between
$Q_p,Q_y$ has cosine $1$ or $1/s$.

\begin{lemma}\label{lem:commute}
Each image of $M_x$ is an ideal of $Q_p$. In particular the
projections commute in pairs.
\end{lemma}
\begin{proof}
The $h_y$ sum to the identity on every line and span $Q_p$ by
\eqref{eq:h}, since $h_p=e$ and the $e_y$ span $B$.
If $v\in Q_p$ and $\langle h_z,v\rangle=0$ for every $z\sim x$,
then $v(z)=-v(p)/s$ on the neighbours of $x$. Hence $v\in Q_x$,
so $M_xv=v$. This verifies \eqref{eq:ideal} and proves the claim
by Lemma~\ref{alg:ovoid}.
\end{proof}

\subsection{The ovoids through a point}

The common eigenvectors of Lemma~\ref{lem:commute} are exactly the
functions anticipated in \eqref{eq:shifted}, up to scale.

\begin{proposition}\label{ov:local}
At $t=s^2-s-1$ exactly $r=s(s-1)$ ovoids pass through each point
$p$. For such an ovoid $O$ put
\[
 u_O=\frac{(s+1)\mathbf1_O-\mathbf1}{s(s-1)} .
\]
These vectors form an orthogonal basis of $Q_p$ in which the product
is coordinatewise multiplication. In this basis $h_y$ is the indicator
of the ovoids through both $p$ and $y$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{alg:ovoid} with $u=e_p$.
Every represented ovoid contains $p$ since $M_p=I$.
Conversely, for any ovoid $O$ through $p$ the function
\[
                   v_O=\frac{(s+1)\mathbf1_O-\mathbf1}{s}
\]
belongs to $Q_p$ and represents $O$ by \eqref{eq:shifted}.
The trace form in Lemma~\ref{lem:traces}, with one factor $e_p$,
gives $\operatorname{rank}M_y=(s-1)\langle e_p,h_y\rangle$.
Thus $u_O=v_O/(s-1)$, and the number of these coordinate units
is $\operatorname{rank}M_p=s(s-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
Let $O_1,O_2,O_3$ be distinct ovoids that meet pairwise.
At a point of $O_i\cap O_j$, Proposition~\ref{ov:local} gives
\[
 \langle u_{O_i},u_{O_j}\rangle=0,\qquad u_{O_i}*u_{O_j}=0 .
\]
The first equality says that the pointwise product has mean zero.
Pair the second with the third vector in \eqref{eq:product}.
The pointwise triple product also has mean zero. Expanding the
three indicators about their means now gives
\[
 |O_1\cap O_2\cap O_3|
   =\frac{|\cP|}{(s+1)^3}
   =\frac{(s-1)^2}{s+1}.
\]
Such a triple exists since $r\ge3$ ovoids pass through any point.
Consequently $s+1$ divides $4$, so $s=3$. Duality gives the
second assertion.
\end{proof}

\subsection{The global algebra and the array}

\begin{corollary}\label{ov:global}
The ovoids split into $r$ parallel classes, each partitioning $\cP$
into $s+1$ parts. The spaces of mean-zero functions constant on the
parts of each class are mutually orthogonal ideals with direct sum $B$.
For any points $p,y$, the map
\[
 U_{yp}=(s+1)M_y-sP_y\big|_{Q_p}:Q_p\longrightarrow Q_y
\]
is an isometric algebra isomorphism. Here $M_y$ is the projection
in $Q_p$ onto $Q_p\cap Q_y$. These maps satisfy
$U_{zy}U_{yp}=U_{zp}$.

Recording the part containing a point in each class gives an
orthogonal array of strength three. Two distinct points
agree in zero positions if collinear and in $s-1$ positions otherwise.
\end{corollary}
\begin{proof}
If distinct ovoids meet, their vectors are orthogonal and have
product zero by Proposition~\ref{ov:local} at a common point. For
disjoint ovoids the inner product is $-1/(s(s-1))$, by the two
indicator means and $|\cP|=s(s-1)\Delta$. For $y\notin O$,
\[
 -\frac1{s(s-1)}=u_O(y)=
 \sum_{O'\ni y}\langle u_O,u_{O'}\rangle.
\]
Thus exactly one ovoid through $y$ misses $O$. It follows that the
ovoids missing $O$ partition its complement. Disjointness together
with equality is therefore an equivalence relation, and the number
of classes is the number of ovoids through a point.

For each class its $s+1$ centred indicators span the stated
$s$-dimensional space. Different classes are orthogonal and
annihilate each other, since any two of their ovoids meet. Together they span $B$ since every evaluation
$e_p=\sum_{O\ni p}u_O$ lies in their sum. Within one class
multiplication takes the entrywise product, subtracts its mean
and scales by $s$. Indeed every line samples each part once, so
subtracting the mean gives a balanced function. This proves the
decomposition into ideals.

Fix a class and let $O,W$ be its members through $p,y$, respectively.
The only coordinate unit at $y$ in this class is $u_W$. Thus
\[
  P_y u_O
   =\frac{\langle u_O,u_W\rangle}{\|u_W\|^2}\,u_W
   =\begin{cases}u_W & O=W,\\ -u_W/s & O\ne W.\end{cases}
\]
Since $M_yu_O$ is $u_O$ or zero in the same two cases, $U_{yp}$
sends $u_O$ to $u_W$. Matching classes preserves the product and
the inner product and is independent of the intermediate point.

Ovoids from three different classes meet pairwise, so the triple
count in the proof of Theorem~\ref{thm:family} gives strength three.
The number of agreements at $p,y$ is the rank of $M_y$ by
Proposition~\ref{ov:local}. This is zero for neighbours and $s-1$
for opposites by Proposition~\ref{prop:projection}.
\end{proof}

We can now see the relation of Lemma~\ref{lem:angle} in each ideal.
On a line $\ell$ let $O_i$ be the member of a fixed class through
$i\in\ell$. These exhaust the class, so $\sum_{i\in\ell}u_{O_i}=0$.
For $p\ne q$ on $\ell$ we have $M_q=0$, so $U_{qp}=-sP_q|_{Q_p}$
is exactly the isometry of that lemma.

\subsection{The six-coordinate model}

For $s=3$ the array has $64$ rows of length six on four symbols.
The two agreement numbers already determine it.

\begin{proposition}\label{ov:hex}
Let $\mathcal C$ be a set of $64$ words of length six on four
symbols in which distinct words agree in zero or two positions.
Up to permuting positions and relabelling the symbols in each,
$\mathcal C$ is the code
\begin{equation}\label{eq:hexacode}
 (x,y,z,\ x+y+z,\ x+\omega y+\omega^2z,\ x+\omega^2y+\omega z),
 \qquad x,y,z\in\mathbb F_4,
\end{equation}
where $\omega^2+\omega+1=0$. Take as lines the sets of four words using
all four symbols in each position. This gives a generalized
quadrangle of order $(3,5)$, and every quadrangle of this order
arises in this way.
\end{proposition}
\begin{proof}
Every three positions determine the word, so projecting onto
either half gives a bijection. Label each alphabet by $\mathbb F_2^2$
with one word zero, and write the words as $(v,\phi(v))$.
The parity of the weight of a triple of pairs is the quadratic form
\[
 Q(v)=\sum_{i=1}^3(a_i^2+a_i b_i+b_i^2),\qquad
 v=((a_i,b_i))_{i=1}^3 .
\]
All distances are even, so $Q(\phi(v)+\phi(w))=Q(v+w)$.
Taking $w=0$ and polarizing shows that $\phi$ preserves the
nondegenerate polar form. Thus $\phi$ is linear. Indeed
$\phi(v+w)$ and $\phi(v)+\phi(w)$ have the same pairing with
every $\phi(z)$.

Write the first three entries as $x,y,z$. In any further entry
the three coefficient matrices are invertible, since any three
positions determine the word. By changing bases in the first
three and last two positions, make the fourth entry $x+y+z$
and the last two of the form $x+Ay+Bz$. Each of $I,A,B$ differs
invertibly from the other two, again by using three positions.
The only elements of $\mathrm{GL}_2(2)$ without nonzero fixed
vectors are the two $3$-cycles. Identify them with multiplication
by $\omega,\omega^2$ on $\mathbb F_4$. The last two entries are
distinct, giving \eqref{eq:hexacode}.

Conversely the displayed map between triples is unitary for the
Hermitian form over $\mathbb F_4$, as its three rows are orthonormal.
It preserves the parity of the weight since $a\bar a=1$ for
$a\ne0$. Both the matrix and its inverse have no zero entries,
so a triple of weight one corresponds to a triple of weight three.
Hence every nonzero word has weight four or six. Counting zeros
gives $6\cdot16=6+2\cdot45$, leaving $18$ words of weight six.

Join two words when they disagree everywhere. Each adjacent pair
lies on a unique affine $\mathbb F_4$-line in the code, with
direction of weight six. Take all these lines. Each point lies on
$18/3=6$ of them. A line uses all four symbols in each position,
so an exterior word has six agreements in total with the words on
the line. Each contributes zero or two, hence exactly one contributes
zero. This is the projection axiom. It also implies that the
four-cliques are exactly the lines. Finally Corollary~\ref{ov:global}
recovers this same adjacency from any quadrangle of order $(3,5)$.
\end{proof}

\subsection{A second obstruction from the centres of triads}

Fix $x$ opposite $p$ and put $h=h_x$. The inner products
$\langle h,h_y\rangle$ have two interpretations. By the
common count \eqref{eq:joint-count} and the weight formula
\eqref{eq:values},
\begin{equation}\label{eq:pairtrace}
 (s-1)\langle h,h_y\rangle=\operatorname{tr}(M_xM_y),
 \qquad (s+1)\langle h,h_y\rangle=w_{px}(y).
\end{equation}
The first integer counts ovoids through $p,x,y$. Its integrality
also follows directly from commutation of the two projections.
The second integer is a count in the point graph. For example,
at a third point opposite both,
\begin{equation}\label{eq:centres}
 h(y)=1-\frac{|p^\perp\cap x^\perp\cap y^\perp|}{s}.
\end{equation}
Taking the difference in \eqref{eq:pairtrace} gives
\[
 m_y=2\langle h,h_y\rangle=\frac{2(1+s h(y))}{s+1}\in\mathbb Z .
\]
Therefore $m_y^2\ge m_y$ at every point. Since $h$ has sum zero,
$\sum_y h(y)^2=\Delta$ and $|\cP|=s(s-1)\Delta$, we obtain
\[
 \sum_y m_y=2(st+1)=2(s-1)^2(s+1),\qquad
 \sum_y m_y^2=4(s-1)(2s-1).
\]
Thus $(s-1)^2\le2s$, again impossible for $s\ge4$.

At $s=3$ the inequality reads $4\le6$. Here $-1/3\le h(y)\le1$
by \eqref{eq:pairtrace} and \eqref{eq:centres}, so $m_y\in\{0,1,2\}$.
The sums $\sum_y m_y=32$ and $\sum_y m_y(m_y-1)=8$ give four points
with $m_y=2$, twenty-four with $m_y=1$ and thirty-six with $m_y=0$,
as in the quadrangle of order $(3,5)$.

To recover the kernel of $M_x$ from the same counts, observe that
\eqref{eq:pairtrace} makes $h(y)$ either $-1/s$ or positive.
The $h_y$ with negative $h(y)$ span $\ker M_x$. Indeed the trace
then vanishes, so $M_xM_y=0$, and the neighbours of $x$ alone
suffice by \eqref{eq:ideal}. For $v\in\ker M_x$ the two signs
also give a balance of squares,
\[
 \sum_y h(y)\big(sv(y)+v(p)\big)^2=0 .
\]
The three terms vanish by $\langle h*v,v\rangle=0$,
$\langle h,v\rangle=0$ and $\sum_y h(y)=0$.
\ifproofextract\else
\section{Infinite families of feasible parameters}\label{sec:parameters}

We now ask how often the elementary parameter conditions allow a pair
near the bound in Theorem~\ref{thm:gap}.
We work up to duality and call an integer pair $(s,t)$
\emph{arithmetically feasible} if
\[
  2\le s\le t\le s^2,\qquad s+t\mid st(s+1)(t+1).
\]
Every finite thick quadrangle gives such a pair \cite[Section~1.2]{PT}.
The converse already fails on the two infinite families excluded by
Swartz \cite[Theorem~1.1]{Swartz} and Theorem~\ref{thm:family}.
For comparison, examples exist for the orders
\[
 (q,q),\qquad (q,q^2),\qquad (q^2,q^3),\qquad (q-1,q+1)
\]
for prime powers $q$, with $q\ge3$ in the last family
\cite[Section~3.1]{PT}.

\subsection{A partition by slope}

For fixed $s\ge2$, equation~\eqref{eq:divisibility} gives all the
feasible pairs by taking
\[
  d\mid F(s)=s^2(s^2-1),\qquad 2s\le d\le s(s+1),\qquad t=d-s.
\]
To arrange these pairs in disjoint infinite families, fix the reduced
fraction $t/s=v/u$ with $1\le u\le v$. The pairs on this ray are
exactly $(au,av)$ for positive integers $a$ with
\[
  au\ge2,\qquad au^2\ge v,\qquad u+v\mid a\big((au)^2-1\big).
\]
Indeed $a=\gcd(s,t)$, and cancelling $a$ in $a(u+v)\mid F(au)$ gives
$u+v\mid au^2((au)^2-1)$. We can cancel $u^2$ since $\gcd(u,u+v)=1$.
The divisibility test is periodic in $a$ and every
sufficiently large multiple of $u+v$ works. For instance, all
$(s,2s)$ with $s\ge2$ are feasible since $3\mid s(s^2-1)$.

\subsection{Polynomial families}

Every rational slope at least one thus occurs infinitely often.
In families such as $(q^2,q^3)$ the slope varies. The following
criterion applies when both parameters are polynomials in one variable.

\begin{proposition}\label{prop:poly-pairs}
Let $S,T\in\mathbb Q[X]$.
The pair $(S(n),T(n))$ is arithmetically feasible for infinitely many
positive integers $n$ if and only if the following three conditions hold.
\begin{enumerate}
\item For all sufficiently large $n$ we have $2\le S(n)\le T(n)\le S(n)^2$.
\item The quotient $Q=F(S)/(S+T)$ is a polynomial in $\mathbb Q[X]$.
\item For some integer $n_0$, the three values $S(n_0),T(n_0),Q(n_0)$
are integers.
\end{enumerate}
When the first two conditions hold, the feasible inputs, up to
finitely many exceptions, are exactly the residue classes passing
the third test modulo any common denominator of $S,T,Q$.
\end{proposition}
\begin{proof}
The inequalities hold eventually if they hold infinitely often,
since a polynomial has constant sign for large positive inputs.
In particular $S+T$ is nonzero.
Divide $F(S)$ by $S+T$ over $\mathbb Q$, writing
\[
 F(S)=(S+T)Q_0+R,\qquad \deg R<\deg(S+T).
\]
Choose $M>0$ clearing the denominators of $Q_0$. At feasible inputs
$MR(n)/(S(n)+T(n))$ is an integer. It tends to zero, so infinitely
many feasible inputs force infinitely many zeros of $R$. Thus $R=0$,
and any feasible input supplies $n_0$.

Conversely, if $L$ clears the coefficients' denominators of $S,T,Q$,
each value changes by an integer under $n\mapsto n+L$.
Once the size bounds hold, feasibility is equivalent to the
integrality of all three values by \eqref{eq:divisibility}.
This gives the asserted residue classes.
\end{proof}

\begin{corollary}\label{cor:poly-graph}
For $P\in\mathbb Q[X]$, the pair $(s,P(s))$ is arithmetically feasible
for infinitely many integers $s$ if and only if $X+P(X)=cH(X)$ for
one of the following choices.
\[
\begin{array}{@{}ll@{}}
\toprule
 H(X)&\text{Rational multiplier }c\\
\midrule
 X-1 & c>2\\
 X,\ X+1 & c\ge2\\
 X(X-1),\ X^2,\ X(X+1),\ X^2-1 & 0<c\le1\\
\bottomrule
\end{array}
\]
If $c=A/B$ in lowest terms with $A,B>0$, an integer $s$ with
$2\le s\le P(s)\le s^2$ gives a feasible pair precisely when
$B\mid H(s)$ and $A\mid (F/H)(s)$.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:poly-pairs}, $X+P(X)$ must divide
$X^2(X-1)(X+1)$ over $\mathbb Q$. The eventual bounds
$2s\le s+P(s)\le s(s+1)$ restrict its degree to one or two.
Listing the monic factors of these degrees and applying the same
bounds gives the table. The two divisibilities express integrality of
$cH(s)$ and $(F/H)(s)/c$. Both $H$ and $F/H$ have an integer root.
Choose $s$ congruent to a root of $H$ modulo $B$ and to a root of
$F/H$ modulo $A$. The Chinese remainder theorem gives an entire
progression of solutions.
\end{proof}

In particular the only monic quadratics in this list are
\[
 s^2,\qquad s^2-s,\qquad s^2-s-1,\qquad s^2-2s.
\]
For $s\ge4$ the two middle orders are impossible. The first occurs
for every prime power $s$, and $H(4,4)$ realizes the last at $s=4$.

What happens if we continue with $t=s^2-as$ for a fixed integer $a\ge3$?
Cancelling $s$ in $s+t\mid F(s)$ gives $s-a+1\mid s(s^2-1)$.
Evaluating the right side at $s=a-1$ shows that the exact conditions
are $s\ge a+1$ and $s-a+1\mid a(a-1)(a-2)$.
For $a=3,4$ we obtain the complete finite lists
\[
\begin{array}{@{}cl@{}}
\toprule
a & (s,t)\\
\midrule
3 & (4,4),\ (5,10),\ (8,40)\\
4 & (5,5),\ (6,12),\ (7,21),\ (9,45),\ (11,77),\ (15,165),\ (27,621).\\
\bottomrule
\end{array}
\]

\subsection{All pairs within linear distance of the upper bound}

Other infinite families also have $s^2-t=O(s)$.
Call the integer $m$ in \eqref{eq:level} the \emph{level} of the pair.
Recall that $k=s^2-s-t$ and $d=s^2-k$. We will use the two forms
\[
 k^2-s^2=(m-1)d,\qquad k(k+m-1)=ms^2 .
\]

\begin{theorem}\label{thm:levels}
Along any sequence of arithmetically feasible pairs with $s\to\infty$,
the condition $s^2-t=O(s)$ is equivalent to boundedness of $m$.
Levels zero and one give $k\in\{0,1\}$ and $k\in\{-s,s\}$, respectively.
For each fixed integer $m>1$, the feasible pairs at level $m$ correspond
bijectively to the integer solutions of
\begin{equation}\label{eq:pell}
 x^2-my^2=(m-1)^2,\qquad x>0,\quad y>0,\quad
 x\equiv m-1\pmod 2,\quad y\equiv0\pmod 2
\end{equation}
for which
\[
 s=y/2,\qquad k=(x-m+1)/2,\qquad t=s^2-s-k
\]
satisfy $2\le s\le t\le s^2$. There are infinitely many such pairs
if $m$ is nonsquare and finitely many if $m$ is a square.
The only empty nonnegative levels are $4$ and $9$.
\end{theorem}
\begin{proof}
If $s^2-t=O(s)$ then $k=O(s)$ and $d\sim s^2$, so $m$ is bounded.
Conversely, completing the square gives
\[
 (2k+m-1)^2-m(2s)^2=(m-1)^2,
\]
so bounded $m$ gives $k=O(s)$. The first two levels are immediate
from \eqref{eq:level}. At higher levels $k^2>s^2$, hence $k>s$
since $k\ge-s$. The substitution $x=2k+m-1$, $y=2s$ is now
reversible under the stated parity and size conditions.

We will use one observation about the size test. On the positive
branch, allowing $y=0$, we have $x\ge m-1$, so $k\ge0$ and
$k^2\le k(k+m-1)=ms^2$. Thus $s\ge2+\sqrt m$ suffices.

\smallskip\noindent
\emph{Nonsquare levels.}
By Lagrange's theorem \cite[Theorem~2.3]{Conrad} take integers
$u,v>0$ with $u^2-mv^2=1$. Write
\[
 (u+v\sqrt m)^2=A+B\sqrt m,\qquad A=1+2mv^2,\quad B=2uv.
\]
The step $(x,y)\mapsto(Ax+mBy,Bx+Ay)$ preserves the norm and
parities and strictly increases $y$. There is a unique starting
point on each orbit, specified by
\[
 0\le y<(m-1)B .
\]
Indeed the inverse has first coordinate $Ax-mBy>0$ since
$x>\sqrt m\,y$ and $A>\sqrt m\,B$. Its second coordinate
$Ay-Bx$ is nonnegative precisely when $y\ge(m-1)B$, as
\[
 (Ay)^2-(Bx)^2=y^2-(m-1)^2 B^2 .
\]
Descending in $y$ proves the assertion and gives a finite list
of starting points. Only these need a size test. After one step
$s\ge(m-1)uv\ge2+\sqrt m$, since $u\ge2$ in all cases
and $v\ge2$ when $m=2$.
In particular $(m-1,0)$ alone generates infinitely many pairs.

\smallskip\noindent
\emph{Square levels.}
Write $m=b^2$, $b\ge2$. The integer $U=x-by$ is positive and
\[
 U(U+4bs)=(b^2-1)^2 .
\]
This gives finiteness. For $b=2$ the left side is at least $17$.
For $b=3$ we must have $U=1$ or $2$, giving $12s=63$ or $30$.
Neither level occurs.

For every $b\ge4$ we can exhibit a factor pair. Write $b^2-1=UV$
and take the factors $U,UV^2$, so that
\[
 s=\frac{U(V^2-1)}{4b},\qquad k=\frac{U(V-1)^2}{4}.
\]
For even $b$ take $U=1$, giving $s=b(b^2-2)/4$. For odd $b$
choose $\epsilon=\pm1$ with $b\equiv\epsilon\pmod4$ and take
$U=b-\epsilon$, $V=b+\epsilon$. Then $s=(b-\epsilon)(b+2\epsilon)/4$.
In both cases $s,k$ are integral and $s\ge b+2$ (for $b=5$ we
get $s=7$). Finally $(2,2)$ and $(2,4)$ realize levels zero and
one, respectively.
\end{proof}

Thus a finite set of levels suffices for any family with $s^2-t=O(s)$.
In particular, if $t<s^2-2s$, then $k>s$ and $m\ge2$. Hence
\[
 k(k+1)\ge 2s^2,\qquad
 t\le s^2-s-\left\lceil\frac{\sqrt{8s^2+1}-1}{2}\right\rceil .
\]
Equality in the first inequality holds throughout level two.
For example, $(3+2\sqrt2)^2=17+12\sqrt2$ gives $s=6$, $k=8$ and
$t=22$. This shows how the next infinite family of arithmetic
candidates arises below the equality case of Theorem~\ref{thm:gap}.
\section{Matchings and projections at a line}\label{sec:lines}

We return to arbitrary $s,t$. We now read the projections of
Section~\ref{sec:setup} from the matchings between lines meeting
a fixed line. The same matchings will give a permutation group
in Section~\ref{sec:groups}.

Disjoint lines are \emph{skew}. A \emph{contact} in a set is a
neighbour in that set. A \emph{transversal} of a family of lines
meets each of them. By unique projection, the maximal cliques of $X$
are its lines and two skew lines have $s+1$ mutually skew common
transversals.

\subsection{Fibre contrasts}

Fix $\ell=\{p_0,\ldots,p_s\}$. At each $p_i$ the $t$ lines other than
$\ell$ form a part $U_i$. Call such a line $M$ a \emph{symbol} and put
$\Phi_M=M\setminus\ell$. These sets are the \emph{fibres}. The base graph
$Y$ is the complete multipartite graph with parts $U_0,\ldots,U_s$.
The \emph{line cover} $X_\ell$ keeps just the perfect matchings between
fibres in different parts given by projection. Its vertices are the
points off $\ell$. The $s$ points in a fibre are its \emph{sheets}.
A matched edge is a \emph{lift} of the corresponding edge of $Y$.
The lines skew to $\ell$ induce cliques of size $s+1$ in $X_\ell$,
one through each lifted edge.

Write $A$ for the adjacency matrix of $X$ and $A_\ell$ for that of
$X_\ell$. A \emph{fibre contrast} is a vector on $X_\ell$ with sum
zero on each fibre. Let $\mathcal C$ be the space of these vectors.

We use the spectrum from \cite[Lemma~3.1]{Guo}. On the fibre
constants the adjacency has eigenvalues $st,-t,0$ with $st$ simple
and $-t$ of multiplicity $s$. On $\mathcal C$ the only eigenvalues
are $s$ and $-t$. Thus $X_\ell$ is connected and on $\mathcal C$
\begin{equation}\label{eq:polynomial}
 A_\ell^2=(s-t)A_\ell+stI .
\end{equation}
The space $U$ of Section~\ref{sec:setup}, restricted off $\ell$, is
the $-t$ eigenspace in $\mathcal C$ denoted by $E$ in~\cite{Guo}.
Indeed $A$ acts on contrasts extended by zero as $A_\ell-I$.

There is also a direct interpretation of
Proposition~\ref{ov:local} in this cover. Delete the fibres at
one point $p_i$ of $\ell$. By \cite[Theorem~4.1]{Guo}, deleting
$p_i$ from each ovoid through it gives precisely the independent
sets meeting each remaining fibre once. At $t=s^2-s-1$ these
sets therefore index the coordinate idempotents of $Q_{p_i}$.

\subsection{A criterion on two parts}

Let $T_i$ be the union of the fibres in $U_i$, and let
$\mathcal C_i$ be the fibre contrasts on $T_i$.
Write $M_{ij}$ for the block of $A_\ell$ with rows in $T_i$
and columns in $T_j$. For $i\ne j$ this is a $t$ by $t$ array
of permutation matrices of order $s$.

\begin{proposition}\label{prop:matching}
For distinct $p=p_i,q=p_j$ on $\ell$ and $M=M_{ij}$,
\begin{equation}\label{eq:matching}
 F_pF_q=F_qF_p
 \quad\Longleftrightarrow\quad
 MM^\top M=s^2M+\frac{t^2-s^2}{s}J_{st}.
\end{equation}
At $t=s^2-s-1$ the singular values of $M$ on fibre contrasts are
$s$ and $1$ with multiplicities $(s-2)t$ and $t$, respectively.
\end{proposition}
\begin{proof}
Restrict $f\in U$ to $T_i$. The resulting map $D_i:U\to\mathcal C_i$
has kernel $R_{p_i}$ by the line sums. With the usual inner product
on contrasts, the adjoint is a multiple of the extension in
the proof of \cite[Theorem~3.2]{Guo}. Extend $a\in\mathcal C_i$
by zero outside $T_i$. Then
\[
 D_i^*a=\sum_{x\in T_i}a(x)e_x=(s+1)(a-A_\ell a/s).
\]
Indeed the sum vanishes on $\ell$ by the fibre sums. Within $T_i$
only the diagonal differs from the other entries of its fibre.
Between parts only the matched entries differ. Consequently
\[
 D_iD_i^*=(s+1)I,\qquad D_iD_j^*=-\frac{s+1}{s}M_{ij}\quad(i\ne j).
\]

Thus $D_i^*/\sqrt{s+1}$ identifies $\mathcal C_i$ isometrically with
$U\ominus R_{p_i}$. In these coordinates the projection from one
such complement to another is $-M/s$. Two orthogonal projections
commute precisely when the projection from one image to the other
has singular values in $\{0,1\}$. Indeed unit singular values give
common directions and zero singular values give orthogonal ones.
Since $F_p,F_q$ vanish on $U^\perp$, they commute precisely when
their complements in $U$ commute.

This proves the criterion on contrasts, where it reads
$MM^\top M=s^2 M$. On fibre constants $M$ acts by $J_t$, so the only
correction is $(t^3-s^2t)J_{st}/(st)$ on the all-ones direction.

At $t=s^2-s-1$, Lemma~\ref{lem:angle} pairs orthonormal bases
of $R_p$ and $R_q$ with cross Gram matrix $I_t/s$. Corresponding
basis vectors span $t$ mutually orthogonal planes. Taking the two
perpendicular lines within each plane preserves the absolute cosine
$1/s$. The remaining $st-2t$ dimensions belong to both complements.
Scaling the singular values by $s$ gives the assertion.
\end{proof}

At $t=s^2-s$ orthogonality gives $MM^\top M=s^2M+s^2(s-2)J_{st}$.
At $t=s^2-2s$ the sum of the projections in \eqref{eq:sumF} is $2I_U$.
Here \eqref{eq:matching} tests commutation at each pair separately.
For instance at $(5,15)$ the test is $MM^\top M=25M+40J_{75}$.
\subsection{The trace at a pair}

There is an obstruction even to a single commuting pair. Write
$r_0=\dim R_p$ and $k=s^2-s-t$ as in the introduction.

\begin{lemma}\label{alg:pair-trace}
For distinct $p,q$ on a line,
\begin{equation}\label{eq:collinear}
 \operatorname{tr}(F_p F_q)
  =\dim U-2(s-1)t+(s-1)\frac{t^2}{s^2}
  =r_0\,\frac{k}{s^2}.
\end{equation}
In particular a commuting pair requires $s\mid t$.
\end{lemma}
\begin{proof}
On $U$ the projections complementary to $F_p,F_q$ have rank
$(s-1)t$. The trace of their product is the squared Hilbert--Schmidt
norm of $M/s$ on fibre contrasts. Each of its $t^2$ blocks is
$1/s$ times an isometry in dimension $s-1$. This proves the first
equality. The trace is independent of $q$ on the line, so summing
over $q\ne p$ using \eqref{eq:sumF} gives the second equality.
For commuting projections their product is a projection, so
$s^2\mid(s-1)t^2$. Thus $s\mid t$.
\end{proof}

Consequently, on any sequence of quadrangles with $s\to\infty$ and
$0<k=o(s^{4/3})$, eventually every collinear pair fails the test
unless $k=s$. Indeed $s\mid t$ would give $t=s^2-as$ with $a\ge3$
away from equality. Section~\ref{sec:parameters} gives
$s-a+1\mid a(a-1)(a-2)$, impossible for $a=o(s^{1/3})$.

\subsection{Where a failure can be supported}

Call a collinear pair a \emph{failure} if its two projections do
not commute. Write $d_p$ for the number of failures at $p$ and
$d_p(L)$ for the number on a line $L$ through $p$. Write
$z_+=\max(z,0)$. For $s\mid t$ and $t<s^2$, put
\[
 \nu=\left\lceil\frac{s^2}{\min(t,s^2-t)}\right\rceil,\qquad
 d_\ast=1+\nu+\lceil 2\sqrt{\nu}\rceil.
\]

\begin{proposition}\label{alg:support}
Suppose $s\mid t$ and $t<s^2$. Let $p,q$ form a failure on $\ell$.
At each end count the failures off $\ell$ and the lines supporting
at least $i$ of them. Thus
\[
 m_p=d_p-d_p(\ell),\qquad
 n_p(i)=|\{L\ni p:L\ne\ell,\ d_p(L)\ge i\}|,
\]
and similarly at $q$. Then
\begin{align}
 \sum_{i=2}^s n_p(i)
   &=\sum_{L\ni p,\, L\ne\ell}(d_p(L)-1)_+\ge \nu,\label{eq:support}\\
 s^2&\le \sum_{i=2}^s n_p(i)n_q(i)\le m_pm_q/4.\label{eq:ends}
\end{align}
In particular $d_p\ge d_\ast$. If $b$ points are incident with a
failure, the number $N$ of unordered failures satisfies
\begin{equation}\label{eq:weight}
 N\ge b\,\frac{2d_\ast(d_\ast+2s^2-2)}{d_\ast^2+4s^2-4}.
\end{equation}
\end{proposition}
\begin{proof}
The sum of the commutators $[F_p,F_x]$ over any line through $p$
vanishes by \eqref{eq:sumF}. Thus no $d_p(L)$ is one.

On $U$ put $J_p=I-F_p$, $J_q=I-F_q$. On $J_pU$ consider
\[
 C=J_p J_q J_p,\qquad C-C^2=J_p F_q F_p F_q J_p .
\]
Let $E_p$ be the image of $C-C^2$, the sum of the eigenspaces of
$C$ with eigenvalues strictly between zero and one. As in the proof
of Proposition~\ref{prop:matching}, these are the left singular
directions of $-M/s$ on contrasts with singular values strictly
between zero and one. In particular $E_p\ne0$. Write $E_q$ for
the corresponding space on the right.

The key point is that on the fibres at $p$ every vector of $E_p$
is supported on failures at $p$. In fact let $x$ be a sheet in one
of those fibres and suppose $F_p,F_x$ commute. Since $F_p a_x=0$,
$F_p$ also commutes with $T_{a_x}$ by \eqref{eq:unit}. Hence
\[
 \lambda F_p F_q a_x
 =F_p\big(T_{a_x}a_q-(a_q,a_x)a_q\big)=0.
\]
Moreover $C-C^2=AA^\top$ for $A=(I-F_p)F_q F_p$ on $U$. Thus
\begin{equation}\label{eq:failure-image}
 E_p=\im A=\im\big((I-F_p)[F_p,F_q]\big).
\end{equation}
Pairing $Aw$ with $a_x$ gives zero, as claimed.

In the fibre coordinates of Proposition~\ref{prop:matching} the
vectors are scalar multiples of their restrictions. Thus $E_p$
lies in the direct sum $H_p$ of the contrasts supported on the
failing sheets of each fibre at $p$. The left side of
\eqref{eq:support} is $\dim H_p$.

Here are two ways to use the support. First, $C=MM^\top/s^2$ on
contrasts has diagonal block $(t/s^2)I$ on each fibre, since the
blocks of $M$ are isometries. In particular its trace
$(s-1)t^2/s^2$ is an integer. On $E_p$ both $C$ and $I-C$
therefore have positive integral trace. As both are positive
semidefinite, their traces on $E_p$ are bounded by the traces
of their compressions to $H_p$. Thus
\[
 1\le \frac{\min(t,s^2-t)}{s^2}\dim H_p.
\]

Second, compress $M$ from $H_q$ to $H_p$. This keeps its action
from $E_q$ to $E_p$, so its squared Hilbert--Schmidt norm is at
least $s^2\operatorname{tr}(C|_{E_p})\ge s^2$. Each block is a
contraction. For fibres with $d,e$ failing sheets its contribution
is at most
\[
 \min\big((d-1)_+,(e-1)_+\big)\le de/4,
\]
since $4(d-1)\le d^2$ when $2\le d\le e$. The minimum counts the
indices $i\ge2$ with $i\le d,e$. Summing first over these indices
gives the middle expression of \eqref{eq:ends}, while the sum
of $de/4$ gives the upper bound.

Now suppose there are $r+1$ lines with failures at $p$ and choose
$\ell$ among them maximizing $a+1=d_p(\ell)$. By \eqref{eq:support}
we have $ra\ge\nu$ and $d_p\ge 1+\nu+r+a\ge d_\ast$.

Finally give an unordered failure $pq$ weight $x+y$ where
$x=1/d_p$, $y=1/d_q$. The sum of the weights is $b$.
Since $(d_p-2)(d_q-2)\ge4s^2$,
\[
 2(x+y)+4(s^2-1)xy\le1,\qquad
 xy\ge(x+y)/d_\ast-1/d_\ast^2
\]
by $(1/d_\ast-x)(1/d_\ast-y)\ge0$. This gives \eqref{eq:weight}.
\end{proof}

\subsection{A fibre with no failures}

Continue with a failure $p,q$ on $\ell$, with $s\mid t$ and
$t<s^2$. Write $r=n_p(2)$ for the number of fibres at $p$ containing
failing sheets. Assume there is a fibre at $q$ with no failing sheet.
Transport all $r$ fibres to this one by their matchings. Every $v\in E_p$
then satisfies
\begin{equation}\label{eq:cancellation}
                v_1+\cdots+v_r=0
\end{equation}
in the common sheet coordinates. Indeed $M^\top v\in E_q$
vanishes on the selected fibre.

\begin{lemma}\label{alg:clean}
Under this assumption, $r\ge2$. If $r=2$, then $m_q\ge s^2$.
For odd $s$ we have
\[
                \dim H_p\ge4,\qquad m_p\ge8.
\]
\end{lemma}
\begin{proof}
The first assertion follows from \eqref{eq:cancellation} and
$E_p\ne0$. For $r=2$ write each vector of $E_p$ isometrically as
$(u,-u)/\sqrt2$. Every entry of its image under $M^\top$ has
the form $(u_i-u_j)/\sqrt2$. As a functional of $u$ this has
norm at most one. Only the $m_q$ failing sheets at $q$ can contribute.
Thus
\[
 s^2\le s^2\operatorname{tr}(C|_{E_p})
     =\|M^\top|_{E_p}\|_{\mathrm{HS}}^2\le m_q.
\]

For the last two assertions assume $s$ odd. Recall that
$\dim E_p\ge2$ by the two positive integral traces. If it is two,
$MM^\top$ has trace $s^2$ on this plane. This excludes any basis
of the lattice of integral vectors in $E_p$ whose Gram matrix is
a multiple of
\[
             \pmat{2a&1\\1&2b}\qquad(a,b\in\mathbb Z).
\]
Indeed the matrix of $MM^\top$ in the basis is integral. Multiplying
it on the left by the Gram matrix gives a symmetric matrix.
After removing the common factor and reducing modulo two, symmetry
says that the two diagonal entries of the operator are congruent.

Suppose $m_p\le7$. Each fibre in use has at least two failing
sheets, so there are only two cases.
\begin{itemize}
\item If $r=2$, the common support of the two transported sets
of failing sheets has size at most three. By cancellation it
must have size three, and $E_p$ consists of all $(u,-u)$ with
$u$ a contrast on this triple. Take for $u$ the two differences
from a fixed sheet of the triple. The Gram matrix has diagonal
$4$ and off-diagonal entry $2$.
\item If $r=3$, the sizes are $2,2,2$ or $2,2,3$. Projection to
the first two summands is injective by cancellation, hence onto.
For sheet differences $x,y$ in these summands the integral basis is
$(x,0,-x),(0,y,-y)$. Both differences are supported in the last
set, of size at most three. The Gram matrix has diagonal $4$ and,
after a choice of signs, off-diagonal entry $1$ or $2$.
\end{itemize}
Both bases are excluded. Finally $\dim H_p=m_p-r\ge m_p/2$.
\end{proof}

A different restriction applies when the lower estimate in
\eqref{eq:ends} is sharp. We keep the assumption of a fibre
without failures at $q$.

\begin{lemma}\label{alg:tight}
Suppose $\sum_{i=2}^s n_p(i)n_q(i)=s^2$. If some fibre at $q$
has a prime number $h$ of failing sheets, then
\[
                       n_p(h)=0\quad\text{or}\quad n_p(h)\ge h .
\]
\end{lemma}
\begin{proof}
Let $B$ be the compression of $M$ from $H_q$ to $H_p$. All its
squared Hilbert--Schmidt norm is used on $E_q$, so $\im B=E_p$.
Each block attains the smaller of its two contrast dimensions.
Hence the matching carries the smaller set of failing sheets
into the larger. Indeed the restriction in that direction is an
isometry after projection, so every difference of two sheets
of the smaller set is supported on the larger.

Apply $B$ to the contrasts on the $h$ sheets and transport the
outputs to the fibre without failures. Their sum is zero by
\eqref{eq:cancellation}. Extend each summand to the $h$ inputs by
killing the constant vector. A fibre at $p$ with $d<h$ failures
contributes a contrast projection on $d$ sheets, up to relabelling
and padding with zeros. Its entries have denominators prime to $h$.
A fibre with $d\ge h$ contributes a copy of $I_h-J_h/h$ on some
$h$ output sheets. Multiply the sum by $h$ and reduce modulo $h$.
Each output sheet must be used by a multiple of $h$ such copies.
If there is one copy there are therefore at least $h$.
\end{proof}

\subsection{Two failures on the same line}

Still assume $s\mid t$ and $t<s^2$. Suppose $d_p(\ell)=2$
and let $q,q'$ be the two neighbours forming failures with $p$
on $\ell$. Their commutators with $F_p$ sum to zero. By
\eqref{eq:failure-image} the two spaces $E_p$ are therefore
identical. We can impose \eqref{eq:cancellation} at the fibres
of both $q$ and $q'$.

\begin{lemma}\label{alg:two-ends}
Suppose the $r$ fibres at $p$ containing failures each contain
exactly two. Put $r_q=n_q(2)$ and $r_{q'}=n_{q'}(2)$. Then
\[
                      r_q+r_{q'}\ge t
\]
if $r\le4$, or if $r=5$, $5r_q=s^2$ and at least one fibre
at $q$ has exactly two failures. In the case $r=4$ at
$t=s^2-2s$ with $s\ge5$, equality requires
\[
                    m_q+m_{q'}\ge 6t-2s^2 .
\]
\end{lemma}
\begin{proof}
Consider the $2t-r_q-r_{q'}$ fibres without failures at $q,q'$.
Suppose there are at least $t$ of them. In each of the $r$ fibres
at $p$ take the difference of the two failing sheet vectors,
normalized to length one. These form a basis of $H_p$. Combine
the maps of \eqref{eq:cancellation} for the selected fibres into
one map $L$ on $H_p$. Each block of each column is a normalized
sheet difference. Since $E_p\subseteq\ker L$,
$\operatorname{rank} L\le r-2$.

If two columns agree up to sign, orient them to agree. The two
positive sheets at $p$, in distinct fibres, then have a common
neighbour in each selected fibre. They are opposite and already
have $p$ as a common neighbour, leaving just $t$ others.

First suppose there are more than $t$ selected fibres. Thus the
columns have distinct directions. This forces rank at least three.
Indeed rank one is impossible since $r\ge2$ by Lemma~\ref{alg:clean}.
At rank two we would have at least four columns. A block of rank
two would preserve their distinct directions, whereas a plane
contains at most three directions of sheet differences. Two
differences either have disjoint supports or together use just
three sheets. If every block has rank one, orient the columns to
have identical first block. They now lie on a line in their plane
and have equal length, again impossible.

This leaves $r=5$, $\operatorname{rank}L=3$ and $\dim E_p=2$.
As in Lemma~\ref{alg:tight}, the compression $B$ has image $E_p$,
since $5r_q=s^2$. Each row has squared length $r_q$, since every
block contributes one. The fibre with two failures at $q$ gives
a column with all entries $\pm1$. Choose signs to make this
column positive. The rows now lie on a line in their two-dimensional
span and have equal length, so there are exactly two distinct rows.
Thus the image contains the indicators of the two classes of
equal rows. One has size at most two. This gives a nonzero vector
in $\ker L$ supported on at most two coordinates, a contradiction.

It remains to consider exactly $t$ selected fibres when $r=4$
and $t=s^2-2s$, $s\ge5$. Use primes for the operators at $q'$.
We claim that on $E_p$
\[
 C+C'\le I,\qquad
 \|M^\top v\|^2+\|{M'}^\top v\|^2\le s^2\|v\|^2 .
\]
Indeed the transpose $A^\top=F_pF_qJ_p=-F_pF_{q'}J_p$
in \eqref{eq:failure-image} is injective on $E_p$ since
$AA^\top=C-C^2$. Direct multiplication gives
$A^\top C=F_p F_q F_p A^\top$ and likewise at $q'$. By \eqref{eq:sumF},
$F_p(F_q+F_{q'})F_p\le F_p$. Thus $A^\top$ carries each eigenvector
of $C+C'$ on $E_p$ to a nonzero vector with the same eigenvalue
under this contraction.

The rank of $L$ is now two. In rank one we could orient all four
columns to agree. Their sum divided by two would have squared
length at least $4t/2>s^2$ on the selected fibres of one end
alone, contrary to the norm bound $s$ on either matching matrix
on contrasts. Thus $\ker L=E_p$, and the rank-two argument above
gives two columns agreeing after orientation. Take their normalized
difference $v$ in the domain. Both their positive sheets and
their negative sheets have used up all $t$ common neighbours
besides $p$. In any remaining fibre the image of $v$ is therefore
the sum of two positive and two negative sheet vectors scaled
by $1/2$, with no cancellation. For support of size two, three
or four the squared norm is $2,3/2$ or $1$, respectively.
Since $v\in E_p$, each image is supported on failing sheets.
Thus a fibre with $e$ failures contributes at least $3-e/2$. Summing over
the remaining $t$ fibres gives $s^2\ge3t-(m_q+m_{q'})/2$.
\end{proof}

\begin{proposition}\label{alg:five-weight}
At $(5,15)$ every failure has weight $1/d_p+1/d_q\le1/6$.
Their average weight, if there are any, is at most $5/32$.
Thus $32b\le5N$.
\end{proposition}
\begin{proof}
Order the ends so that $d_p\le d_q$. Here $\nu=3$ and $d_\ast=8$.
We claim that the only weights exceeding $5/32$ are among
\[
                  (10,16),\ (10,17),\ (12,12),\ (12,13),
\]
where we list the degrees. This will also give the individual bound.

We may assume $d_p\le12$ and $d_q<32$ since
$2/13<5/32=1/8+1/32$. Thus at least one of the $15$ fibres at
$q$ has no failures. By Lemma~\ref{alg:clean},
$8\le m_p\le d_p-2$, so $d_p\ge10$. Two fibres at $p$ would give
$d_q\ge27$, so we may take $3\le r\le5$.

We first eliminate $r=3,4$ when $d_p=11$, $d_q\le15$ or
$d_p=12$, $d_q\le13$. In both cases $m_q\le13$. A fibre with
$e\ge2$ failures at $q$ contributes at most
\[
 \min\{r(e-1),m_p-r\}
\]
to the sum in \eqref{eq:ends}. For $r=3,4$ this is at most $2e$,
since $m_p\le10$.
Thus $25\le 2m_q$, which already excludes the case $d_p=12$.
At $d_p=11$ we must have $m_q=13$. With $r=3$ the contribution
is at most $3\min(e-1,2)$. Summing these upper bounds gives a
multiple of three at most $26$, hence at most $24$. With $r=4$,
$m_p\le9$ leaves at most one triple besides the pairs at $p$.
Hence
\[
             25\le4n_q(2)+n_q(3)\le 13+2n_q(2)\le25 .
\]
Equality requires a triple at each end and only one at $p$,
contrary to Lemma~\ref{alg:tight} with $h=3$.

At $d_p=10$ we need consider only $d_q\le17$. If $r=3$, each
contribution is at most $\min(3(e-1),5)\le5e/3$.
Since $m_q\le15$, equality is necessary throughout. All active
fibres at $q$ have three failures. At $p$ the sizes must be
$2,3,3$ to contribute five, again contradicting
Lemma~\ref{alg:tight}. Thus $r=4$.

In both remaining cases $2r=d_p-2$. The $r$ fibres and the
distinguished line at $p$ each have two failures. We use the
other failure $pq'$ on that line to bound the average.
\begin{itemize}
\item At $d_p=10$, $25\le4r_q$ and $m_q\le15$ give $r_q=7$,
so $d_q\ge16$. By Lemma~\ref{alg:two-ends}, $r_{q'}\ge8$.
If $r_{q'}=8$ then $m_q+m_{q'}\ge40$. Otherwise $m_{q'}\ge18$.
In either case $d_{q'}\ge20$.
\item At $d_p=12$, $25\le5r_q$ and $m_q\le11$ give $r_q=5$
with at least four fibres having two failures.
Lemma~\ref{alg:two-ends} gives $r_{q'}\ge10$, so $d_{q'}\ge22$.
\end{itemize}
For equal degrees twelve choose either endpoint once. These pairs
of failures are disjoint. Each partner has a unique end of smaller
degree, where its line fixes the failure it accompanies. Both
averages are at most
\[
        \frac1{10}+\frac12\left(\frac1{16}+\frac1{20}\right)
        =\frac5{32}.
\]
The weights sum to $b$ as in Proposition~\ref{alg:support}.
\end{proof}

\subsection{Two diagonal blocks}

Below the boundary the same product that gave the gap bounds
the number of failures at \emph{every} point. We work in $\cA$ with
the inner product $(\, ,\,)$ of Section~\ref{sec:unit} and write
$\|\ \|_{\mathrm{HS}}$ for the Hilbert--Schmidt norm. Put
$W_p=R_p^\perp$ in $\cA$.

\begin{lemma}\label{alg:balance}
Suppose $t<s^2$. For $f\in R_p$,
\begin{equation}\label{eq:block-balance}
 \lambda^2\sum_{q\sim p}\|(I-F_p)F_q f\|^2
 =\|F_p T_f F_p\|_{\mathrm{HS}}^2
  +\frac{(k-s)(2t-s^2)(s+t)}{s(s^2-t)^2}\,\|f\|^2 .
\end{equation}
\end{lemma}
\begin{proof}
Take $\|f\|=1$ and write the multiplication $T_f$ in blocks on
$W_p\oplus R_p$. On the $a_y$ for $y\in p^\perp$ its values
are $\lambda F_y f$ by \eqref{eq:unit}. On each line through $p$,
the $s$ vectors $a_y$ other than $a_p$ are orthonormal and sum
to $\mathbf1-a_p$. Their differences are orthogonal to those
for every other such line. Together with $a_p$ these line spaces
span $W_p$ by evaluation on $p^\perp$. Thus the sum over $p^\perp$
counts the direction $(\mathbf1-a_p)/\sqrt{s}$ an extra $t$ times.
Since $T_f(\mathbf1-a_p)=(1-\lambda)f$, \eqref{eq:sumF} gives
\[
 \|T_f|_{W_p}\|_{\mathrm{HS}}^2
 =\lambda^2\sum_{y\in p^\perp}\|F_y f\|^2-\frac ts(1-\lambda)^2
 =\lambda^2+(t+1)\lambda(1-\lambda)-\frac ts(1-\lambda)^2.
\]
The same calculation after projecting back to $W_p$ gives just
the left side of \eqref{eq:block-balance} for the squared norm
of the $W_p$ diagonal block. The repeated direction and $a_p$
then contribute zero.

The two off-diagonal blocks are transposes, so the difference
of the squared norms of the diagonal blocks, $W_p$ first, is
\[
 2\|T_f|_{W_p}\|_{\mathrm{HS}}^2-\|T_f\|_{\mathrm{HS}}^2.
\]
Substitute \eqref{eq:unital-trace} and $\lambda=s/(s^2-t)$ to
obtain the stated scalar.
\end{proof}

\begin{proposition}\label{alg:below}
For $s^2/2<t<s^2-2s$, at every point $p$ at least
\[
 \frac{s(k-s)(2t-s^2)}{k}
\]
neighbours $q$ fail \eqref{eq:matching}.
\end{proposition}
\begin{proof}
Sum \eqref{eq:block-balance} over an orthonormal basis of $R_p$.
On this space let $C_q=F_pF_q F_p$ and put $c=k/s^2$.
The contribution of $q$ before multiplying by $\lambda^2$ is
\[
 \operatorname{tr}(C_q-C_q^2)\le r_0 c(1-c)
\]
by \eqref{eq:collinear} and Cauchy--Schwarz on the eigenvalues.
It is zero for a commuting pair. Discard the squared norm on the
right of \eqref{eq:block-balance} and divide by
$\lambda^2 r_0 c(1-c)$, using $1-c=(s+t)/s^2$.
\end{proof}
\section{How often can the projections commute?}\label{sec:reflections}

At equality in the gap we have
\[
 t=s^2-2s,\qquad t+1=(s-1)^2,\qquad \lambda=\tfrac12.
\]
By Proposition~\ref{prop:matching}, commutation at a pair on a
line can be tested in just two parts of the line cover. At $(4,8)$
the Hermitian quadrangle passes the test at every pair. We show
that for $s\ge5$ many pairs must fail it.

Call $p$ a \emph{reflection point} if $F_p$ commutes with $F_q$ for
every neighbour $q$. Write $S$ for the set of reflection points.

\begin{theorem}\label{alg:failures}
In a $\GQ(s,s^2-2s)$ with $s\ge5$,
\[
 |S|<\frac{(s+2)(s^2-1)}{s-2}.
\]
The number of unordered failures satisfies \eqref{eq:weight}
with $b=(s+1)(st+1)-|S|$. At $(5,15)$ at least $401$ of the $456$
points are incident with a failure and at least $2567$ pairs fail.
\end{theorem}

The vectors of the reflection points have just two possible inner
products off the diagonal. The main step will be to put them in
a space of small dimension. Two opposite reflection points give
a continuous family of idempotents by rotation. The span of the
rotated vectors is a Jordan algebra. We choose an orthogonal frame
in it and use the rotations on the whole space to bound its dimension.
Three coordinates give an associative algebra of similarities.
With a fourth we can compute the same map using the two orders
of multiplication. In a large component this forces commutativity.

Continue to work in $\cA$ with the inner product of
Section~\ref{sec:unit}. Put
\[
 T_p=T_{a_p},\qquad
 \tau_p=I-2F_p .
\]
By \eqref{eq:unit} the eigenspaces of $T_p$ for $1,\tfrac12,0$
are $\mathbb R a_p,R_p,W_p\ominus\mathbb R a_p$, respectively.
For $x$ opposite $p$, Lemma~\ref{prop:resolution} gives
\begin{equation}\label{eq:res-norm}
 \|F_p a_x\|^2=\frac{2(s-1)}{s^2},\qquad
 F_p a_x-F_x a_p=\frac2s(a_x-a_p).
\end{equation}
\subsection{Reflections at points}

\begin{lemma}\label{alg:reflection}
A point $p$ is a reflection point if and only if $\tau_p$ preserves
the product $\circ$.
\end{lemma}
\begin{proof}
For a reflection point the left side of \eqref{eq:block-balance}
is zero for every $f\in R_p$. It is the squared norm of the
$W_p$ diagonal block of $T_f$. Since $k=s$, the other diagonal
block vanishes too. Therefore $R_p\circ W_p\subseteq R_p$ and
$R_p\circ R_p\subseteq W_p$, and self-adjointness gives
$W_p\circ W_p\subseteq W_p$. These inclusions say exactly that
$\tau_p$ preserves multiplication.

Conversely such an automorphism fixes every $a_y$ with $y\sim p$,
so commutes with $T_y$ and its spectral projection $F_y$.
\end{proof}

The Hermitian example passes every test for a geometric reason.
For a related construction of a quadrangle of order $(4,8)$
from $165$ quaternionic lines and their orthogonal frames see
Joha~\cite[Section~4.1]{Joha}.

\begin{proposition}\label{alg:transvection}
In $H(4,4)$ each $\tau_p$ is induced by a unitary transvection.
In particular all collinear pairs satisfy \eqref{eq:matching}.
\end{proposition}
\begin{proof}
Use the Hermitian model over $\mathbb F_4$ of \cite[3.1.1]{PT},
with form $h$ linear in its first argument. For an isotropic vector
$p$ the map $x\mapsto x+h(x,p)p$ preserves $h$ by characteristic
two and fixes $p^\perp$ pointwise. It sends each point $x$ opposite
$p$ to a different point $x'$ opposite both $p$ and $x$. The pairs
$p,x$ and $p,x'$ have the same centres. Therefore
$F_p(a_x-a_{x'})=a_x-a_{x'}$ by \eqref{eq:opposite}. But
\[
 \|a_x-a_{x'}\|^2=2(1-1/s)=4\|F_p a_x\|^2
\]
at $s=4$ by \eqref{eq:res-norm}. Thus $F_pa_x=-F_pa_{x'}$,
so $\tau_pa_x=a_{x'}$. It fixes the other point vectors on
$p^\perp$. Since a collineation fixing $q$ preserves $R_q$,
the assertion follows.
\end{proof}

\subsection{The algebra generated by two idempotents}

We will need the images of the $a_p$ under orthogonal automorphisms
of $\cA$. Call such an image $a$ an \emph{axis}. The identities
\[
 a\circ a=a,\quad (a,a)=(a,\mathbf1)=1,\quad
 T_a=a\otimes a+\tfrac12 F_a,\quad \tau_a=I-2F_a
\]
define the corresponding projection and reflection. We call $a$
a \emph{reflection axis} when $\tau_a$ is an automorphism.
For two axes, $0\le(a,b)=(T_a b,b)\le1$. In particular
orthogonal axes multiply to zero.

\begin{lemma}\label{alg:circle}
Let $a$ be a reflection axis and $b$ an axis with
$0<\alpha=(a,b)<1$. Put $\beta=1-\alpha$,
\[
 u=F_a b,\qquad c=(b-\alpha a-u)/\beta .
\]
The subalgebra generated by $a,b$ is isometric to the real symmetric
two by two matrices with product $(XY+YX)/2$ and inner product
$\operatorname{tr}(XY)$. In these coordinates
\[
 a=\pmat{1&0\\0&0},\quad c=\pmat{0&0\\0&1},\quad
 u=\sqrt{\alpha\beta}\pmat{0&1\\1&0}.
\]
\end{lemma}
\begin{proof}
Write $v=F_b a$. Both $a,b$ satisfy the multiplication formula
\eqref{eq:unit}. Computing $a\circ b$ in both orders and pairing
with $b$ gives
\[
 u-v=2\alpha(b-a),\qquad \|u\|^2=2\alpha\beta.
\]
Thus $a,c,u$ are orthogonal, $\|c\|=1$, $a\circ c=0$ and
$a\circ u=u/2$. Since $F_b u=(1-2\alpha)v$,
\[
 b\circ u=2\alpha\beta b+\tfrac12(1-2\alpha)v
          =\alpha\beta(a+c)+\tfrac12 u .
\]
Separate the two signs of $\tau_a$ in this identity, using
$b=\alpha a+\beta c+u$. The positive part gives
$u\circ u=\alpha\beta(a+c)$ and the negative part gives
$c\circ u=u/2$. Now $b\circ b=b$ gives $c\circ c=c$.
These are precisely the products of the displayed matrices.
\end{proof}

The two by two algebra bounds the number of centres of a triad.
The bound comes from Cauchy--Schwarz in dimension two.

\begin{corollary}\label{alg:triad}
For a reflection axis $a$ and any axes $b,z$ we have
\[
                 (a\circ b,z)^2\le (a,b)(a,z)(b,z).
\]
If a triad contains a reflection point, its number $h$ of centres
satisfies
\[
                 (\sqrt{s}-1)^2\le h\le(\sqrt{s}+1)^2.
\]
\end{corollary}
\begin{proof}
The cases $(a,b)=0,1$ follow from $a\circ b=0$ and $a=b$,
respectively. Otherwise use Lemma~\ref{alg:circle} and write
$a=vv^\top$, $b=ww^\top$ for unit vectors in $\mathbb R^2$.
The symmetric form
\[
 B_z(u,v)=\big((uv^\top+vu^\top)/2,z\big)
\]
is positive semidefinite. Indeed $uu^\top$ is a square in the
two by two algebra and $(r\circ r,z)=(T_z r,r)\ge0$ by the
eigenvalues of $T_z$. Hence
\[
 (a\circ b,z)^2=(v^\top w)^2 B_z(v,w)^2
       \le (v^\top w)^2 B_z(v,v)B_z(w,w).
\]
This proves the inequality. For the three point vectors of a triad
the three inner products on the right are $1/s$. By
\eqref{eq:pair-product} the left side is $(s+1-h)^2/(2s^2)^2$.
Thus $|s+1-h|\le2\sqrt{s}$.
\end{proof}

\subsection{From two reflections to a derivation}

A \emph{derivation} is a linear map $D$ satisfying
$D(u\circ v)=Du\circ v+u\circ Dv$. Such a map kills $\mathbf1$.
At every axis $a$, differentiating $a\circ a=a$ gives
$T_aDa=Da/2$, so $Da\in\im F_a$.

For a reflection axis $a$ and $v\in\cA$ define the skew-adjoint map
\[
 \partial_a v=4[T_v,T_a],\qquad [S,T]=ST-TS .
\]
Its value at $a$ is $4(T_a-T_a^2)v=F_av$. Moreover
$\partial_a v=\partial_a(F_av)$. Indeed if $v\in\ker F_a$ then $T_v$
commutes with $\tau_a$ and preserves $\mathbb R a$. By
self-adjointness it preserves all three eigenspaces of $T_a$.

The key identity for any skew-adjoint derivation $D$ is
\begin{equation}\label{eq:odd}
 \partial_a(Da)=\tfrac12(D-\tau_a D\tau_a).
\end{equation}
In fact the right side is a derivation $D_-$ with $D_-a=Da$,
since $Da\in \im F_a$. It exchanges the two signs of $\tau_a$.
Thus in an eigenbasis of $T_a$ its nonzero entries join eigenvalues
differing by $1/2$. Taking the commutator with $T_a$ twice multiplies
each such entry by $1/4$. Since $[D_-,T_a]=T_{Da}$ by the product
rule, this proves \eqref{eq:odd}.

\begin{lemma}\label{alg:rotation}
In Lemma~\ref{alg:circle}, if $\partial_a b$ is a derivation,
the rotations $\exp(r\partial_a b)$ carry $a$ to every rank-one
projection in the two by two algebra. In particular $b$ is a
reflection axis.

Conversely, if $b$ is a reflection axis and
$\alpha\notin\{1/4,1/2\}$, then $\partial_a b$ is a derivation.
\end{lemma}
\begin{proof}
Write $P$ for the two by two algebra. There $D=\partial_a b$
acts by
\[
 Dw=Kw-wK,\qquad K=ba-ab=\sqrt{\alpha\beta}\pmat{0&-1\\1&0},
\]
by expanding the products, with juxtaposition denoting ordinary
matrix multiplication. If $D$ is a derivation, $\exp(rD)$ is an
orthogonal automorphism by skew-adjointness and the product rule.
On $P$ it acts by conjugation by $\exp(rK)$, giving all rotations.
Orthogonal automorphisms carry reflection axes to reflection axes.

For the converse let $z_\phi$ be the projection onto the line at
angle $\phi$ in $\mathbb R^2$. Thus $a=z_0$, $b=z_\theta$, where
$0<\theta<\pi/2$ and $\cos^2\theta=\alpha$. Put
\[
 S_z=I-4T_z+4z\otimes z\qquad (z=z_\phi).
\]
When $z$ is an axis, $S_z=\tau_z$. On $P$ this map is conjugation
by $I_2-2z$, since $zwz=\operatorname{tr}(zw)z$ there. Thus
$S_{z_\phi}z_\psi=z_{2\phi-\psi}$. Reflecting $a,b$ in each other
gives five reflection axes at angles $0,\pm\theta,\pm2\theta$.
They are distinct modulo $\pi$ since $\theta\ne\pi/3,\pi/4$.

We claim that $S_z$ is an orthogonal automorphism on \emph{all}
of $\cA$ for every $\phi$. It preserves $P^\perp$ by self-adjointness.
For $v,w\in P^\perp$ the identity
\[
 S_z(v\circ w)=S_zv\circ S_zw
\]
has degree at most two in $\cos 2\phi,\sin 2\phi$. Indeed $z$
is affine in these variables and $S_zv=v-4T_zv$.
It holds at the five angles above, hence on the whole circle,
since a trigonometric polynomial of degree at most two has at
most four zeros in a period unless it vanishes identically.
As $S_z$ fixes $\mathbf1$, pairing this identity with $\mathbf1$
gives orthogonality on $P^\perp$. The identity already holds
on $P$. For mixed inputs it follows by symmetry of $(x\circ y,w)$,
since any triple from the two summands has two entries in one
summand.

Differentiate $S_{z_\phi}S_a$ at zero to get a skew-adjoint
derivation $C$. The angle formula gives
$Ca=2z'_0=2u/\sqrt{\alpha\beta}$. Hence $\partial_a u$
is a derivation by \eqref{eq:odd}, as required since $u=F_ab$.
\end{proof}

At opposite points $\alpha=1/s$, so the converse applies for
every $s\ge5$. The exceptional inner product $1/4$ at $s=4$
also occurs in the theory of solid subalgebras of axial algebras
of Jordan type $1/2$ \cite{GSS,Desmet}. For reflection points the
three eigenspaces obey the multiplication rules of that theory
by Lemma~\ref{alg:reflection} and self-adjointness. Here we need
derivations on all of $\cA$, including the directions outside
the subalgebra generated by these points.

\subsection{The Jordan algebra of the reflection points}

Assume $s\ge5$. Let $G$ be the group generated by the exponentials
of skew-adjoint derivations of $\cA$. Put
\[
 \cR=\{g a_p:g\in G,\ p\in S\},\qquad
 J=\operatorname{span}\cR.
\]
Every member of $\cR$ is a reflection axis. The space $J$ is
invariant under every skew-adjoint derivation $D$, by differentiating
$\exp(rD)$ at zero.

\begin{proposition}\label{alg:jordan}
The space $J$ is a Jordan subalgebra of $\cA$. The axes of $\cA$
that lie in $J$ are exactly $\cR$. For $u,v\in J$, the commutator $[T_u,T_v]$ is a
derivation of $\cA$, and $[T_u,T_{u\circ u}]=0$ on $\cA$.
\end{proposition}
\begin{proof}
The original reflection points have inner products $0,1/s,1$.
Choose an open neighbourhood $U$ of their vectors in $\cR$ so
small that all pairwise inner products in $U$ avoid $1/4$ and
$1/2$. Then $U$ spans $J$. Indeed for $a\in U$ and any skew-adjoint
derivation $D$, the curve $\exp(rD)a$ stays in $U$ for small $r$.
Hence $Da\in\operatorname{span}U$. This span is therefore invariant
under all such $D$ and hence under $G$.

For $a,b\in U$ the map $\partial_a b$ is a derivation by
Lemma~\ref{alg:rotation}, or zero if $(a,b)=0,1$.
Bilinearity gives the commutator assertion on $J$. For $a,b\in\cR$,
\[
 a\circ b=(a,b)a+\tfrac12(\partial_a b)a\in J,
\]
so $J$ is closed under multiplication. If an axis $b$ belongs
to $J$, some $a\in\cR$ satisfies $(a,b)>0$ by spanning and
nonnegativity. Unless $a=b$, Lemma~\ref{alg:rotation} rotates
$a$ to $b$ in $G$. This proves the assertion about axes.

For the Jordan identity put $v=u\circ u$ and $D=[T_u,T_v]$.
This skew-adjoint derivation kills $\mathbf1$, so $Du\in B$.
Cyclicity of trace, the product rule and polarization of
\eqref{eq:unital-trace} give
\[
 \operatorname{tr}D^2
 =\operatorname{tr}(T_v[D,T_u])
 =\operatorname{tr}(T_v T_{Du})
 =(\lambda s(s-1)-s+2)(v,Du).
\]
The last inner product vanishes since
$0=(Dv,u)+(v,Du)=3(v,Du)$. Thus $D=0$ by skew-adjointness.
\end{proof}

In particular every point whose vector lies in $J$ is a reflection
point. The linear span of the original reflection points already
determines which points they are.

\subsection{An orthogonal frame of reflection axes}

\begin{lemma}\label{alg:frame}
If $a_1,\ldots,a_r$ is a maximal orthogonal family in $\cR$, then
\[
 r\le s+1,\qquad \sum_{i=1}^r(a_i,b)=1\qquad(b\in\cR).
\]
\end{lemma}
\begin{proof}
Put $e=\sum_i a_i$. Bessel's inequality applied to $\mathbf1$ gives
$r\le s+1$. Since $\mathbf1-e$ is idempotent,
$1-(b,e)=(T_b(\mathbf1-e),\mathbf1-e)\ge0$.
Suppose $(b,e)<1$. If $\alpha=(a_i,b)>0$, we can replace $b$ by
\[
 c=\frac{b-\alpha a_i-F_{a_i}b}{1-\alpha}\in\cR.
\]
Indeed Proposition~\ref{alg:jordan} and Lemma~\ref{alg:rotation}
rotate $a_i$ to $c$ in the two by two algebra.
The new inner product at $i$ is zero. Each other inner product
is divided by $1-\alpha$ since $F_{a_i}a_j=0$ for $j\ne i$.
Their sum is still less than one. Iteration produces a member of
$\cR$ orthogonal to the entire family, contradicting maximality.
\end{proof}

Fix such a family. Abbreviate $T_{a_i},F_{a_i},\tau_{a_i},\partial_{a_i}$
to $T_i,F_i,\tau_i,\partial_i$, respectively. For $i\ne j$,
$\tau_i$ fixes $a_j$ and so commutes with $T_j$ and $F_j$.
In particular $F_iF_j$ projects onto $E_{ij}=\im F_i\cap\im F_j$.
We have
\begin{equation}\label{eq:edge}
 \dim\im F_i=2s(s-2),\qquad \dim E_{ij}=2(s-2).
\end{equation}
The first formula is \eqref{eq:sumF}. For the second,
$\operatorname{tr}(F_iF_j)=4\operatorname{tr}(T_iT_j)$.
By polarization of \eqref{eq:unital-trace} the last trace depends
only on $(a_i,a_j)$ since $(a_i,\mathbf1)=(a_j,\mathbf1)=1$.
We may therefore compute it at two collinear points by
\eqref{eq:collinear}.

\begin{proposition}\label{alg:coordinates}
The algebra $J$ has identity $e=\sum_i a_i$ and orthogonal decomposition
\[
 J=\bigoplus_i\mathbb R a_i\ \oplus\ \bigoplus_{i<j} V_{ij},
 \qquad V_{ij}=E_{ij}\cap J.
\]
For $b\in\cR$ put $\alpha_i=(a_i,b)$. Then
\[
 b=\sum_i\alpha_i a_i+\sum_{i<j}F_iF_j b,\qquad
 \|F_iF_j b\|^2=2\alpha_i\alpha_j .
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{alg:frame}, $\mathbf1-e\perp J$. For $u,v\in J$,
\[
 ((\mathbf1-e)\circ u,v)=(\mathbf1-e,u\circ v)=0,
\]
so $e$ is the identity on $J$. The $T_i$ commute, since $\tau_i$
commutes with $T_j$ and $T_j a_i=0$ for $j\ne i$. On $J$ their
sum is the identity. Thus on a common eigenvector either a single
eigenvalue is one or two are $1/2$, with all others zero. This
gives the decomposition and the expansion of $b$. For the lengths,
$2T_b^2=T_b+b\otimes b$ and $a_i\circ a_j=0$ give
\begin{equation}\label{eq:two-projection}
 \|F_iF_j b\|^2=(F_i b,F_j b)=4(T_b a_i,T_b a_j)=2\alpha_i\alpha_j .
\end{equation}
\end{proof}

We now use the action on $J^\perp$. Say that a skew-adjoint
derivation $D$ has \emph{type $ij$} if
$\tau_i D\tau_i=\tau_j D\tau_j=-D$.

\begin{lemma}\label{alg:tangent}
The derivations of type $ij$ are precisely the $\partial_i u$
for $u\in V_{ij}$. Each satisfies
\[
 Da_i=-Da_j=u,\qquad Da_k=0\quad(k\ne i,j),
\]
and commutes with every $F_k$ for $k\ne i,j$. It kills
$\ker T_i\cap\ker T_j$ and satisfies
\begin{equation}\label{eq:double-sign}
 Dv=(u,v)(a_j-a_i)\qquad (v\in E_{ij}).
\end{equation}
\end{lemma}
\begin{proof}
For $u\in V_{ij}$, $\partial_i u$ is a derivation by
Proposition~\ref{alg:jordan}. Both reflections fix $a_i$ and
negate $u$, giving the required signs. Conversely the signs put
$u=Da_i$ in $E_{ij}$ and invariance puts it in $J$. Now
\eqref{eq:odd} gives $D=\partial_i u$. Thus
$Da_j=-4T_iT_j u=-u$.

By the product rule $D$ commutes with $T_i+T_j$. It sends each of
the sign spaces $(+,+)$ and $(-,-)$ of $\tau_i,\tau_j$ into the
other. On the former $T_i+T_j$ projects onto
$\mathbb R a_i+\mathbb R a_j$, and on the latter it is the identity.
Thus $D$ kills the common kernel, including every other $a_k$,
and maps $E_{ij}$ into $\mathbb R a_i+\mathbb R a_j$. This gives
commutation with $F_k$ by the product rule and \eqref{eq:double-sign}
by skew-adjointness.
\end{proof}

In particular $V_{ij}$ consists exactly of the $u\in E_{ij}$ for
which $\partial_i u$ is a derivation, since $u=(\partial_i u)a_i$.
On $J^\perp$ a derivation of type $ij$ kills both spaces with equal
signs. On the two spaces with opposite signs it is a similarity
if nonzero, as we show next.
\subsection{An algebra of similarities}

Join indices $i,j$ when $V_{ij}\ne0$. We will use three indices
to obtain an associative algebra, then four to compare the two
orders of multiplication. For any chosen set $I$ of $h$ indices
with $3\le h\le s$, put
\[
 H_i=\im F_i\cap\bigcap_{j\in I\setminus\{i\}}\ker F_j
 \qquad(i\in I).
\]
By \eqref{eq:edge}, $\dim H_i\ge 2(s-2)(s-h+1)>0$.

\begin{lemma}\label{alg:path}
Let $D=\partial_i u$ for $u\in V_{ij}$. It maps $\im F_j\cap\ker F_i$
into $\im F_i\cap\ker F_j$, and for $v\in\im F_j\cap\ker F_i$,
\[
 Dv=-2u\circ v,\qquad \|Dv\|^2=\tfrac12\|u\|^2\|v\|^2 .
\]
In particular the space $\mathcal L_{ij}$ of restrictions $D|_{H_j}$
consists of maps $H_j\to H_i$ and has dimension $\dim V_{ij}$.
For distinct $i,j,k\in I$,
\[
 \mathcal L_{ij}^*=\mathcal L_{ji},\qquad
 \mathcal L_{ij}\mathcal L_{jk}\subseteq\mathcal L_{ik}.
\]
\end{lemma}
\begin{proof}
The signs at $i,j$ reverse under $D$, and all other signs are
preserved by Lemma~\ref{alg:tangent}. Differentiate
$a_i\circ v=0$ and $a_j\circ Dv=0$ to obtain
\[
 Dv=-2u\circ v,\qquad D^2v=2u\circ Dv .
\]
Here $v\perp a_i$ because $v\in\im F_j$, and likewise $Dv\perp a_j$.

Now $Du=\|u\|^2(a_j-a_i)$ by \eqref{eq:double-sign}. Consequently
\[
 D^2v=-2(Du)\circ v-2u\circ Dv=-\|u\|^2v-D^2v,
\]
giving the norm formula. As $H_j\ne0$ the restriction determines $u$.

The adjoint relation follows by skew-adjointness. For $D'$ of
type $jk$ the commutator $[D,D']$ has type $ik$, since $D$ commutes
with $\tau_k$ and $D'$ with $\tau_i$. On $H_k$ it agrees with $DD'$,
since $D$ kills $\ker T_i\cap\ker T_j$, which contains $H_k$.
\end{proof}

\begin{lemma}\label{alg:four}
Each component is complete. In a component of size at least three
the spaces $V_{ij}$ have a common dimension $d\in\{1,2,4\}$.
For any $I$ as above in this component, $d\mid\dim H_i$.
After isometric identification of the $H_i$, all $\mathcal L_{ij}$
are the same associative normed algebra. Write $D_{ij}(x)$ for
the unique derivation of type $ij$ that acts as $x$ from $H_j$
to $H_i$. For distinct $i,j,k\in I$,
\begin{equation}\label{eq:compose}
 [D_{ij}(x),D_{jk}(y)]=D_{ik}(xy).
\end{equation}
\end{lemma}
\begin{proof}
Every nonzero map in $\mathcal L_{ij}$ is a scalar times an
isometry onto the target, by Lemma~\ref{alg:path} in both
directions. On a triple, two edges thus give the third by
composition.

Fix an index in $I$ and identify all $H_i$ with its space by
isometries chosen from the corresponding $\mathcal L_{ij}$.
By adjoints and composition every $\mathcal L_{ij}$ now contains
the identity. Composing with these identities on either side
allows either index to be changed, so all the spaces coincide.
Their common space is an associative algebra with identity $\iota$,
and the bracket formula follows by restriction to $H_k$ as in
Lemma~\ref{alg:path}. For a fixed unit vector $v$, the norm
$\|x\|=\|xv\|$ is Euclidean and multiplicative. The dimension
$d$ divides $\dim H_i$, since for nonzero $w$ the vectors $xw$
form an invariant subspace of dimension $d$ with invariant
orthogonal complement.

A unit vector $x$ in the algebra perpendicular to $\iota$ is skew-adjoint
by expanding the norm identity for $\iota+tx$. Hence $x^2=-\iota$.
By polarization, orthogonal elements perpendicular to $\iota$ anticommute.
If $d\ge3$ choose two orthogonal unit vectors $x,y$ perpendicular to
$\iota$. Then $\iota,x,y,xy$ are orthonormal. Any unit vector perpendicular
to all four would anticommute with $x,y,xy$ while commuting with $xy$
by associativity. This is impossible. Thus $d=4$ in this case, and
overlapping triangles give the assertion on a whole component.
\end{proof}

\subsection{Two orders of multiplication}

For $s$ orthogonal reflection axes the first two traces suffice
to determine the possible signs on the whole algebra.

\begin{lemma}\label{alg:complement}
Choose $s$ axes of the frame and let $c=\mathbf1-\sum_{i=1}^s a_i$.
On the orthogonal complement of $a_1,\ldots,a_s,c$, every common
eigenvector of $F_1,\ldots,F_s$ has exactly one or two eigenvalues
equal to one. In particular every other $F_k$ among these $s$
projections kills $E_{ij}$.
\end{lemma}
\begin{proof}
The vector $c$ is an idempotent with $(c,\mathbf1)=(c,c)=1$.
Thus $T_c$ and the multiplier at a point have the same trace
and square trace by \eqref{eq:unital-trace}. In particular
\[
 \operatorname{tr}(2T_c^2-T_c)=1.
\]
All eigenvalues of $T_c=I-\sum_i T_i$ are half-integers since
the $T_i$ commute. Thus $2T_c^2-T_c$ is positive semidefinite,
and $c$ accounts for its entire trace. Off $c$ only $0,1/2$
can occur for $T_c$. Off the $a_i$ as well, $T_c=I-\tfrac12\sum_i F_i$,
giving the assertion.
\end{proof}

\begin{lemma}\label{alg:large}
If a component has size at least $s$, its algebra of similarities
is commutative and $d\le2$.
\end{lemma}
\begin{proof}
Use $s$ indices in the component in Lemma~\ref{alg:four}. Write
\[
 W_{ij}=E_{ij}\cap J^\perp=E_{ij}\ominus V_{ij}.
\]
These spaces have dimension $2(s-2)-d>0$. On $W_{ij}$ precisely
$F_i,F_j$ act as the identity by Lemma~\ref{alg:complement}.
Every derivation used here preserves $J^\perp$. A nonzero
derivation of type $ki$ therefore maps $W_{ij}$ isomorphically
onto $W_{kj}$ when $k\ne i,j$, by the signs and
Lemma~\ref{alg:path}. A derivation with both indices in $\{i,j\}$
or both outside kills $W_{ij}$ by Lemma~\ref{alg:tangent}.

Consider $A(x)=D_{31}(x)|_{W_{12}}\colon W_{12}\to W_{23}$.
Apply \eqref{eq:compose} with intermediate index $4$ and then
with intermediate index $2$. On $W_{12}$ the first bracket loses
its second term, the second bracket its first. Thus
\[
 A(xy)=D_{34}(x)D_{41}(y)|_{W_{12}}
      =-D_{21}(y)D_{32}(x)|_{W_{12}} .
\]
In the first factorization the intermediate space is $W_{24}$,
in the second it is $W_{13}$. Each factor at the identity $\iota$ is
invertible between the indicated spaces. Inserting its inverse gives
\[
 A(x)A(\iota)^{-1}A(y)=A(xy)=A(y)A(\iota)^{-1}A(x).
\]
Thus $A(xy)=A(yx)$. As $A$ is injective by the norm formula, the
algebra is commutative. Two orthogonal unit vectors perpendicular
to $\iota$ would anticommute, so $d\le2$. This gives commutativity
for every choice of $I$, since an algebra of dimension at most
two with identity is commutative.
\end{proof}
\subsection{Counting reflection points}

\begin{proposition}\label{alg:count}
The vectors $e_p$ with $p\in S$ span a space of dimension at most
\[
 f=s(s+2).
\]
\end{proposition}
\begin{proof}
The nonzero coordinates $(a_i,a_p)$ of each $p\in S$ lie in a
single component, by Proposition~\ref{alg:coordinates}.
If a component has $h<s$ indices and accounts for $n$ points,
take the inner product of the sum of their $a_p$ with the sum
of the $h$ axes. It is $n$, by Lemma~\ref{alg:frame}. Thus
\[
 n^2\le h\left(n+\frac{n(n-1)}s\right),\qquad
 n\le\frac{h(s-1)}{s-h}.
\]
If every component has size less than $s$, summing gives at most
$r(s-1)\le s^2-1$ points.

Otherwise there is at most one index outside the large component,
since $r\le s+1$. Lemmas~\ref{alg:four} and~\ref{alg:large} give
$d\le 2$. By Proposition~\ref{alg:coordinates} all the $a_p$
lie in a space of dimension at most $r+2\binom r2=r^2$.
Project this space orthogonally to $B=\mathbf1^\perp$ to obtain
the $e_p$ up to scaling. For $r=s+1$ we lose a dimension since
$\sum_i a_i=\mathbf1$ by equality in Bessel's inequality. For
$r\le s$ the unprojected bound already suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{alg:failures}]
Let $n=|S|$ and take the Gram matrix $K$ of the unit vectors
$e_p/\sqrt{s}$ in $B$ for $p\in S$. Its off-diagonal entries
are $-1/s$ and $1/s^2$. The polynomial
\[
 (z+1/s)(z-1/s^2)=z^2+\frac{s-1}{s^2}z-\frac1{s^3}
\]
vanishes at both. Sum it over the entries of $K$. The linear
term contributes a nonnegative multiple of the squared length
of the sum of the unit vectors. Hence
\[
 \frac{n^2}{f}\le\operatorname{tr}K^2
 \le\frac{n^2+n(s+1)^2(s-1)}{s^3},
\]
where the first inequality is Cauchy--Schwarz on the eigenvalues,
using Proposition~\ref{alg:count}. Since $s^3-f=s(s+1)(s-2)$,
we get $n\le(s+2)(s^2-1)/(s-2)$.

In case of equality, $K\mathbf1=0$ and all nonzero eigenvalues
of $K$ equal $n/f$. If $A_S$ is the adjacency matrix on $S$, then
\[
 s^2K=(s^2-1)I+J-(s+1)A_S .
\]
It follows that on the image of $K$, $A_S$ has eigenvalue
\[
 s-1-\frac{s^2n}{(s+1)f}=-\frac{2(s-1)}{s-2}.
\]
This is impossible since a rational eigenvalue of an integral
matrix is an integer and $s-2>2$.

At five the strict bound gives $n\le55$. Thus $b\ge456-55=401$
and Proposition~\ref{alg:five-weight} gives $N\ge\lceil32\cdot401/5\rceil=2567$.
\end{proof}
\subsection{A local form of the bound}

One can also start the frame with any two reflection points $i,j$
of a line $\ell$. Then $V_{ij}$ controls each of the other parts of
the line cover separately.

\begin{corollary}\label{alg:local-count}
For $r\in\ell\setminus\{i,j\}$ let $X_r$ be the points off $\ell$
projecting to $r$. Then
\[
 |S\cap X_r|\le\tfrac12s^2\dim V_{ij}.
\]
The inequality is strict when $s=5$ and $\dim V_{ij}=2$.
If three points of $\ell$ are reflection points and two of their
three spaces $V_{ij}$ are nonzero, all three have a common dimension
$d$ dividing $2(s-2)$.
\end{corollary}
\begin{proof}
At $x\in S\cap X_r$, Proposition~\ref{alg:coordinates} gives a
projection of $a_x$ onto $V_{ij}$ of squared length $2/s^2$.
For $v\in V_{ij}$, $F_r v=0$ since in \eqref{eq:sumF} the projections
at $i,j$ already account for the full sum. Thus \eqref{eq:residual}
at $r$ gives $\sum_{x\in X_r}(v,a_x)^2=\|v\|^2$, using $v|_\ell=0$.
Summing over an orthonormal basis of $V_{ij}$ proves the bound.

Suppose equality holds in the plane at five. Normalize the
projections for the 25 reflection points in $X_r$ to unit vectors
$w_x=(s/\sqrt{2})F_iF_j a_x$. The other projections onto $V_{ij}$
are zero by equality, so
\[
 \sum_x w_x\otimes w_x=\tfrac{25}2 I_{V_{ij}},\qquad
 n_{xy}=10(w_x,w_y)=s^3(F_i a_x,F_j a_y)\in\mathbb Z .
\]
Indeed the two projections commute, and \eqref{eq:opposite}
expresses $sF_i a_x$ as an integral combination of point vectors
and $\mathbf1$. Their pairwise inner products are multiples of $1/s$.

Fix one vector $w$ and write $n_x=10(w,w_x)$. Then
$\sum_x n_x^2=\sum_x(100-n_x^2)=1250$. Some $n_x$ is odd,
as $4\nmid1250$. The vanishing Gram determinant of $w,w_x,w_y$
gives
\[
 (100-n_x^2)(100-n_y^2)=(10n_{xy}-n_xn_y)^2.
\]
The squarefree part of $100-n_x^2$ is $3$ modulo $4$. It divides
each $100-n_y^2$ and hence $1250=2\cdot5^4$, a contradiction.

For the last assertion choose a fourth point $c$ of $\ell$.
In Lemma~\ref{alg:path} restrict the maps further to
$H_j\cap\im F_c=E_{jc}$. Indeed $F_i,F_k$ kill $E_{jc}$ by the
same sum argument, and each derivation of type $ij$ kills $a_c$
because $a_c\in\ker T_i\cap\ker T_j$. Hence it commutes with $F_c$.
The restrictions still give the algebra of Lemma~\ref{alg:four},
now acting on $E_{jc}$ of dimension $2(s-2)$ by \eqref{eq:collinear}.
\end{proof}
\section{Words, spans and full subquadrangles}\label{sec:words}

A matching specifies where one point projects. We now record
where a whole line projects. Forgetting the sheets gives an
array at $\ell$. Its repeated rows measure spans, and its
components detect subquadrangles.

\subsection{Words and spans}

The \emph{word} of a line skew to $\ell$ records its common transversals
with $\ell$ in order along $\ell$. The \emph{span} of two skew lines
consists of the lines that meet every common transversal. Dually the
span of two opposite points consists of the common neighbours of all
their common neighbours. We call the common neighbours of the original
pair its \emph{centres}.

\begin{lemma}\label{c:array}
At any line of a $\GQ(s,t)$ the $st^2$ words form an orthogonal array
of strength two and index $s$. Each of the $s+1$ coordinates uses $t$
symbols. A word of multiplicity $m$ gives a line pair with span size $m+1$.
\end{lemma}
\begin{proof}
A line skew to $\ell$ meets exactly one symbol at each coordinate by
projection. Two symbols in distinct parts have $s+1$ common transversals.
One is $\ell$ and the others miss $\ell$ by projection onto either
symbol. Thus each pair of entries occurs exactly $s$ times.
This gives the array property and the total. The span consists of $\ell$
and the lines with the given word.
\end{proof}

For $s\le t$ a line is \emph{regular} if each word that occurs at it
has multiplicity $s$. Equivalently its span with any skew line has
size $s+1$. We can permute coordinates and rename the symbols within
each coordinate separately. These changes of labels require no
automorphism of the quadrangle.

\begin{lemma}\label{c:agreements}
Let $L,M$ be distinct lines skew to $\ell$. The agreements of their
words count the common transversals of $\ell,L$ that meet $M$.
If there are at least two agreements, $L$ and $M$ are skew.
\end{lemma}
\begin{proof}
An agreement specifies precisely such a transversal.
If $L$ and $M$ meet at $x$, every common transversal of $L,M$ distinct
from them passes through $x$. Only one line through $x$ meets $\ell$.
\end{proof}
\subsection{Two consequences of the array at a line}

Here and below we allow repeated rows in an orthogonal array. In an
array of strength two and index $\lambda$, each assignment to two
positions occurs in exactly $\lambda$ rows. The words at a line have
length $s+1$, alphabet size $t$ and index $s$. Dually, projection
of the opposites of a point $p$ onto the lines through $p$ gives
an array of length $t+1$, alphabet size $s$ and index $t$.
At $t=s^2$ this has strength three. Any three prescribed letters in
different positions have the centre $p$ and $s$ others by
Corollary~\ref{ev:triple}. All the latter are opposite $p$.

\begin{lemma}\label{arr:projection}
In an orthogonal array of strength two with $k$ positions, $q$ letters
and index $\lambda$, let $N$ record incidence of rows with
position-letter pairs. The matrix
\[
 M=NN^\top-\frac{k-1}{q}J
\]
is $\lambda q$ times the orthogonal projection onto the span of the
columns of $N$. In particular, the average number of agreements
across any nontrivial partition of the rows into two sets is at least
$(k-1)/q$. If $k=q+1$, and no two rows across the partition agree
twice, then all cross pairs agree exactly once.
\end{lemma}
\begin{proof}
At any one position the $q$ columns are orthogonal, have squared norm
$\lambda q$ and sum to $\one$. By strength two, contrasts from
different positions are orthogonal. Thus $NN^\top/(\lambda q)$ adds
the $k$ projections onto the respective column spaces. Only the
constants have been counted more than once. Subtracting $k-1$ copies
of their projection gives the formula.

For the indicator $z$ of one side of the partition,
\[
 z^\top M(\one-z)=\lambda q\|z\|^2-z^\top Mz\ge0.
\]
Each summand across the partition is the number of agreements minus
$(k-1)/q$. This proves both assertions.
\end{proof}

For example, an array with $k=q$ and $\lambda=1$ completes uniquely,
up to names, to the array of an affine plane. Indeed
$I-M/q$ is a projection with diagonal $(q-1)/q^2$. Two distinct
rows agree at most once. If they agree nowhere the corresponding
off-diagonal entry equals the diagonal, so the two projected unit
vectors coincide. Thus equality or nonagreement partitions the rows
into classes, each of size $q$ since each row agrees somewhere with
$q(q-1)$ others. Appending the class as a new entry gives exactly one
agreement per pair. Fixing a letter at a position gives a line, and
each position gives a parallel class.

\begin{proposition}\label{arr:full}
Choose $u$ symbols at each position of the array at $\ell$, where
$1\le u<t$. There are at most $su^2$ words entirely among the chosen
symbols. Equality holds precisely when the chosen symbol lines belong
to a full subquadrangle of order $(s,u)$ through $\ell$. Here
\emph{full} means that the subquadrangle contains every point of
each of its lines. We allow $u=1$, which gives a grid.

For such a subquadrangle $Y$ we have $t\ge su$. Each exterior point
meets $Y$ in an ovoid of contacts of size $su+1$. Equality $t=su$
holds precisely when every ambient line meets $Y$.
\end{proposition}
\begin{proof}
Count on any two positions. Equality means that all $s$ occurrences
of every chosen pair, in any two positions, stay within the choices.
Take $\ell$, the chosen symbols and the lines of these words. Include
all points of the chosen symbols. Every chosen word lies on these
points. For a point off $\ell$ in a chosen fibre, choose a different
position. The $u$ chosen symbols there each give a matched edge from
the point. The corresponding $u$ lines are distinct and give all
the chosen words through it. There are therefore $u+1$ selected
lines per point. From any one selected line the other
$(s+1)su$ points are all reached on these lines, since unique
projection prevents repetition. This proves the subquadrangle
axiom. Conversely a full subquadrangle has $su^2$ lines skew to
$\ell$ by Lemma~\ref{c:array} inside it.

An ambient line through two points of $Y$ belongs to $Y$ by uniqueness
of projection inside and outside $Y$. Thus the neighbours in $Y$ of
a point outside it form an ovoid, by projection to each line. Counting
flags gives $su+1$ points in this ovoid. They require distinct lines
through the exterior point, giving the bound and its equality condition.
\end{proof}

One can also read the bound directly in the array. Every outside
word uses at most one chosen symbol. Counting the uses of these
symbols outside gives
\[
 (s+1)su(t-u)\le s(t^2-u^2).
\]
\subsection{Components of the agreement graph}

Join two rows of the array at $\ell$ when they agree in at least
two positions. We continue to treat repeated rows as distinct.

\begin{proposition}\label{arr:component}
For a full subquadrangle of order $(s,u)$ on $\ell$ with $u<s$,
the words of its lines skew to $\ell$ form exactly one connected
component. In particular two skew lines determine at most one
such subquadrangle, even if $u$ is unspecified.

If every skew pair is contained in a full subquadrangle of the
same order $(s,u)$ with $u<s$, then
\begin{equation}\label{eq:subquad-count}
 u\mid t,\qquad u(u+1)\mid t(t+1),\qquad
 \frac{t^2(t+1)(st+1)}{u^2(u+1)(su+1)}\in\mathbb Z .
\end{equation}
\end{proposition}
\begin{proof}
No outside word agrees twice with a word of the subquadrangle
by Proposition~\ref{arr:full}. Inside, any cut has average
agreement at least $s/u>1$ by Lemma~\ref{arr:projection}.
Thus these words form a component. They recover all its symbols,
and hence the entire subquadrangle. This proves uniqueness.

For fixed $\ell$ each component now has $su^2$ words out of
$st^2$, so $u^2\mid t^2$. For two opposite points, there are
$t(t+1)$ skew pairs consisting of one line through each point.
Indeed for each of the $t+1$ first lines exactly one second line
meets it. Each subquadrangle containing both points accounts
for $u(u+1)$ such pairs. Finally count all ordered skew pairs.
There are $(t+1)(st+1)st^2$ in the quadrangle and
$(u+1)(su+1)su^2$ per subquadrangle.
\end{proof}
\subsection{Two bounds for spans}\label{sec:spanbound}

Let $p,x$ be opposite. Put $m+1$ equal to the size of their span.
By duality, $m$ is the multiplicity of the word of $x$ at $p$.
The classical bound of Thas \cite[1.4.2(ii)]{PT} is
\begin{equation}\label{eq:thas}
 mt\le s^2.
\end{equation}
In the coordinates of Section~\ref{sec:setup}, sum the vectors
$e_z$ over the span and over the $t+1$ centres separately.
Each set is independent and all cross pairs are adjacent. Thus
Cauchy--Schwarz for these two sums reads
\[
 (s^2+m)(s^2+t)\ge s^2(m+1)(t+1).
\]
The difference is $(s^2-1)(s^2-mt)$.

We can use a lower bound on \emph{all} the spans to obtain
another upper bound on each one.

\begin{proposition}\label{arr:span}
Suppose every opposite point pair in a $\GQ(s,t)$ has span of size
at least $d+1$, where $1\le d<t$. For each such pair with span
of size $m+1$,
\begin{equation}\label{eq:spanbound}
 (m-d)(t-d)\le (t-s-d+1)(t-sd)+(s-d^2)(s-1).
\end{equation}
Equality holds precisely when each different word at $p$ agrees
with the word of $x$ in one or $d+1$ places.
In particular every $\GQ(s,2s)$ has an opposite point pair with
span of size at most three.
\end{proposition}
\begin{proof}
For each $y$ opposite $p$, including $x$, let $a_y$ count the
agreements of $x,y$ on the $t+1$ lines through $p$. The agreeing
letters are the common neighbours of $p,x,y$. If there are at
least two, they are opposite and their whole span consists of
common neighbours of $p,x,y$. Thus $(a_y-1)(a_y-d-1)\ge0$.

Exactly $m$ rows have $a_y=t+1$. By strength two the respective
sums of $1,a_y,a_y(a_y-1)$ are $s^2t,(t+1)st,(t+1)t^2$. Hence
\[
 (t+1)t^2-(d+1)(t+1)st+(d+1)s^2t
 =\sum_y(a_y-1)(a_y-d-1)\ge mt(t-d).
\]
Divide by $t$ and subtract $d(t-d)$. Equality requires every other
row to contribute zero. For $t=2s$ and $d=3$ the right side of
\eqref{eq:spanbound} is $9-8s<0$, giving the last assertion.
\end{proof}

\subsection{When every skew pair lies in a subquadrangle}

We now consider equality $t=su$ in Proposition~\ref{arr:full}.
The following result derives the two orders from $u$ alone.

\begin{theorem}\label{arr:hermitian}
Suppose $1<u<s$, $t=su$ and every skew pair of lines of a
$\GQ(s,t)$ belongs to a full subquadrangle of order $(s,u)$.
Then $s=u^2$ and $t=u^3$. At each line the subquadrangles
through it form the points of an affine plane of order $s$.
Every opposite point pair has span of size $u+1$. In particular
the quadrangle is $H(4,u^2)$.
\end{theorem}

\begin{proof}
Call the $u+1$ lines through a point in one of these subquadrangles
a pencil of that subquadrangle. We use three properties.

\smallskip
\noindent\emph{Intersection along a line.}
Let $Y,Z$ be distinct subquadrangles on $\ell$. Any point $x$
of $Z$ off $\ell$ lies on a line of $Z$ skew to $\ell$. This line
meets $Y$ by $t=su$. Joining the point of contact to its projection
on $\ell$ gives a line other than $\ell$ in both $Y$ and $Z$.
All such common lines meet $\ell$ at the same point $c$, since two
skew lines determine their subquadrangle by
Proposition~\ref{arr:component}. Now take any line of $Z$ through
$c$ other than $\ell$ and take $x$ on it off $c$. The line through
$x$ skew to $\ell$ can meet the common pencil only at $x$, by
projection of $c$ onto this line. Hence $x\in Y$.
Conversely every common point off $\ell$ projects to $c$.
So $Y\cap Z$ consists of precisely the common pencil at $c$.

\smallskip
\noindent\emph{All pencils on a line.}
There are $s^2$ subquadrangles on $\ell$, by counting skew lines
as in Proposition~\ref{arr:component}. Through $\ell$ and a given
line meeting it there are $s$ subquadrangles, by counting words
with a given letter, $st$ in the full array and $su$ in each
component. These $s$ subquadrangles share a pencil at the point
of intersection. At any other point of $\ell$ their lines off
$\ell$ partition the $t=su$ choices by the intersection property.
Thus for each $c\in\ell$ the pencils at $c$ partition the $s^2$
subquadrangles into $s$ classes of size $s$. Any two subquadrangles
are together in exactly one class. These classes are the lines of
the asserted affine plane, with parallel classes indexed by $c$.

\smallskip
\noindent\emph{Propagation of common neighbours.}
Suppose three pairwise opposite points $p,x,y$ and two of their
common neighbours $c,d$ belong to $Y$. We claim that $x,y$ have
the same projection on every line $L$ through $p$.

First let $L$ lie outside $Y$. By the partition just proved on
$pc$, there is a subquadrangle $Z_c$ containing $L$ and the pencil
of $Y$ at $c$. Similarly obtain $Z_d$. Both contain $x,y$.
They are distinct, since their intersections with $Y$ are different
pencils. Thus $Z_c\cap Z_d$ is a pencil on $L$. Its centre is the
common projection of $x,y$ on $L$.

This proves the claim outside $Y$. Fix one such $L$ and denote
the new common neighbour by $w$. Now $Z_c$ contains $p,x,y$ and
two common neighbours $c,w$. Apply the same argument outside
$Z_c$. This covers every line of $Y$ through $p$ except $pc$,
where the projections already agree.

Finally take any opposite $p,x$. A subquadrangle $Y$ through
them exists by taking skew lines through them. Choose two of their
common neighbours $c,d$ in $Y$. Each of the $u+1$ common neighbours
of $c,d$ inside $Y$ belongs to the ambient span of $p,x$, by the
claim applied to each third point $y$. Hence $m\ge u$. Now
\eqref{eq:thas} and Higman's bound inside $Y$ give
\[
 su^2\le mt\le s^2\le su^2 .
\]
Thus $m=u$, $s=u^2$ and $t=u^3$. Equivalently the right side of
\eqref{eq:spanbound} for $d=u$ reduces to $(s-u^2)(s-1)$,
so the array count also gives $s\ge u^2$ and equality forces
the two agreement numbers.

For these orders the characterization of Thas and Van Maldeghem
\cite[Appendix~B]{TVM} applies. It requires a proper subquadrangle
of order $(u^2,t')$ with $t'>1$ through every skew pair. Here we
can take $t'=u$.
\end{proof}
\subsection{Ovoids of a full subquadrangle}\label{sec:subquad}

Let $Y$ be a proper full subquadrangle of order $(s,u)$. For
$x\notin Y$ let $O_x$ denote its ovoid of contacts in $Y$.
Each pair of opposite points in $Y$ belongs to exactly $d=t-u$
of the $O_x$, counted with multiplicity. Indeed its $t+1$ common
neighbours include $u+1$ in $Y$.

Fix $p\in Y$. Each of the $d$ lines $L$ on $p$ outside $Y$ gives
a partition of the opposites of $p$ in $Y$. Its $s$ parts are
$O_x\setminus\{p\}$ for $x\in L\setminus\{p\}$, by projection onto
$L$. Call this collection of $d$ partitions the \emph{star} at $p$.
A star is \emph{constant} if all its partitions coincide.

\begin{proposition}\label{sub:bound}
On the residual space $R_p^Y$ of $Y$, let $D_L$ be the orthogonal
projection onto the span of differences of indicators of the parts
from $L$. Then
\[
 \sum_{L}D_L\ \le\ \frac{s+u}{u}\,I .
\]
Equality holds at $t=s^2$. For a constant star this implies
$t-u\le 1+s/u$.
\end{proposition}
\begin{proof}
Use the ordinary sum inner product on the functions on $Y$.
Each difference belongs to $R_p^Y$, as the two ovoids have the
same sum on every line and agree on $p^\perp$ in $Y$. Write
$\Delta_Y=(s+1)(s+u)/s$. The map
\[
 T f=\Delta_Y^{-1/2}\sum_{z\in Y}f(z)e_z
\]
embeds the balanced functions on $Y$ isometrically in the ambient
$B$ with its normalized inner product. Indeed the evaluations
restricted to $Y$ have exactly the same Gram entries, and
$(Tf)|_Y=\sqrt{\Delta_Y}f$.

Take $f\in R_p^Y$. For $x\in L\setminus\{p\}$ we have
\[
 (Tf)(x)=-\frac{s+1}{s\sqrt{\Delta_Y}}\sum_{z\in O_x} f(z).
\]
The $s$ sums for $L$ add to zero. Since the parts have size $su$,
the sum of the squares of these sums is $su\|D_L f\|^2$. Consequently
\eqref{eq:residual} at $p$ gives the identity
\begin{equation}\label{eq:restriction}
 \|F_pTf\|^2=\|f\|^2-\frac{u}{s+u}\sum_L\|D_Lf\|^2 .
\end{equation}
This proves the bound and equality at $t=s^2$. For a constant
star the projections have a common image of dimension $s-1$.
\end{proof}

\begin{corollary}\label{m:constant}
Suppose $s\ge3$ and a proper full subquadrangle of order $(s,u)$
has a constant star. Then $u=1$ and $t=s$ or $s+2$.
\end{corollary}
\begin{proof}
Propositions~\ref{arr:full} and~\ref{sub:bound} give
$(s-1)u\le t-u\le1+s/u$. For $u\ge2$ this would imply
$s\le u/(u-1)\le2$. For $u=1$ we obtain $s\le t\le s+2$.
The intermediate value is impossible since $2s+1$ is coprime to
$s(s+1)$ and would have to divide $s+2$ by \eqref{eq:divisibility}.
\end{proof}
\section{Grids and arcs}\label{sec:arcs}

We now take $u=1$ in Section~\ref{sec:subquad}. In this case
the star partitions are decompositions of a square into
permutations. Constancy of the stars will give an affine plane.

\subsection{A square of permutations}

A \emph{full grid} in a $\GQ(s,t)$ consists of $s+1$ mutually skew rows and $s+1$ mutually skew columns with all cross intersections.
We call its $(s+1)^2$ points \emph{cells}.
The grid has no further edges by projection onto rows.
A line other than a grid line meets the grid in at most one point.

\begin{lemma}\label{r:twopoints}
Suppose $s\ge3$ and $s-1$ mutually skew rows of a $\GQ(s,t)$
have $s+1$ common transversals. Either the rows extend to a full
grid or the two unused points on each transversal together induce
$K_{s+1,s+1}$.
\end{lemma}
\begin{proof}
Use the transversals as columns. Projection between any two columns
matches their unused pairs. If three unused points form a triangle,
they lie on distinct columns. On every other column two of them
project to the same unused point. That point must lie on the line
of the triangle. This gives one further row, and the last points
form a clique by the matchings, giving the final row.

Otherwise the unused points, including the edges within columns,
give a triangle-free graph of degree $s+1$ on $2(s+1)$ vertices.
The neighbourhoods of the ends of an edge are disjoint independent
sets filling the graph. Regularity gives the complete bipartite graph.
\end{proof}

\begin{lemma}\label{r:grid}
For a full grid in a $\GQ(s,t)$ each exterior point gives a permutation of the columns by its contacts in row order.
Two adjacent exterior points share exactly the grid contacts on their common line.
Two cells in different rows and different columns have $t-1$ common exterior neighbours.

At any cell $p$ each of the $t-1$ other lines through $p$ partitions the opposite $s$ by $s$ square into $s$ permutations.
\end{lemma}
\begin{proof}
An exterior point sees each row and each column once.
A common neighbour of two adjacent points lies on their line.
Two nonadjacent cells have $t+1$ common neighbours, of which two are the other corners of their rectangle.

On each additional line through $p$, all $s$ exterior points see $p$.
Their other contacts lie off its row and column.
These permutations are disjoint by unique projection onto the line.
They thus partition the square.
\end{proof}

These partitions constitute the star of Section~\ref{sec:subquad}.
We may permute rows and columns independently, exchange the two
families and order the lines in the star arbitrarily.
\subsection{When the stars are constant}

Put $q=s+1$. Directions of an affine plane mean parallel classes.

\begin{proposition}\label{m:fivegrids}
Let $\Pi$ be a full grid in a $\GQ(s,t)$, with $s\ge3$. If all
its stars are constant, its lines and distinct exterior permutations
give an affine plane of order $q$.

If $t=s+2$, the points of the quadrangle then split into $q$ full
grids including $\Pi$. The $q^3$ remaining lines meet every grid
once. Each other grid gives one direction on $\Pi$.
If every grid in the splitting has constant stars, this description
holds from each of them.
\end{proposition}
\begin{proof}
Each permutation that occurs has multiplicity $t-1$, since it
occurs once on each of the $t-1$ external lines at any cell on it. By Lemma~\ref{r:grid},
every pair of cells is now on exactly one of the proposed lines.
These sets of size $q$ form an affine plane. Indeed each point lies
on $q+1$ lines, and for a line missing the point exactly $q$ of
those meet it.

Suppose $t=s+2$. A line missing $\Pi$ gives $q$ disjoint permutations
and thus a parallel class. Each direction other than the two grid
directions accounts for $q^2$ exterior points. Each such point lies
on exactly two lines missing $\Pi$, so the direction accounts for
$2q$ lines. Their intersection graph is $q$-regular and triangle-free,
since three pairwise intersecting lines would concur. The
neighbourhoods of the ends of an edge are disjoint independent
sets filling this graph. Thus the graph is $K_{q,q}$ and gives
another full grid.

Together these grids partition the points. Every other line meets
each grid at most once, hence exactly once. Each point of $\Pi$
is on $q$ of these transversals, so there are $q^3$. From any other
grid the lines missing it are precisely the grid lines in the
remaining grids. Their connected components under intersection
recover those grids.
\end{proof}

\subsection{Recovering an arc from some of the grids}

For the rest of this section we work with a splitting as in
Proposition~\ref{m:fivegrids}. We call a grid \emph{constant}
when all its stars are constant. Two grids are \emph{linked}
if the edges between them form $q$ disjoint copies of $K_{q,q}$.

\begin{theorem}\label{arc:prime}
Let $q\ge5$ be prime. A $\GQ(q-1,q+1)$ with such a splitting comes
from a $q$-arc in $\mathrm{PG}(2,q)$ under either of the following
hypotheses.
\begin{enumerate}
\item Four of the grids are constant.
\item Two grids are constant and their affine planes are Desarguesian.
\end{enumerate}
In either case all the grids of the splitting are constant.

More precisely, represent the arc by $q$ one-dimensional subspaces
$K_i$ of $\fld_q^3$, no three in a plane. Grid $i$ consists of the
cosets of $K_i$. Its two directions of grid lines are the directions
in the quotient other than the images of the $K_j$ for $j\ne i$.
A vector gives a transversal by taking its coset at each $i$.
Conversely every such arc gives a quadrangle of this form.
\end{theorem}

\paragraph{Two grids give coordinates.}
For a linked pair $i,j$, label its $q$ complete bipartite components.
The label $ij$ on a transversal can be read at either end.
On $\Pi_i$ these labels partition the grid into a parallel class
of $q$ permutations, one for each possible value.
Distinct linked neighbours of $\Pi_i$ give orthogonal classes.
Indeed two cells in one such permutation already have all $q$
of their exterior common neighbours in $\Pi_j$ by
Lemma~\ref{r:grid}. Thus two letters from different classes
specify one point.

A constant grid is linked to every other grid. Each other grid
gives a direction of its affine plane by Proposition~\ref{m:fivegrids},
and each permutation in that direction has multiplicity $q$.
In particular take constant grids $1,2$, and let $x$ be the
label on $12$. Choose coordinates $(x,y)$ and $(x,z)$ for their
points using one further direction in each. All triples $(x,y,z)$
occur on exactly one transversal because the two points are
adjacent. For each $h>2$ the two labels $1h,2h$ determine its
point on that transversal. Call the set of transversals through
one grid point its \emph{fibre}. In particular, for any three pairwise linked grids the
three pair labels specify a unique transversal. Two of the labels
at either of the first two grids give its point, and the shared
label makes those two points adjacent.

\paragraph{The group argument.}
Suppose $1,2,3$ are constant and take $y,z$ to be the labels on
$13,23$. The fibres over the first three grids are the coordinate
lines. The next lemma uses no primality assumption.

\begin{lemma}\label{arc:net}
For $h\notin\{1,2,3\}$ the permutations of the three alphabets
acting coordinatewise and fixing each fibre over $\Pi_h$ setwise
form a group $G_h$ of order $q$, regular on each alphabet.

If two such grids $h,k$ are linked, the group generated by $G_h,G_k$
acts regularly on any two coordinates. In particular it has
order $q^2$.
\end{lemma}
\begin{proof}
The labels on $1h,2h,3h$ have the form $A(x,y),B(x,z),C(y,z)$,
with
\[
 D(A(x,y),B(x,z))=C(y,z).
\]
All four functions are Latin squares since two directions determine
the point. Choose $x=0$ and label the outputs so that
$A(0,y)=y$, $B(0,z)=z$. Then $D=C$. The pairs of permutations
$(g,h')$ satisfying $C(gy,h'z)=C(y,z)$ form a group acting freely
on either alphabet. Indeed fixing one $y$ forces $h'$ to be the
identity by its row, and then $g$ by the columns. There are exactly
$q$ pairs since $x$ exhibits the $q$ different pairs
$(A(x,\cdot),B(x,\cdot))$.

Each such pair acts on $y,z$. Act on the index $x$ of a pair by
right multiplication by the inverse of the acting pair. This
preserves $A(x,y),B(x,z)$ and hence every fibre at $\Pi_h$.
Conversely preservation of $C$ forces the pair and preservation
of $A$ forces the permutation on $x$. This proves the first assertion.

For the second assertion, both groups preserve the label on $hk$.
This label is a bijection in each coordinate with the other two
fixed. For instance, fixing $x,y$ fixes the point of $\Pi_1$,
and the $q$ transversals through it take all labels on $hk$ by
the three-grid argument at $1,h,k$. Therefore a group element
fixing a value of $x$ and a value of $y$ fixes every $z$. The
same argument with $x,z$ and then $y,z$ shows that it is the
identity.

On $(x,y)$ the $G_h$-orbits are exactly the lines of direction
$1h$ in $\Pi_1$, by regularity and invariance of $A$. The
$G_k$-orbits similarly give direction $1k$. The two directions
meet, so one step of each kind reaches any pair. This proves
regularity, and the other choices of two coordinates are symmetric.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{arc:prime}, first hypothesis]
Let grid $4$ also be constant. Identify the three alphabets with
$\fld_q$ so that $G_4$ acts by simultaneous translation. For every
$h>4$ the group generated by $G_4,G_h$ is abelian, since a group
of order $q^2$ has nontrivial centre and hence cyclic quotient by
its centre. A permutation commuting with all translations is a
translation. Thus every $G_h$ acts by translations on $\fld_q^3$.
Consequently all fibres are cosets of one-dimensional subspaces.
We finish the common geometric argument below.
\end{proof}

\paragraph{The polynomial argument.}
Now suppose only that grids $1,2$ are constant and their planes
are Desarguesian. Use ordinary affine coordinates on both, writing
the first coordinates as $x$ and $\phi(x)$ for some permutation
$\phi$ of $\fld_q$. The two labels of each other grid $h$ can be
chosen as
\[
 a_h=y-m_h x,\qquad b_h=z-n_h\phi(x).
\]
The $q-2$ slopes $m_h$ are distinct, as are the $q-2$ slopes $n_h$.
We have to show that the two labellings of the shared direction
are affinely related.

\begin{lemma}\label{arc:affine}
The permutation $\phi$ is affine.
\end{lemma}
\begin{proof}
Fix $h$ and the point $(a,b)$ of grid $h$. On a transversal
through that point, let $x$ vary. In grid $h$ look at the $q$
points with first coordinate $a+1$. They project to the transversal.
Two of them, on the two grid lines through $(a,b)$, project to
$(a,b)$ itself. The point on grid $2$ sees just $(a+1,b)$ in
this set and the point on grid $1$ sees none.

Each remaining projection is to a grid $k\ne1,2,h$. To reach
$(a+1,b')$ from the point of grid $k$, keep $a_k,b_k$ fixed
and change $x$ to $x+1/(m_k-m_h)$. This gives
\[
 b'=b+(n_k-n_h)\big(\phi(x+1/(m_k-m_h))-\phi(x)\big).
\]
These $q-3$ values are distinct and exhaust a fixed set, since
the two grid lines and $b$ are fixed. Thus their sum is independent
of $x$.

Interpolate $\phi$ in degree at most $q-1$. If its degree is
$d>1$, the coefficient of $x^{d-1}$ in the sum vanishes, giving
\[
 \sum_{k\ne h}\frac{n_k-n_h}{m_k-m_h}=0
 \quad\text{for every }h,
\]
where the indices range over the $q-2$ grids other than $1,2$.
Here $d$ is nonzero in the field. To see the contradiction,
interpolate a polynomial $g$ with $g(m_k)=n_k$ of degree
$1\le e\le q-3$. The polynomial
\[
 \sum_k\frac{g(m_k)-g(X)}{m_k-X}-g'(X)
\]
vanishes at every $m_h$, since the summand with $k=h$ evaluates
to $g'(m_h)$. But it has degree $e-1$ and leading coefficient
$q-2-e$ times that of $g$, which is nonzero.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{arc:prime}]
Under the second hypothesis all fibres are again affine lines
by Lemma~\ref{arc:affine}. In either proof the fibres over
$\Pi_i$ are the cosets of a single direction $K_i$ in $\fld_q^3$.
The $K_i$ are distinct since two grid points on different grids
determine at most one transversal. Thus every pair of grids is
linked. Indeed two cosets meet precisely when they have the same
image modulo $K_i+K_j$. The direction of these labels in the
quotient by $K_i$ is the image of $K_j$. The directions are
distinct by orthogonality of the classes, so no three $K_i$
lie in a plane.

The two directions of grid lines are forced as well. Every
pair on a grid line has difference in one of the two unused
directions of the ordinary affine plane on the quotient. A
noncollinear triple uses three directions. Thus each grid line
is an ordinary line in one of the two unused directions, and
counting gives all of them.

Conversely take such an arc and the stated points and lines. Two
cosets from different grids intersect in at most one vector.
Each grid has $q^2$ points and its two unused directions give
the rows and columns of a full grid. A
point of another grid projects to a grid line by intersecting that
line with the projected coset, whose direction differs from the
two grid directions. Within one grid use its two directions.
For a vector $v$ and a coset in grid $i$ missing $v$, compare its
image in the quotient with $v+K_i$. Their joining direction is
either a grid direction, or the image of a unique $K_j$. In the
latter case the coset meets $v+K_j$. These cases give exactly one
contact on the transversal of $v$. Each line has $q$ points and
each point has two grid lines and $q$ transversals. The contacts
from each other grid are one fixed parallel class, proving constancy.
\end{proof}

\begin{corollary}\label{m:arc}
There is at most one $\GQ(4,6)$ up to isomorphism with a full
grid and constant stars on every full grid.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{arc:prime} at $q=5$. Send four points of the
arc to the coordinate points and $(1,1,1)$ by a projectivity.
The last point has three nonzero, pairwise distinct coordinates.
Scale them to omit 1 among the nonzero elements. Permuting
coordinates gives any other such triple and preserves the first
four points as a set. Thus all these arcs give the same geometry.
\end{proof}
\section{Monodromy and symmetries}\label{sec:groups}

The matchings in $X_\ell$ give a permutation group at each line $\ell$.
We use this group to study the equality case of the gap theorem.
The action on the sheets is available even when the quadrangle has no nonidentity automorphisms.

\subsection{Transport and the deck group}

A walk in $Y$ gives a bijection between its end fibres by successive projections.
We call this bijection \emph{transport}.
Each step extends to the perspectivity between the corresponding symbols.
A closed walk therefore gives a projectivity of the initial symbol
fixing its point on $\ell$, in the terminology of Brouns, Tent and
Van Maldeghem~\cite[Section~1.1]{BTM}. Here we require every
intermediate line to meet $\ell$.
The transports around all closed walks based at one vertex form the \emph{monodromy group} $G$ on its fibre.
Changing the base vertex conjugates the action by transport along a joining path.
A \emph{deck transformation} is an automorphism of $X_\ell$ that preserves each fibre setwise.
A \emph{symmetry about $\ell$} is an automorphism of the quadrangle that fixes each line meeting $\ell$ setwise.
We use the terminology of \cite[Section~8.1]{PT} and \cite[Section~1.1]{KT}.

\begin{lemma}\label{g:transport}
Choose a root and a spanning tree of $Y$.
Transport on the tree determines the sheet labels up to a common permutation.
The monodromy group $G\le S_s$ acts transitively.
The deck group $H$ acts freely on each fibre and induces $C_{S_s}(G)$ on the root fibre.
Its elements extend uniquely to the symmetries about $\ell$.
\end{lemma}
\begin{proof}
Give the root fibre any labels and carry them along the unique tree paths.
Every tree edge now has identity transport.
Each remaining edge gives a closed walk from the root via tree paths.
Thus the edge maps generate $G$.
Two sheets of the root fibre can be joined by a path in $X_\ell$ by Section~\ref{sec:lines}.
Its projection to $Y$ gives transitivity.

A deck transformation uses the same permutation throughout the tree.
It preserves all other edges exactly when this permutation commutes with $G$.
A permutation in the centralizer that fixes one sheet fixes its whole orbit.
Thus $H$ acts freely.

By \cite[Corollary~2.2]{Guo} a deck transformation extends
uniquely to the quadrangle. Since it preserves each fibre it fixes
every point of $\ell$ and preserves every symbol setwise. Conversely a symmetry
fixes each point of $\ell$ at the intersection of two symbols.
It preserves each fibre and restricts to a deck transformation.
\end{proof}

A cover is \emph{regular} if its deck group acts transitively on a fibre.
The next lemma relates this group condition to regularity of a line, which concerns the multiplicities of words.
A transversal design $\mathrm{TD}(s+1,t)$ on the parts of $Y$ consists of blocks meeting each part once, with each cross pair in exactly one block.

\begin{lemma}\label{g:design}
At a line $\ell$ of a $\GQ(s,t)$ the cover is regular precisely when $|H|=s$.
Equivalently $\ell$ is an \emph{axis of symmetry}, a line with a full group of $s$ symmetries.
In this case the distinct words form a transversal design $\mathrm{TD}(s+1,t)$ and each has multiplicity $s$.

Conversely, take a transversal design on the parts of $Y$ and a group $H$ of order $s$.
Give each flag $x\in C$ a label $b(C,x)\in H$.
Use right multiplication by
\[
 g(x,y)=b(C,x)^{-1}b(C,y)\qquad(x,y\in C)
\]
on each directed edge $xy$.
This gives a regular line cover of a quadrangle precisely when every triangle of product one lies in a design block.
Every regular line cover has this form.
\end{lemma}
\begin{proof}
Lemma~\ref{g:transport} gives the equivalences.
Use the regular left action of $H$ to label each fibre by $H$.
The $s$ lifts of each base edge are translates of one another.
Their lines thus give the same word.
By Lemma~\ref{c:array} each pair of symbols in different parts occurs in exactly one distinct word, with multiplicity $s$.

For each block choose one line above it and read its sheet labels $b(C,x)$.
Its translates have labels $h b(C,x)$ for $h\in H$.
This gives the edge formula.

For any such labels the triangle product $g(x,y)g(y,z)g(z,x)$ equals one exactly when the triangle lifts.
Each block already gives a clique on each translate.
At a vertex these cliques partition its neighbours into $t$ sets of size $s$.
The triangle test excludes all edges between different sets, since the two projected edges would have to lie in the same block.
The resulting neighbourhood is $tK_s$, so the completion criterion
of \cite[Theorem~2.1]{Guo} gives a quadrangle. The left action gives
regularity.
Conversely every lifted triangle lies on a line and projects into its block.
\end{proof}

\subsection{Restrictions on the sheet action}

On each fibre take the complex permutation module of $G$.
The \emph{deleted module} consists of the functions whose sum is zero.
We keep the tree coordinates of Lemma~\ref{g:transport}.

For a fixed sheet $z$ we call the sizes of the orbits of $G_z$ on
the other sheets the \emph{nontrivial subdegrees} of $G$. The
\emph{rank} of the action is the total number of $G_z$-orbits,
including $\{z\}$.

\begin{lemma}\label{g:dimension}
At a line of a $\GQ(s,t)$ the integer
\[
 D=\frac{s+t}{\gcd(s+t,(s+1)t^2)}
\]
divides the dimension of every invariant subspace of the deleted
module and every nontrivial subdegree of $G$. More generally,
$D$ divides the trace of every operator on the deleted module
that commutes with $G$, has rational trace and has algebraic
integer eigenvalues. In particular $D\mid s-1$, and $D=1$ if the
deck group is nontrivial.
\end{lemma}
\begin{proof}
Let $T$ be such an operator. Put a copy of $T$ on each of the
$n_0=(s+1)t$ fibres, giving an operator $\widehat T$ on the fibre
contrasts. It commutes with $A_\ell$ since every matching acts
by a member of $G$. On this space the projection onto the $-t$
eigenspace is $(sI-A_\ell)/(s+t)$ by \eqref{eq:polynomial}. Hence
\[
 \operatorname{tr}_{-t}\widehat T
   =\operatorname{tr}\left(\widehat T\,\frac{sI-A_\ell}{s+t}\right)
   =\frac{n_0s}{s+t}\operatorname{tr}T,
\]
since $A_\ell$ has zero diagonal blocks. Both traces are rational
algebraic integers, hence integers. The fraction has denominator
$D$ since $s\equiv-t\pmod{s+t}$.

For an invariant subspace take its orthogonal projection, using
that $G$ acts unitarily. For a nontrivial subdegree $a$ take the
zero-one matrix of the corresponding orbit on ordered pairs. It
commutes with $G$, has zero diagonal and all row and column sums
$a$. Its restriction to the deleted module has trace $-a$ and
inherits algebraic integer eigenvalues from the full matrix.

Finally a nonidentity deck transformation carries $z$ to a different
sheet fixed by $G_z$, giving a subdegree one.
\end{proof}

The last assertion recovers the divisibility in \cite[8.1.2]{PT}.
We will also use the action on a partition of the sheets into blocks.
Every invariant partition has equal block sizes by transitivity.
The partition into singletons gives the original action.

\begin{lemma}\label{g:quotient}
Let an invariant partition have $c$ parts. Every prime dividing the
order of the centralizer of the induced action in $S_c$ divides
$\gcd(c,t)$.
\end{lemma}
\begin{proof}
The subspace of functions constant on each block of each fibre is
invariant under $A_\ell$, with an integral matrix in block coordinates.
A centralizing permutation of prime order $p$ acts freely on the
$c$ parts, hence in $c/p$ cycles. Applied simultaneously in each
fibre it commutes with this matrix.

Modulo $p$ the characteristic polynomial is the $p$th power of
the characteristic polynomial on the cycle constants. Indeed if
$g$ is the simultaneous permutation, $N=g-I$ has one nilpotent block
of size $p$ on each cycle. For $1\le i\le p$ the map $N^{i-1}$
identifies $\ker N^i/\ker N^{i-1}$ with $\ker N$ and intertwines
the two induced adjacency operators. These cycle constants have
the same integral basis of cycle indicators before reduction.

Suppose $p\nmid t$. Since $p\mid c\mid s$, the root $-t$ stays
distinct from $s,st,0$ modulo $p$. The multiplicity of $-t$ on
block constants must therefore be $p$ times that on cycle constants.
Both spaces contain the fibre constants, and their contrast
dimensions per fibre are $c-1$ and $c/p-1$. With $n_0=(s+1)t$,
the trace calculation of Lemma~\ref{g:dimension} gives
\[
 s+(c-1)\frac{n_0s}{s+t}
 =p\left(s+(c/p-1)\frac{n_0s}{s+t}\right).
\]
This forces $n_0=s+t$, hence $t=1$, a contradiction.
\end{proof}

\begin{corollary}\label{g:deck}
Every prime divisor of $|H|$ divides $\gcd(s,t)$.
The order $|H|$ divides each word multiplicity. In particular
$s\lvert H\rvert\le t^2$, so $|H|<t$ if $s>t$.
\end{corollary}
\begin{proof}
Take the singleton partition in Lemma~\ref{g:quotient} and apply
Lemma~\ref{g:transport}.

The group $H$ acts freely on lines with any fixed word.
Indeed a fixed line forces a fixed sheet at each symbol of that word.
Thus $|H|$ divides the multiplicity.

Apply \eqref{eq:thas} in the dual quadrangle. Each multiplicity
is at most $t^2/s$.
\end{proof}

\subsection{The denominator on a Pell family}

The same integer records the arithmetic of a family and the size
of the invariant subspaces at every line. Put $d=s+t=s^2-k$ as
before. Since $t^2\equiv k\pmod d$ and $md=k(k-1)$, we have
\begin{equation}\label{eq:denominator}
 \frac{a}{D}=\frac{k(s+1)}{d}=\frac{k+m}{s-1},\qquad
 D=\frac{s-1}{\gcd(s-1,k+m)} ,
\end{equation}
where the fraction on the left is reduced, with $D>0$.
In particular the rank of $G$ is at most $1+(s-1)/D$ by
Lemma~\ref{g:dimension}. The numerator $a$ will be positive when
$k>0$.

\begin{proposition}\label{g:growth}
For an arithmetically feasible pair with $k>0$, put $h=a^2-mD^2$.
Then $h$ is positive and
\begin{equation}\label{eq:norm}
 sh=(a+D)(a+mD),\qquad kh=(a+mD)^2 .
\end{equation}
In particular
\[
 D\ \ge\ \frac{s^2-k}{(s+k)\sqrt{k}}.
\]
If $m>1$ then $h$ divides $m(m-1)^2$. On each fixed nonsquare
level $m>1$ the denominator has order $\sqrt{s}$.
\end{proposition}
\begin{proof}
Write $g=(s-1)/D$. Substituting $k=ga-m$ and $s=gD+1$ in
$k(k+m-1)=ms^2$ and cancelling $g$ gives
\[
 gh=(m+1)a+2mD .
\]
This proves positivity. Multiplying by $D$ and by $a$ gives
\eqref{eq:norm}. Hence $s^2h=k(a+D)^2$, and substituting
\eqref{eq:denominator} yields
\[
 h=\frac{D^2 k(s+k)^2}{(s^2-k)^2}.
\]
The bound follows from $h\ge1$.

Multiply the formula for $gh$ by $(m+1)a-2mD$. Modulo $h$ the
right side is $m(m-1)^2D^2$. Since $\gcd(h,D)=1$, this proves
the divisibility. For fixed $m>1$ we have $k/s\to\sqrt m$
and $a/D\to\sqrt m$. By \eqref{eq:norm},
\[
 \frac{sh}{D^2}\ \longrightarrow\ (1+\sqrt m)(m+\sqrt m).
\]
The finite list of possible $h$ gives the assertion.
\end{proof}

The factorization also explains why $h$ stays fixed on each Pell
orbit of Theorem~\ref{thm:levels}. Put $r=\sqrt m$. Since
$m(a+D)^2=(k+m-1)h$, we have
\begin{equation}\label{eq:orbit}
 x+yr=\frac{(a+mD+(a+D)r)^2}{h}
      =(1+r)^2\frac{a+Dr}{a-Dr}.
\end{equation}
Here $x=2k+m-1$ and $y=2s$. A step by $(u+vr)^2$ on the left
acts by $u+vr$ on $a+Dr$. This preserves the norm and coprimality,
since its matrix is integral of determinant one. The positive
coprime coefficients are unique by \eqref{eq:orbit}.

Along a sequence of quadrangles with $s\to\infty$ and
$0<k=o(s^{4/3})$, the lower bound on $D$ tends to infinity.
Indeed $s^2-k\sim s^2$ and $(s+k)\sqrt k=o(s^2)$.
Hence the minimum dimension of a nonzero invariant subspace of
the deleted module tends to infinity uniformly over the lines,
and every line eventually has trivial deck group.

The exponent $4/3$ is sharp for this arithmetic test. For an
integer $a\ge2$ put $w=a^2+a-1$, $s=(a+1)w$, $k=w^2$ and
$t=s^2-s-k$. Then $s\le t<s^2$, $m=a^2-1$ and $D=1$, so the
pairs are arithmetically feasible with $k\sim s^{4/3}$. This
leaves open their geometric realization.

\subsection{Primitivity}

\begin{proposition}\label{g:boundary}
Suppose $s\ge4$ and $D\ge(s-1)/2$, as at $t=s^2-2s$.
At each line the deck group is trivial and the monodromy group is
primitive. It is doubly transitive unless $s$ is odd and the two
nontrivial subdegrees are both $(s-1)/2$. In this last case let $C$
have entries $1,-1$ on the two orbits of ordered pairs of distinct
sheets, and zero diagonal. Then $CC^\top=sI-J$.
\end{proposition}
\begin{proof}
At $t=s^2-2s$ we have $k=s$ and $m=1$, so \eqref{eq:denominator}
gives $D=(s-1)/\gcd(s-1,2)$.
In general the nontrivial subdegrees are multiples of $D$ summing
to $s-1$. Under our hypothesis $D>1$ and there are at most two
such subdegrees.
This gives the alternatives and rules out a nonidentity deck
transformation. A block containing $z$ and another sheet contains
an entire nontrivial $G_z$-orbit. Its size is at least $1+D>s/2$,
so it must be the whole set.

In the last case $C^\top=\pm C$, so $C$ is normal. It kills the
constants. On the deleted module each eigenvalue has multiplicity
divisible by $(s-1)/2$ by Lemma~\ref{g:dimension}. As $C$ is nonzero
with trace zero, the two eigenvalues are opposite, each of multiplicity
$(s-1)/2$. Thus $CC^\top$ is scalar there. Its diagonal entries
are $s-1$, giving the formula.
\end{proof}

The same argument on block systems gives more information below
equality. Here a block system is a $G$-invariant partition into
equal parts. A transitive action is imprimitive if it admits a
partition with both the number and the size of the parts greater
than one.

\begin{theorem}\label{g:primitive}
Let $s\ge4$, $k>0$. If monodromy at some line is imprimitive,
then $m\ge2$ and
\[
 s=(1+iD)(1+jD)\quad (i,j\ge1),\qquad D<8m(m+1)^2,\qquad D=O(m^{5/2}).
\]
Consequently for any sequence with $s\to\infty$ and
$0<k=o(s^{14/13})$, monodromy at every line is eventually primitive.
In particular this holds on every fixed positive level.
\end{theorem}
\begin{proof}
The gap and Proposition~\ref{g:boundary} leave $k>s$, so $m\ge2$.
If the action preserves a partition into $b$ parts of size $c$,
functions constant on the parts with sum zero form an invariant
subspace of dimension $b-1$. Thus $D$ divides $b-1$ and also
$c-1$ since $bc=s\equiv1\pmod D$. This gives the factorization.

Order the factors so that $i\le j$. Put
\[
 N=m+1,\qquad S=N\sqrt m,\qquad
 R=ijh-2m,\qquad C=S^2-R^2 .
\]
The formula for $gh$ in the proof of Proposition~\ref{g:growth} gives
\[
 RD+(i+j)h=Na,\qquad
 (S-R)D=h\left(i+j-\frac{N}{a+D\sqrt m}\right).
\]
We may take $D\ge N$, since otherwise both bounds on $D$ hold.
Then $-S\le-2m<R<S$. In particular $C$ is a positive integer.
Moreover $h\mid C$ since $C\equiv m(m-1)^2\pmod h$. Thus
\begin{equation}\label{eq:block-estimate}
 ihD\le iCD<2S\,i(i+j)h\le4S(R+2m)<8S^2.
\end{equation}

For the sharper bound use the smaller factor once more.
Put $B=i^2h$. Multiplying $RD+(i+j)h=Na$ by $2i$ and
reducing modulo $1+2iD$ gives $R+4m+2B\equiv2iNa$.
Squaring and using $a^2=mD^2+h$ gives
\begin{equation}\label{eq:block-congruence}
 (R+4m+2B)^2-(m+4B)N^2\equiv0\pmod{1+2iD}.
\end{equation}
Suppose $D/m^{5/2}\to\infty$ along a sequence. Then $m\to\infty$
and \eqref{eq:block-estimate} gives $ih\le iC=o(\sqrt m)$.
Hence $B=o(i\sqrt m)$, in particular $B=o(m)$, and $R=S+o(1)$.
The left side of \eqref{eq:block-congruence} is
\[
 -C+2R(4m+2B)+(4m+2B)^2-4BN^2=O(i m^{5/2}).
\]
It must therefore vanish.

Now $q=(R+4m+2B)/N$ is an integer since its square is $m+4B$.
Writing $b=q-4$ gives $b=\sqrt m+o(1)$ and
\[
 R=(m-3)b-\tfrac12(b^2-m)-4.
\]
Subtract $S$ and rearrange to get
\[
 (b-\sqrt m)\big(2N-b-\sqrt m\big)=8(b+1)+o(1).
\]
Thus $b^2-m\to8$, forcing $b^2=m+8$ eventually. But then
\[
 (R+8)^2=(m-3)^2(m+8)=S^2-40m+72<S^2,
\]
contradicting $R=S+o(1)$. This proves $D=O(m^{5/2})$.

Finally $a\le D\sqrt m+\sqrt h$ gives $s-1\le3SD^2$ from the
formula for $gh$. Thus imprimitivity implies $s=O(m^{13/2})$.
For $k=o(s^{14/13})$ we have $m=k(k-1)/(s^2-k)=o(s^{2/13})$,
which is incompatible for large $s$.
\end{proof}

\begin{corollary}\label{g:leveltwo}
At level two an imprimitive action at a line requires
$s=6,35$ or $6930$.
\end{corollary}
\begin{proof}
Here $a^2-2D^2=h\in\{1,2\}$ and $D<144$. The positive solutions
are obtained from $1$ or $2+\sqrt2$ by multiplication by
$3+2\sqrt2$. Indeed for $D\ge3$, multiplication by $3-2\sqrt2$
gives $3a-4D>0$ and $0<3D-2a<D$. Check $D=0,1,2$ directly.
The possibilities are
\[
\begin{array}{c|rrrrrr}
 D&1&2&7&12&41&70\\
 a&2&3&10&17&58&99\\
 s=1+D(3a+4D)/h&6&35&204&1189&6930&40391\\
 \text{block factors}&2\cdot3&5\cdot7&-&-&42\cdot165&-
\end{array}
\]
For the last row try $1+iD\le\sqrt{s}$ as a divisor of $s$.
These are only necessary arithmetic conditions.
\end{proof}

\subsection{Characters and triangle returns}

A \emph{sign} at a line is a partition of the sheets into two classes that the monodromy group preserves or exchanges.
Transitivity gives equal class sizes.

\begin{lemma}\label{g:sign}
For a line of a $\GQ(s,t)$ put $n_0=(s+1)t$ and let $G_z$ stabilize one sheet $z$ in $G$.
A linear character $\chi$ of $G$ occurs on the sheets precisely when $G_z\subseteq\ker\chi$.
Each nontrivial such character gives a Hermitian matrix $S$ on $Y$ with
\begin{equation}\label{eq:character}
 S^2=stI+(s-t)S,\qquad
 \opk{Spec}(S)=\{s^{n_0t/(s+t)},(-t)^{n_0s/(s+t)}\}.
\end{equation}
It has zeros within parts and entries of modulus one between parts.
The character order divides $s$ and all its prime divisors divide $t$.

A sign is equivalent to such a character with image $\{1,-1\}$.
It requires even $s,t$ and $s+t\mid s(s+1)t$.
For $s=4$ a sign is equivalent to a deck involution.
\end{lemma}
\begin{proof}
On functions use the right action $(f\cdot g)(u)=f(gu)$.
An eigenfunction for $\chi$ has values proportional to $\chi(g)$ at $gz$.
The stabilizer condition makes this rule well defined and is necessary.
Nontriviality makes the sum zero.

Take this function on each fibre.
If $g$ sends sheets from $x$ to $y$, the adjacency entry from the function at $y$ to that at $x$ is $\chi(g)$.
The inverse gives the conjugate.
Equation~\eqref{eq:polynomial} and trace zero give \eqref{eq:character}.

The level sets of the eigenfunction form a system of blocks on
which $G$ induces the regular cyclic action of the character image.
The image centralizes itself. Its order divides $s$ by transitivity,
so Lemma~\ref{g:quotient} gives the prime assertion.

A nontrivial real character gives two classes by its two values.
Conversely, the difference of two class indicators spans a copy of
the character corresponding to exchange of classes. Thus a sign
requires even $s,t$. The eigenvalue multiplicities give the
divisibility assertion.

For four sheets the simultaneous exchange within both pairs centralizes the group preserving the partition.
Thus it gives a deck involution.
Conversely a deck involution acts freely and its two orbits give the required partition.
\end{proof}

In \cite[Example~2.3 and Figure~1]{Guo}, a triangle of the base
lifts to two triangles because its voltages sum to zero.
For arbitrary permutations, the \emph{return} of a triangle
is the product of its transports in cyclic order.
A fixed sheet of the return gives a triangle of $X_\ell$ and hence a line skew to $\ell$.
For a base edge $xy$ and a third part $U$, there are exactly $s$ fixed sheets in total over the returns of the triangles $xyz$ with $z\in U$.
Indeed each lift of $xy$ lies on one line and that line uses just one symbol of $U$.

\begin{lemma}\label{g:bound}
For $s\ge3$, if $t>3s-2$ then the monodromy group at each line is generated by its derangements, the elements fixing no sheet.
In particular, $t\le3s-2$ in either of the following cases.
\begin{itemize}
\item The group is a subgroup of $\mathrm{AGL}(1,s)$ containing a nontranslation, where $s$ is a prime power.
\item We have $s=4$ and the group is $A_4$.
\end{itemize}
\end{lemma}
\begin{proof}
Use tree coordinates and let $K$ be the subgroup of $G$ generated by the derangements.
It is normal since conjugation preserves the number of fixed sheets.
Consider a triangle whose return fixes a sheet and choose a fourth part.
For each edge of the triangle at most $s$ symbols in that part give a triangle with a fixed sheet.
The three sets of symbols have a common member, supplied by the line through the original lift.
Their union therefore has at most $3s-2$ members.

If $t>3s-2$, choose a symbol outside this union.
Each of the three triangles through it has return in $K$.
Modulo $K$ we can replace the transport along each original edge by the two steps through the new symbol.
The six steps cancel in pairs.
Thus the original triangle also has return in $K$.

Whenever triangle returns lie in a normal subgroup, all closed walks have return in that subgroup.
Indeed we can split walks at repeated vertices and cycles along chords, working in the quotient.
A chordless cycle of length at least four in $Y$ must alternate between two parts and have length four.
A vertex in a third part then gives a decomposition into triangles.
It follows that $K=G$.

An affine map $z\mapsto uz+v$ of a field with $u\ne1$ fixes a sheet, so all affine derangements are translations.
The derangements in $A_4$ all lie in the Klein four-group.
Neither set can generate the group in the respective case.
\end{proof}

\begin{corollary}\label{g:prime}
Suppose $s$ is prime and $t>3s-2$. At each line either the
cover is regular with cyclic monodromy or the monodromy is
doubly transitive. In particular at $t=s^2-2s$, $s\ge5$ prime,
only the second possibility occurs.
\end{corollary}
\begin{proof}
By Burnside's theorem on prime degree \cite{Muller}, a transitive
group that is not doubly transitive is contained, after relabelling,
in $\mathrm{AGL}(1,s)$. Its derangements are translations, so by
Lemma~\ref{g:bound} it is the translation group. Its centralizer
is regular. At the stated boundary $s^2-2s>3s-2$ and the deck
group is trivial by Proposition~\ref{g:boundary}.
\end{proof}

\subsection{The possible actions in rank three}

The dimension and generation restrictions are particularly effective
together. Here we use the classification of $\tfrac32$-transitive
groups. This step is separate from Theorem~\ref{thm:boundary}.

\begin{proposition}\label{g:rankthree}
Suppose $s\ge4$, $D\ge(s-1)/2$ and $t>3s-2$.
If some line has monodromy of rank three, the action is affine.
Its degree is $49$ or a
power of three at least nine. More precisely, one of the following
holds, up to relabelling the sheets.
\begin{enumerate}
\item For $s=3^e$, $e\ge2$, the group consists of all maps
\[
       x\longmapsto a x^{3^i}+b\quad (x\in\fld_s),
       \qquad a\in(\fld_s^\times)^2,\quad b\in\fld_s,\quad 0\le i<e .
\]
\item For $s=49$ the linear group on $\fld_7^2$ is the full inverse
image of a projective group of order $12$ preserving a four-set
in the projective line.
\item For $s=81$ the linear group is a subgroup of
$\Gamma\mathrm L_2(9)$ with a normal subgroup isomorphic to
$\mathrm{SL}_2(5)$.
\end{enumerate}
\end{proposition}
\begin{proof}
By Proposition~\ref{g:boundary} the degree is odd and the two
nontrivial subdegrees are $D=(s-1)/2$. Thus $G$ is
$\tfrac32$-transitive. Lemma~\ref{g:bound} gives
generation by derangements. This excludes a Frobenius group,
in which the derangements together with the identity form a proper
subgroup by Frobenius's theorem.

By Liebeck, Praeger and Saxl~\cite[Corollary~3]{LPS}, the only
nonaffine possibility left in odd degree is the action on pairs
of a seven-element set. On the $21$ pairs, the functions
$\{i,j\}\mapsto c_i+c_j$ with $\sum c_i=0$ form an invariant
subspace of dimension six in the deleted module. Indeed the
pair sums determine the $c_i$. This contradicts
Lemma~\ref{g:dimension} with $D=10$.

Write the affine group as $V\rtimes L$ with $|V|=s=p^e$,
$p$ prime. The group $L$ has two orbits on $V\setminus\{0\}$
of equal size and acts irreducibly by primitivity. Moreover
\begin{equation}\label{eq:linear-fix}
                   L=\langle L_v:v\ne0\rangle .
\end{equation}
Indeed a derangement $x\mapsto Ax+b$ has $I-A$ singular.
We apply \cite[Corollary~2]{LPS} to $L$.

\smallskip
\noindent\emph{Semilinear groups in dimension one.}
Suppose $L\le\Gamma\mathrm L_1(s)$. Let the image of $L$ in the
Galois group have fixed field $\fld_q$. Any map $x\mapsto a x^\sigma$
fixing $v\ne0$ has $a=v/v^\sigma$, of norm one over $\fld_q$.
Thus $L$ preserves the norm by \eqref{eq:linear-fix}. There are
$q-1$ nonzero norm values, so $q=3$ and the Galois image is full.

Each $L_v$ maps injectively to the Galois group. They all have
the same order, so their images in this cyclic group coincide.
By \eqref{eq:linear-fix} the common image is the whole group.
Hence $|L|=e(s-1)/2$. The scalars of norm one are precisely the
squares, giving case~1. The prime case is excluded by
Corollary~\ref{g:prime}.

The monomial group $S_0(q)$ of \cite[Corollary~2(iv)]{LPS} on
$\fld_q^2$ preserves the union of the axes. Thus
$2(q-1)\ge(q^2-1)/2$, leaving just $s=9$.
In fact whenever $V=\fld_p^2$, we have $p\nmid|L|$. Otherwise
a transvection and a conjugate with a different fixed line
would give both groups of elementary matrices in a suitable
basis, generating the transitive $\mathrm{SL}_2(p)$.
For $p=3$ this puts $L$ inside a Sylow $2$-subgroup of
$\mathrm{GL}_2(3)$, and $\Gamma\mathrm L_1(9)$ is one such
subgroup. This handles every case of degree nine.

\smallskip
\noindent\emph{A normal subgroup $R\simeq\mathrm{SL}_2(5)$.}
In \cite[Corollary~2(vi)]{LPS}, apart from case~3 the degrees are
$11^2,19^2,29^2,13^4$. The central involution of $R$ acts as
$-I$ since it is central in $L$ and $L$ is irreducible. Thus
a quaternion subgroup of order eight in $R$ acts freely off
zero. For the first three degrees $8\nmid(s-1)/2$.

At $13^4$ the orbit size is divisible by 17. An element of
order 17 in $L$ normalizes each Sylow 5-subgroup of $R$, of
which there are at most six, and so centralizes each. They
generate $R$ by elementary row operations. But 13 has order
four modulo 17, so this element acts irreducibly with abelian
centralizer, a contradiction.

\smallskip
\noindent\emph{Soluble exceptions in dimension two.}
In \cite[Corollary~2(v)]{LPS} consider first $s=p^2$, $p=5,7,11,17$.
Set $K=L\cap\mathrm{SL}_2(p)$. Each $L_v$, $v\ne0$, embeds by
determinant in $\fld_p^\times$, since $p\nmid |L|$. Again their
images in a cyclic group coincide and generate the entire image.
Thus
\[
                 |K|=|L:L_v|=(p^2-1)/2 .
\]
In particular $-I\in K$, the only involution in $\mathrm{SL}_2(p)$.
Let $P$ be the projective image of $L$. The image of $K$ has
order $(p^2-1)/4$. Choose inside it a minimal nontrivial normal
subgroup $E$ of $P$. By solubility $E$ is elementary abelian.

If $E$ is cyclic, its two eigenlines over the algebraic closure
are preserved as a pair. Two rational lines contain too few
nonzero vectors. A conjugate pair puts $L$ in the semilinear
case, since $L$ normalizes the quadratic field generated by a
lift of a generator.

Otherwise $E$ is a four-group and is its own centralizer in
$\mathrm{PGL}_2$ over the algebraic closure. Indeed put the two
eigenlines of a nonidentity member at $0,\infty$. Commuting
elements are dilations, with inversions $x\mapsto b/x$ possible
only for an involution. The centralizer of $x\mapsto-x$ and
$x\mapsto b/x$ consists of the four maps they generate.
Thus $P/E$ embeds in $S_3$. Consequently
\[
          4\mid (p^2-1)/4,\qquad (p^2-1)/4\le24 ,
\]
leaving only $p=7$.

Here $K$ acts freely off zero, so has the same two orbits as $L$.
All scalars preserve each orbit, since $-I\in K$ and the remaining
scalar quotient has odd order. Hence $P$ preserves a set of four
projective points. It acts faithfully there but cannot induce
$S_4$. Indeed normalize the points as $0,\infty,1,a$. Fixing
$0,\infty$ and interchanging $1,a$ forces $a=-1$. Fixing
$1,\infty$ and interchanging $0,a$ forces $a=2$.
As $P$ contains the image of $K$ of order 12, it has order 12.
Its scalar kernel in $L$ strictly contains $\{\pm I\}$, since
$L=K$ would contradict \eqref{eq:linear-fix}. It therefore
contains all six scalars, as in case~2.

\smallskip
\noindent\emph{The soluble exception in dimension four.}
It remains to show that a soluble $L$ at $s=81$ is semilinear in
dimension one. Let $g\in L$ have order five, which divides 40.
It acts irreducibly since 3 has order four modulo 5. Thus its
centralizer consists of the multiplications by $\fld_{81}^\times$.

Choose a maximal abelian normal subgroup $A$ of $L$. Its
$3$-part is trivial since a normal $3$-subgroup would have a
nonzero $L$-invariant fixed space. Simultaneous diagonalization over
the algebraic closure gives at most four weight spaces for $A$.
The element $g$ fixes each of them and so centralizes $A$.
Hence $A\le\fld_{81}^\times$. If $5\mid|A|$ then $A$ generates
the field, and $L$ normalizes it, as required.

Otherwise $C_L(A)/A$ is nontrivial. Choose inside it a minimal
nontrivial normal subgroup $N/A$ of $L/A$. This is elementary
abelian. Its lifts commute up to elements of $A$, which is central
in $N$. The commutator pairing on $N/A$ is nontrivial by maximality
of $A$ and nondegenerate by minimality of $N/A$. Since $|A|$
divides $16$, it takes values in $\{\pm I\}$ and $N/A$ is a
vector space over $\fld_2$. Representatives of its elements in
$\mathrm{End}(V)$ are linearly independent, having distinct signs
under conjugation by $N$. Hence $|N/A|\le16$. The action of $g$
on $N/A$ is nontrivial, since otherwise $g$ would centralize $N$
as $5\nmid |A|$. Thus $|N/A|=16$.

The representatives now span $\mathrm{End}(V)$, so $A=\{\pm I\}$.
The group $N$ of order 32 has at least ten orbits off zero,
since their lengths divide both 32 and 40 by normality.
But each noncentral element of $N$ is conjugate to its negative,
so fixes at most eight nonzero vectors. Some have square $-I$
since $N$ is nonabelian, and fix none. The orbit count is therefore
strictly less than $(80+30\cdot8)/32=10$, a contradiction.
\end{proof}

At the boundary $t=s^2-2s$ the denominator condition always holds,
and $t>3s-2$ for $s\ge5$. At $s=4$ we already have double
transitivity by Proposition~\ref{g:boundary}.
\section{Recovering the quadrangle from a dihedral action}\label{sec:dihedral}

For an abelian group $A$ of odd order $s$, consider its generalized
dihedral group in the action
\[
 z\longmapsto \pm z+b\qquad(b\in A).
\]
Here the two signs have a different meaning from a partition into
two classes of sheets. They refer to the linear parts of the
permutations.

\begin{theorem}\label{d:main}
Suppose that at one line the monodromy is the generalized dihedral
group on $A$ in this action. There are precisely two possibilities.
\begin{enumerate}
\item $t=s$, where $s$ is an odd prime power, $A$ is the additive
group of $\fld_s$, and the quadrangle is $W(s)$.
\item $t=s+2$, where $q=s+1$ is a power of two, $A$ is the
multiplicative group of $\fld_q$, and the quadrangle is
$T_2^*(\mathcal O)$ for a conic together with its nucleus.
\end{enumerate}
In the second case the points are the vectors of $\fld_q^3$ and
the lines are the affine lines with directions in
\[
 \mathcal O=\{(0,1,0),(0,0,1)\}
                 \cup\{(1,c,c^2):c\in\fld_q\}.
\]
Both possibilities occur.
\end{theorem}

We first determine the signs, and then the translation parts.
We may change sheet labels separately at each symbol. Once the
matchings are known, the completion theorem
\cite[Theorem~2.1]{Guo} recovers the whole quadrangle.

\subsection{The signs and the two possible orders}

\begin{lemma}\label{d:shape}
Under the hypothesis of Theorem~\ref{d:main}, one can choose sheet
labels with one of the following properties.
\begin{enumerate}
\item $t=s$ and every edge map has negative sign.
\item $t=s+2$. In each part the symbols have the same set $C$ of
$s+2$ names. Maps between identical names are the identity. Maps
between different names have negative sign. A word is constant or
has distinct entries. Each constant word occurs $s$ times. Any
three distinct entries in three specified positions occur together
exactly once.
\end{enumerate}
\end{lemma}
\begin{proof}
In tree coordinates write $e(x,y)$ for the sign of a map.
A negative triangle fixes one sheet since $2$ is invertible on $A$.
A positive triangle fixes zero or $s$. Some triangle is negative
since triangle returns generate $G$ as in Lemma~\ref{g:bound}.
Also $t\le3s-2$ by that lemma since every derangement is a translation.

\smallskip
\noindent\emph{Full edges.}
Call an edge full if the lines on all its lifts give the same
word. A triangle fixing
$s$ sheets has all three edges full. Indeed take one line above
the triangle and translate its labels to zero on all its symbols.
The maps between these symbols now have form $z\mapsto\pm z$.
On any other line lifting the triangle the three labels therefore
lie in a pair $\{v,-v\}$. Project the three points onto any further
symbol of the first line. Two images coincide since they still lie
in this pair. The common image lies on the second line by projection
onto that line. Thus both lifts have the same word.

Every edge in the word of a full edge is full since its $s$ lines
use all lifts of each edge. In each third part this word accounts
for all $s$ fixed sheets. The other returns there are derangements.
Hence every triangle on a full edge is positive. On a nonfull edge
exactly $s$ triangles in each third part are negative.

\smallskip
\noindent\emph{The sign rule.}
For a part $U$ and $x$ outside it put
$b_U(x)=\prod_{z\in U} e(x,z)$. Multiplying the $t$ triangle signs
on an edge $xy$ outside $U$ gives
\[
 e(x,y)^t b_U(x)b_U(y)
   =\begin{cases}1&xy\text{ full},\\-1&xy\text{ nonfull}.\end{cases}
\]
Take a triangle outside $U$ and multiply the three equations.
If $j$ counts its nonfull edges, its sign to the power $t$ is
$(-1)^j$. A negative triangle has $j=3$, so $t$ is odd.
It follows that no triangle has exactly two full edges and that
a triangle is negative exactly when all three edges are nonfull.

For any vertex $x$ and any other part $U$, choose a negative
triangle $xyz$ outside $U$. Indeed there is a nonfull edge at $x$,
since otherwise all edges between parts other than that of $x$ are
full, and every triangle has such an edge. Completing a nonfull
edge at $x$ to a negative triangle gives such an edge avoiding $U$,
and we can complete it again outside $U$.

The sets of full neighbours of $x,y,z$ in $U$ are pairwise disjoint.
The union of any two consists of the $t-s$ positive completions of
the corresponding edge. Thus each set has size $k=(t-s)/2$.

\smallskip
\noindent\emph{The full words.}
If $k>0$, the full edges split into complete multipartite graphs
on $k$ symbols per part. To see this, start with a full edge.
Its ends have identical full neighbours in each third part, by
the sign rule. Collect these sets and the full neighbours of each
end in the part of the other. Every cross pair in this collection
is full, using a common full neighbour in a third part. This
exhausts the degree at each vertex.

In one such graph the distinct full words form an array of index
one on $k$ letters. If $k>1$, two rows agree at most once, whereas
Lemma~\ref{arr:projection} gives average agreement at least $s/k$
across any cut. But $k\le s-1$ by the upper bound on $t$. Thus
$k=0$ or $1$.

For $k=0$ all triangle signs are negative. For $k=1$ name a symbol
by its full word. A repeated name in a word gives a full edge, so
all other words have distinct entries. Three distinct names in three
positions give a negative triangle and hence exactly one word.
In both cases the proposed edge signs have the correct product on
each triangle. Their ratios to the original signs have product one
on all closed walks by the triangle argument of Lemma~\ref{g:bound}.
So changes $z\mapsto-z$ at selected symbols give the proposed signs.
When $k=1$ translate on each full word to put one lift at zero.
This makes all its maps the identity.
\end{proof}

\begin{corollary}\label{g:plane}
In the second case of Lemma~\ref{d:shape} the words yield an affine
plane of order $s+1$. In particular a $\GQ(5,7)$ cannot have
dihedral monodromy of order ten.
\end{corollary}
\begin{proof}
Append to each nonconstant word the missing name. The resulting
permutations still realize any assignment of three distinct names
to three positions exactly once. Indeed, fixing two old entries
leaves $s$ words. Each other name appears once at every remaining
old position, so it is missing just once.

Fix one old entry and delete its position. On the remaining
$q=s+1$ positions and names each ordered pair of distinct names
occurs once at each pair of positions. Add the $q$ constant words.
This gives an array of index one with $q$ positions, which completes
to an affine plane by Lemma~\ref{arr:projection} and the argument
following it. At order six completion by a line at infinity
contradicts Bruck and Ryser~\cite[Theorem~1]{BR}, since
$6\equiv2\pmod4$ and $3$ divides its square-free part.
\end{proof}

\subsection{The translation parts}

Write $I$ for the positions on $\ell$. On each negative edge the
matching equation between sheets $z_i,z_j$ has the form
\begin{equation}\label{eq:dihedral}
 z_i+z_j=B_{ij}(c,d),\qquad B_{ij}(c,d)=B_{ji}(d,c),
\end{equation}
where $c,d$ name the symbols at $i,j$. At $t=s$ the sets of names
are local to the positions. At $t=s+2$ we use the common set $C$
and require $c\ne d$.

Fix such an edge and a third position $k$. As $e$ ranges over
the $s$ symbols at $k$ giving negative triangles, the differences
\begin{equation}\label{eq:diff-bijection}
 B_{ik}(c,e)-B_{jk}(d,e)
\end{equation}
run through $A$ once. Indeed each lift of the fixed edge determines
one such triangle and conversely. The difference is $z_i-z_j$,
which takes all values since $2$ is invertible.

Both cases will use the same elementary field criterion.
If a commuting set of endomorphisms of a finite abelian group $V$
sends each nonzero vector onto all of $V$ between them, the ring
they generate with the identity is a field and $V$ has dimension
one over it. In fact a nonzero ring element has invariant kernel,
necessarily zero. The finite commutative ring is therefore a field,
and the multiples of one nonzero vector exhaust $V$.

\subsection{Equal orders}

\begin{proposition}\label{d:equal}
If $t=s$ in Theorem~\ref{d:main}, the matching equations are those
of $W(s)$ over a field with additive group $A$.
\end{proposition}
\begin{proof}
Fix $k$ and two distinct symbols $e,e'$ there. For each of the
$s$ other positions $i$ take the set of values
\[
 B_{ik}(c,e)-B_{ik}(c,e')
\]
as $c$ varies. By \eqref{eq:diff-bijection} sets for different
positions are disjoint. Thus each is a singleton. This separates
the variables in $B_{ik}$.

Choose one word, use its entries as origins, and translate its
sheets to zero. Thus $B_{ij}(0,0)=0$ and we can write
\[
 B_{ij}(c,d)=f_{ij}(c)+f_{ji}(d),\qquad f_{ij}(0)=0.
\]
For each fixed $i$ the differences $f_{ij}-f_{ik}$ are bijections
by \eqref{eq:diff-bijection}. By translating sheets separately at each
symbol, subtract a common function from all the $f_{ij}$ at $i$.
Distinguish three positions $\infty,0,1$. Make $f_{i\infty}=0$
at every finite position and $f_{\infty 0}=0$. Name the symbols
at each position by elements of $A$ so that
\[
 f_{i0}=1\quad(i\ne0,\infty),\qquad
 f_{01}=f_{\infty1}=1 ,
\]
where $1$ denotes the identity map. For $i\ne0,\infty$ put
$a_i=f_{\infty i}$ and $b_i=f_{0i}$.

Take the lifted edge at $\infty,0$ with entries $c,x$ and sheets
$-z/2,z/2$. The unique line on this edge has at each remaining
position $i$ sheet $a_i(c)+z/2$ and entry
$a_i(c)+z-b_i(x)$, by matching to $\infty$ and to $0$.
Consequently, for distinct $i,j$ other than $\infty,0$,
\[
 f_{ij}\big(a_i(c)+z-b_i(x)\big)+
 f_{ji}\big(a_j(c)+z-b_j(x)\big)=a_i(c)+a_j(c)+z
\]
for every $c,x,z$. First take $c=x=0$ to get $f_{ij}+f_{ji}=1$.
Then take just $c=0$ to obtain
\[
 f_{ij}(w+(b_j-b_i)(x))-f_{ij}(w)=b_j(x)
\]
for all $w,x$. The shifts exhaust $A$, so $f_{ij}$ is additive.
In particular
\[
 f_{ij}(a_i-a_j)=a_i,\qquad f_{ij}(b_i-b_j)=-b_j
\]
as compositions of maps. Taking $j=1$ shows that $a_i,b_i$ are
additive and $b_i=a_i^{-1}$, since
$a_i=(f_{i1}-1)^{-1}f_{i1}$ and $b_i=1-f_{i1}^{-1}$ for $i\ne1$.
All inverses here exist by the difference condition.

The two composition identities now give
\[
 f_{ij}=a_i(a_i-a_j)^{-1}=(a_i-a_j)^{-1}a_i ,
\]
where the second expression uses
$a_i^{-1}-a_j^{-1}=-a_i^{-1}(a_i-a_j)a_j^{-1}$.
Thus the $a_i$ commute. Together with zero they form $s$ maps
with invertible pairwise differences. Acting on any nonzero vector, their values are therefore all
of $A$. The field criterion applies. Identify the finite positions with $\fld_s$ by using $a_i$
as the scalar $i$.

To recognize the geometry, rename the entries $x_i$ as
$c_i=i x_i$ for $i\ne0,\infty$, $c_0=-x_0$ and $c_\infty=x_\infty$.
Now the equations are
\[
 z_i+z_j=\frac{c_i-c_j}{i-j}\quad(i,j\text{ finite}),\qquad
 z_i+z_\infty=i c_\infty .
\]
In the symplectic coordinates of \cite[Section~4.1]{Guo}, with
alternating form $u\cdot v'-u'\cdot v$, take $\ell$ given
by $v=0$. Off $\ell$ use representatives
\[
 (u,v)=\big((c_i-i z_i,z_i),(1,i)\big)
 \quad\text{or}\quad
 (u,v)=\big((-z_\infty,c_\infty),(0,1)\big).
\]
Varying $z_i$ in each case gives a fibre. The displayed equations
are exactly collinearity. Conversely these maps have the required
signs. The return group is transitive and contains a reflection,
so is the full generalized dihedral group. Indeed an odd number
$s$ divides its order, which divides $2s$, and a reflection has
order two.
\end{proof}
\subsection{Orders \texorpdfstring{$(s,s+2)$}{(s,s+2)}}

\begin{proposition}\label{d:plus}
If $t=s+2$ in Theorem~\ref{d:main}, the translation parts give
the displayed hyperoval model over a field of order $s+1$.
\end{proposition}
\begin{proof}
Here $|I|=s+1$ and $|C|=s+2$.

\smallskip
\noindent\emph{Separating positions and names.}
For fixed $i$ and $c\ne d$ the values $B_{ij}(c,d)$ as $j\ne i$
vary run through $A$ once. Indeed equal values at $j,k$ would
give a lifted triangle with two equal names and a third different
one, contrary to Lemma~\ref{d:shape}.

For fixed $k$ sum \eqref{eq:diff-bijection} over $e\notin\{c,d\}$.
The sum is zero since $A$ has odd order. Therefore
\[
 \sum_{e\notin\{c,d\}}B_{ik}(c,e)
  =\sum_{e\notin\{c,d\}}B_{jk}(d,e).
\]
Since $i,j$ can be any two different positions outside $k$, this
quantity depends only on $k$ and the unordered pair $c,d$.
Write it as $-V^k_{cd}$. Thus
$B_{ik}(c,d)=M_{ik}(c)+V^k_{cd}$, where $M_{ik}(c)$ is the sum
over all names different from $c$.

Subtract the equations for $d$ and a third name $f$ and sum over
$k\ne i$. The first bijection of this proof gives
\[
 \sum_{k\ne i}(V^k_{cd}-V^k_{cf})=0 .
\]
As this holds for every $i$, each difference is independent of
$k$. Any two unordered pairs are joined by a chain of overlapping
pairs, so the $V^k$ differ by constants. Absorb these into the $M$.
Symmetry under exchanging $(i,c)$ and $(k,d)$ now shows that the
remaining term is independent of the names. We have proved
\begin{equation}\label{eq:separate}
 B_{ij}(c,d)=U_{ij}+V_{cd},\qquad U_{ij}=U_{ji},\quad V_{cd}=V_{dc}.
\end{equation}
The rows of $U$ are bijections off the diagonal, and
$V_{ce}-V_{de}$ runs through $A$ as $e$ runs outside $\{c,d\}$.

\smallskip
\noindent\emph{Completing the words.}
Put $J=I\cup\{\infty\}$ and $U_{i\infty}=U_{\infty i}=0$.
Each nonconstant word gives a bijection $\sigma:J\to C$ by
appending the missing name. Its equations are
\begin{equation}\label{eq:lifted-perm}
 U_{ij}+V_{\sigma i,\sigma j}=z_i+z_j .
\end{equation}
So far these hold for all distinct $i,j\in I$. They extend to $J$.
Indeed for $k\in I\setminus\{i,j\}$ we have
\[
 z_i-z_j=U_{ik}-U_{jk}
           +V_{\sigma i,\sigma k}-V_{\sigma j,\sigma k}.
\]
The last difference takes $s-1$ distinct values. The first difference
is never zero and therefore takes every nonzero value once. Hence
the omitted last difference, obtained at $\sigma k=\sigma\infty$,
is $z_i-z_j$. Thus $V_{\sigma i,\sigma\infty}-z_i$ is independent
of $i$ and supplies $z_\infty$.

Conversely any bijection satisfying \eqref{eq:lifted-perm} on $J$
for some $z_i$ gives a line, since the $s+1$ original sheets form
a clique. Choose one such bijection to identify $C$ with $J$.
Translate the sheet labels by a constant depending on the name
to make $V=-U$, using the $z_i$ for that bijection.
The completed words now form the group
\[
 \left\{\sigma\in\operatorname{Sym}(J):
 U_{ij}-U_{\sigma i,\sigma j}=z_i+z_j
 \text{ for some }(z_i)_{i\in J}\text{ and all }i\ne j\right\}.
\]
Closure follows by adding the two equations after relabelling.
This group is sharply three-transitive by the completion argument
in Corollary~\ref{g:plane}.

\smallskip
\noindent\emph{Recovering the field.}
Its stabilizer $H$ of $\infty$ is sharply two-transitive on $I$.
For $\sigma\in H$, the equations at $\infty$ give $z_i=-z_\infty$
for all $i\in I$. Thus $H$ acts by translations on the entries of
$U$ restricted to $I$. The resulting homomorphism to $A$ is
surjective by two-transitivity and the bijective rows of $U$.

The kernel $K$ has order $q=s+1$. It acts regularly on $I$, since
an element fixing one position fixes every other by its row of $U$.
The unique element of $H$ interchanging two specified positions
belongs to $K$ by symmetry of $U$. It squares to the identity.
By regularity this accounts for every nonidentity element of $K$,
so $K$ is elementary abelian of exponent two.

A point stabilizer in $H$ maps isomorphically to $A$ and acts by
conjugation regularly on $K\setminus\{1\}$. Indeed identify $I$
with $K$ using the orbit of that point, which is now the origin.
The field criterion applied to these commuting automorphisms and
the zero map identifies $I$ with $\fld_q$ and $A$ with
$\fld_q^\times$. Write $\log:\fld_q^\times\to A$ for the isomorphism
that records the change in $U$ under multiplication by a scalar.
Invariance under translations of $\fld_q$ then gives
\[
 U_{ij}=U_{01}+\log(i+j)\qquad(i,j\in\fld_q,\ i\ne j).
\]
Subtract $U_{01}$ from each finite edge value. This changes
$U_{ij}-U_{cd}$ only when $c$ or $d$ is infinite, so a single
translation of the sheets with name $\infty$ realizes this
normalization.

\smallskip
\noindent\emph{Recognizing the lines.}
Write $n=(0,1,0)$, $v_c=(1,c,c^2)$ and $v_\infty=(0,0,1)$.
Use $\ell=\fld_q n$ and at position $i$ with name $c$ and sheet
$z_i=\log r_i$ take the point
\[
 i n+r_i^2 v_c .
\]
These are all the points off $\ell$, once each. Equal names give
a matching with equal sheets in direction $n$. For distinct names
the joining direction $(X,Y,Z)$ must satisfy $XZ=Y^2$. This is
equivalent to
\[
 r_i r_j=\frac{i+j}{c+d}\quad(c,d\ne\infty),\qquad
 r_i r_j=i+j\quad(\infty\in\{c,d\}).
\]
These are exactly \eqref{eq:dihedral} with $V=-U$. The model is
the hyperoval construction of \cite[3.1.3]{PT}. Conversely the
computed matchings give generalized dihedral monodromy, by
transitivity and the negative triangle on any three distinct names.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{d:main}]
Lemma~\ref{d:shape} exhausts the possible signs. Propositions
\ref{d:equal} and~\ref{d:plus} reconstruct the two quadrangles and
give the converses.
\end{proof}
\section{Small actions and classical examples}\label{sec:models}

\subsection{Five sheets}

\begin{corollary}\label{g:five}
At each line of a $\GQ(5,t)$ with $t\in\{7,15\}$ the deck group is trivial and monodromy is doubly transitive.
For $t=15$ only $A_5$ and $S_5$ remain possible.
For $t=7$ we also allow $\mathrm{AGL}(1,5)$.
\end{corollary}
\begin{proof}
The divisor $D$ in Lemma~\ref{g:dimension} is two in both cases.
The transitive group has one or six Sylow $5$-subgroups.
With six it contains all $5$-cycles, which generate $A_5$.
With one it lies in the affine normalizer of the translations.
The cyclic case gives a regular cover.
The other affine possibilities have order ten or twenty.
Lemma~\ref{g:bound} and Corollary~\ref{g:plane} leave only order twenty at $t=7$.
All the surviving groups are doubly transitive.
\end{proof}

\subsection{The quadrics and the symplectic quadrangle}
\begin{proposition}\label{g:models}
The quadrangles $Q(4,q)$ and $Q^-(5,q)$ have orders $(q,q)$ and $(q,q^2)$.
At $q=4$ both admit regular covers with additive group $\fld_4$.
The Hermitian quadrangle $H(4,4)$ has order $(4,8)$.
At order five $Q(4,5)$ and $W(5)$ are dual and nonisomorphic.
Their line monodromy groups are $C_5$ and the dihedral group of order ten, respectively.
\end{proposition}
\begin{proof}
We use the polar models and orders in \cite[3.1.1]{PT} and the duality in \cite[Introduction]{DB}.
The Hermitian model uses the totally isotropic points and lines for $\sum_{i=0}^4 x_i^3=0$ over $\fld_4$.
For axes of symmetry on the quadrics see also \cite[Section~1.1]{KT}.

Write the quadric equation in projective coordinates over $\fld_q$ in the form
\[
 u\cdot v+Q_0(z)=0,\qquad u,v\in\fld_q^2.
\]
Use $Q_0(z)=z^2$ on $\fld_q$ for $Q(4,q)$ and the norm on $\fld_{q^2}$ for $Q^-(5,q)$.
Take $\ell$ with $v=z=0$.
Normalize $v$ off $\ell$ to a representative $v_i$ of its direction.
Choose $w_i\cdot v_i=1$ and put $J_0(x,y)=(-y,x)$.
Each fibre has fixed $i,z$ and variable $r\in\fld_q$ in
\[
 u=-Q_0(z)w_i+rJ_0v_i.
\]
Its point on $\ell$ has representative $(J_0v_i,0,0)$.

Write $B_0$ for the polar form of $Q_0$.
For directions $i\ne j$ the polar equation gives
\[
 r'-r=\frac{-Q_0(z)w_i\cdot v_j-Q_0(z')w_j\cdot v_i+B_0(z,z')}{J_0v_i\cdot v_j}.
\]
Thus simultaneous translations are deck transformations.
Transitivity forces the full additive monodromy group.

For $W(5)$ the symplectic coordinates in
Proposition~\ref{d:equal} give $z_i+z_j$ constant on each
matching. The triangle returns are reflections, so transitivity
gives the dihedral group.

At order five we can start with any line in either model.
Indeed take a basis of the isotropic two-space and choose dual vectors for the ambient nondegenerate bilinear form.
Add combinations of the first basis to the dual vectors to kill their mutual products.

If the Gram matrix of the dual vectors is $C$ and the upper right block is $I$, use coefficient matrix $-C/2$ for a symmetric form.
For an alternating form use $C/2$.
The new four-space is hyperbolic.
In the orthogonal case the determinant fixes the norm on the complementary line up to squares.
Thus these bases give isometries between any two choices of initial line.
\end{proof}

\subsection{The Hermitian quadrangle}
\begin{proposition}\label{g:hermitian}
At any line of the Hermitian quadrangle $H(4,q^2)$ of order $(q^2,q^3)$ the monodromy group on the sheets $\fld_{q^2}$ consists of the maps
\[
 \alpha\longmapsto b+u\alpha,\qquad
 \alpha\longmapsto b+u\alpha^q
 \qquad (b,u\in\fld_{q^2},\ u^{q+1}=1).
\]
\end{proposition}
\begin{proof}
Use the Hermitian form $h$ on $\fld_{q^2}^5$, linear in the first variable, from the polar model in \cite[3.1.1]{PT}.
Let $L$ be the totally isotropic two-space representing the chosen line.
Fix a basis of $L$ and representatives $p_i$ for its projective points.

Each fibre at $p_i$ consists of the points $[a+\alpha p_i]$ with $\alpha\in\fld_{q^2}$ for a suitable $a$.
The functional $x\mapsto h(x,a)$ on $L$ has kernel $\langle p_i\rangle$ by unique projection.
Scale $a$ so that $h(x,a)=\det(x,p_i)$ for all $x\in L$.
Use this normalization separately in each fibre.

For a second fibre $[c+\beta p_j]$ with $j\ne i$, put $\delta=\det(p_i,p_j)$.
Collinearity is equivalent to
\[
 0=h(a,c)+\alpha\delta-\beta^q\delta^q,\qquad
 \beta=\delta^{q-1}\alpha^q+h(a,c)^q/\delta.
\]
The coefficient $\delta^{q-1}$ has norm one.
The displayed maps in the statement form a group, so this gives the inclusion for all closed walks.

Pass to the quotient by the translations, keeping the linear or semilinear part of each map.
Choose $p_\infty=(0,1)$ and $p_z=(1,z)$ for $z\in\fld_{q^2}$.
Fix the root fibre over $p_\infty$.
The triangles through parts $\infty,0,z,\infty$ with $z\ne0$ give all the maps
$\alpha\mapsto z^{1-q}\alpha^q$ in the quotient.
Indeed the successive determinants are $-1,z,1$, and the image of $z\mapsto z^{1-q}$ is the norm-one group.
Products of these maps give all the norm-one multipliers.
Thus the image of $G$ has order $2(q+1)$.

Transitivity forces $q^2\mid |G|$.
Since $q^2\nmid 2(q+1)$, the translations in $G$ form a nonzero additive subgroup of $\fld_{q^2}$.
By conjugation it is invariant under all norm-one multipliers.
These multipliers generate the field over its prime field, since a proper subfield has at most $q$ elements and there are $q+1$ multipliers.
The additive subgroup is therefore invariant under the entire field and equals $\fld_{q^2}$.
This proves the reverse inclusion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:boundary}]
Proposition~\ref{g:boundary} gives primitivity, the trivial deck
group and the two possible ranks. Corollary~\ref{g:prime} excludes
rank three at prime degree.
At $q=2$ Proposition~\ref{g:hermitian} gives a subgroup of $S_4$ of order $4\cdot 2\cdot 3=24$ at every line of $H(4,4)$.
It is therefore $S_4$.
\end{proof}
\ifcomplete
\clearpage
\part{Classification at small orders}
\section{The remaining small orders}\label{sec:small}

Which quadrangles have five points on every line?
By \eqref{eq:divisibility} we need $4+t\mid240$. For $2\le t\le16$
this gives
\[
                   t\in\{2,4,6,8,11,12,16\}.
\]
Theorem~\ref{thm:family} excludes eleven, and Swartz~\cite{Swartz}
excludes twelve. At two the unique example $H(3,4)$ is dual to
the quadrangle of order $(2,4)$ \cite[5.3.2(ii)]{PT}.
At four the unique example is the symplectic quadrangle
$W(4)$, by Payne's theorem~\cite[6.3.1]{PT}.
At six, eight and sixteen the examples are the Ahrens--Szekeres
quadrangle $\mathrm{AS}(5)$, the Hermitian quadrangle $H(4,4)$ and
the elliptic quadric $Q^-(5,4)$. Theorem~\ref{main:class} asserts
that each is unique.

For $s=5\le t$ we have $5+t\mid600$. Combining this with the gap leaves
$5,7,10,15,25$. We deal here with the equal-parameter case.
Payne~\cite[Problem~4(i) and (iii)]{Payne} asked for the determination
of all quadrangles of orders five and $(4,16)$.
For two related characterizations, De Bruyn~\cite{DBaxis} showed
that a spread of symmetry at $(4,6)$ forces $\mathrm{AS}(5)$ and
that an axis of symmetry at order five forces $Q(4,5)$.
A single regular point at order five forces $W(5)$
\cite[Theorem~1.1]{DB}. Such a point has span of size six with
every opposite point.

Uniqueness at $(4,16)$ was stated in the corollary of Makhnev
and Paduchikh~\cite{MP}. Its proof uses their Lemma~1, which cites
Lemma~3.9 of Inoue~\cite{Inoue12}. Inoue withdrew that preprint
because of an error in the proof of this lemma. His later
paper~\cite[Theorem~3.14]{Inoue} gives a necessary condition for a
nonclassical example in terms of a $3$-design on $17$ points.
Our proof starts from two skew lines and is independent of these
results.

\subsection{Comparing a pair of lines with two of its transversals}

The words of Section~\ref{sec:words} specify which fibres a line
meets. They need not specify the points of intersection.
The proof of \cite[Theorem~5.1]{Guo} starts with the matchings
between two parts of a line cover at orders two and three.
Here we start with two skew lines and their common transversals.
Projection between any two transversals
respects the two original lines. On the remaining points it gives
a matching on $s-1$ sheets. We can now interchange the roles of
the original pair and two of the transversals. The two systems of
matchings must agree on their common points.

Section~\ref{sec:pairs} describes this comparison and, for $s=4$,
determines the ten possible types for the smaller cover under the
local clique conditions. Section~\ref{sec:grids} treats full grids,
the case where every row meets every column.
The next steps depend on the number of points on a line.
\begin{itemize}
\item For five points per line the same frame argument works at
all orders. Theorem~\ref{m:frames} singles out $\mathrm{AS}(5)$.
In every other case each skew pair lies in a full grid or a
full subquadrangle of order $(4,2)$. At six only grids would
be possible. At eight the two kinds cannot coexist, and a count
leaves only subquadrangles of order $(4,2)$, which characterize
$H(4,4)$. At sixteen a grid must occur, and counting centres
then forces classicality. The same conclusion follows by hand
from proper monodromy at one line (Proposition~\ref{q:proper}).
Section~\ref{sec:alternatives} gives alternative proofs by
counting contacts with fixed sets of points.
\item At order five we assume that neither the quadrangle nor its
dual contains a full grid. The comparison restricts the number of
agreements between words. The two possible patterns
would partition the $125$ words into triples and sets of six (Theorem~\ref{f:class}).
\end{itemize}

We indicate computational dependence in the statements, including
dependence through an earlier result. Appendix~\ref{sec:tests}
specifies the tests. Some short enumerations are given directly
in the proofs, including the shapes in Section~\ref{sec:pairs}
and the final five tables in Section~\ref{sec:five}.
\section{Two skew lines}\label{sec:pairs}
\subsection{Residual points and frames}
Fix two skew lines $R_0,R_1$ of a $\GQ(s,t)$.
We call them the initial \emph{rows} and their common transversals $C_0,\ldots,C_s$ the \emph{columns}.
The points of each column off the initial rows are its \emph{residual points}.
We call points outside all the columns \emph{exterior} to these columns.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.72cm,y=.69cm,thick,inner sep=2pt]
\foreach \i in {0,...,4}{
 \draw[ink] (\i,-.42)--(\i,4.45) node[above] {$C_{\i}$};
 \foreach \j in {1,2,3}{\filldraw[draw=accent,fill=white,line width=1.1pt] (\i,\j) circle (2.3pt);}
}
\foreach \j/\r in {4/0,0/1}{
 \draw[ink] (-.4,\j) node[left] {$R_{\r}$} -- (4.4,\j);
 \foreach \i in {0,...,4}{\fill[ink] (\i,\j) circle (2.5pt);}
}
\draw[accent,dashed] (0,2)--(1,2);
\draw[accent,->] (1,2.33) to[bend left=18] (1.98,2.94);
\node[anchor=west,scale=.93,align=left] at (4.45,2)
 {\textcolor{accent}{open circles}\\residual points};
\end{tikzpicture}
\caption{The two initial rows for $s=4$.
The dashed segment specifies an extra row through two residual points.
The arrow gives one projection onto $C_2$.
Equal heights of open circles do not specify a line.}
\label{fig:pair}
\end{figure}

\begin{lemma}\label{r:residual}
For two skew rows in a $\GQ(s,t)$, adjacency between residual points on different columns gives a cover of $K_{s+1}$ with $s-1$ sheets.
Each edge and its common neighbours in the cover form a clique.
Each exterior point has exactly $s-1$ residual contacts.
A line other than a column with $s$ residual points meets every column.
\end{lemma}
\begin{proof}
Projection between columns preserves the two row positions.
It thus gives a bijection on the other positions.
A common neighbour of an edge lies on the line of the edge.
This line misses both initial rows because its two points project to distinct points on each row.

An exterior point projects to the initial rows in distinct columns.
Otherwise it sees two points of one column.
Its other $s-1$ column projections are residual.
A line through $s$ residual points on distinct columns misses the initial rows.
Its last point cannot be exterior because it sees $s$ residual points.
\end{proof}

A graph in which the common neighbours of each edge form a
clique is \emph{diamond-free}. The forbidden induced subgraph is
a complete graph on four vertices with one edge missing. To
construct all diamond-free covers we can add one column at a time.

\begin{lemma}\label{r:extension}
Let $X$ be a diamond-free cover of a complete graph. To add one
column, partition the old vertices into sets $S$ meeting each old
column once, one set of neighbours for each new vertex.
The extension is diamond-free precisely when each component of
$X[S]$ is an isolated vertex or a maximal clique of $X$.
\end{lemma}
\begin{proof}
The partition is exactly the condition for perfect matchings with
the new column. For $x\in S$ with a neighbour $y$ in $S$, the
condition on $S$ amounts to
\begin{equation}\label{eq:complete-block}
     N_X(x)\cap S=\{y\}\cup(N_X(x)\cap N_X(y)).
\end{equation}
Indeed the right side together with $x$ is the unique maximal clique
on $xy$. Testing just one such $y$ per nonisolated $x$ suffices,
as the neighbours of $x$ in $S$ then form a clique and no path
of length two in $X[S]$ has nonadjacent ends.

In a diamond-free extension, the edge from $x$ to the new vertex
with neighbourhood $S$ gives inclusion from left to right. The
edge $xy$ gives the reverse inclusion. Conversely the component
condition makes the common neighbours of each new edge a clique.
An old edge gains at most one common neighbour, which sees the
entire old clique of the edge. This proves sufficiency.
\end{proof}

A \emph{residual table} gives the maps $t(i,j)$ between the $s-1$ residual positions of columns $i,j$.
We compose maps from right to left and use $1$ for the identity.
We normalize the table by transport from column zero.
In particular $t(0,j)=1$.

Choose two columns, say $C_0,C_1$, and take all their common transversals $R_0,\ldots,R_s$.
The two families form a \emph{frame}.
The \emph{opposite table} uses the rows for columns and $C_0,C_1$ for initial rows.
The rows and columns of indices at least two are the \emph{extra} lines of their families.

\begin{lemma}\label{r:frame}
In a frame of a $\GQ(s,t)$, label the extra rows by their residual positions on $C_0$ and the extra columns by theirs on $R_0$.
The two tables give transpose matrices for the intersections of extra rows and extra columns.
For $s=4$ they determine the induced graph on all $34-r$ points of the frame, where $r$ counts the extra intersections.
\end{lemma}
\begin{proof}
Use positions zero and one for the initial lines of the other family.
For the other positions add two to the residual labels $0,\ldots,s-2$.
Write $c_{ji}$ for position $i$ of $C_j$ and $r_{ij}$ for position $j$ of $R_i$.
For $i,j\ge2$ put
\[
 D(i,j)=1\quad\Longleftrightarrow\quad t(1,j)(i-2)=i-2,
\]
and put $D(i,j)=0$ otherwise.

The two points of $R_i$ on $C_0,C_1$ have equal projections on $C_j$ exactly when $D(i,j)=1$.
Then the common image lies on $R_i$ by projection onto that row.
Conversely an intersection gives equal projections.
Thus $c_{ji}=r_{ij}$ at these marks and whenever $i<2$ or $j<2$.
There are no other identifications.
Reversal gives the transpose.

For $s=4$ the ten lines have $50-16-r$ distinct points.
Each family gives all edges within its union by the table and the line cliques.
For a row and column that meet, each edge between them uses the intersection.

For a skew extra row and column, the tables give four disjoint pairs of their perfect matching.
Indeed each of the two points on initial columns projects to a residual point on the extra column.
The two points on initial rows give two more pairs in reverse.
The last two points must match.
\end{proof}

\subsection{Return permutations on a frame}

There is more information in the matchings than the marks recording
intersections. A return around three skew lines is the permutation
of the first line obtained by projecting successively to the second,
the third and back. Reversing direction inverts the permutation.
We will keep its cycles without orientation. Thus a fixed point gives
a loop and a transposition gives a double edge.

\begin{proposition}\label{r:return}
For an extra row $R$ use the return around $R_0,R,R_1$ on the
extra column indices. The edges of its unoriented cycles are
\begin{enumerate}
\item a loop at each extra column meeting $R$,
\item for each exterior point of $R$, the pair of columns
missing from its residual contacts.
\end{enumerate}
Interchanging rows and columns gives the corresponding description
for an extra column. Each return around three rows is known from
the row matchings, and its loops and other edges can therefore be
compared with the column contacts.
\end{proposition}
\begin{proof}
Index each point on the two initial rows by its column.
For $x\in R$, write $i,j$ for the indices of its projections on
$R_0,R_1$. The return sends $i$ to $j$. We have $i=j$ exactly
when $x$ lies on $C_i$, since a point seeing two points of a line
lies on it. Remove the two fixed indices $0,1$. At an exterior
point the two row indices are precisely the columns missing from
the residual contacts by Lemma~\ref{r:residual}.
\end{proof}

For $s=4$ there are just three extra indices. The loops determine
the entire unoriented graph, so comparing the marks in
Lemma~\ref{r:frame} already compares these cycles. For $s=5$
this remains true if at least one loop occurs. Without loops,
a four-cycle and two double edges are both possible.
Section~\ref{f:exchange} will use the exterior points to distinguish
the possibilities.

\subsection{Contacts and projections}

A point outside a set of known points is often specified only by its
neighbours in that set. We record what can be counted from this
information. We use open neighbourhoods throughout.

\begin{proposition}\label{r:traces}
Let $B$ be any set of points of a $\GQ(s,t)$ with its induced graph.
For $x\notin B$ put $W_x=N_X(x)\cap B$. Write $n(W)$ for the number
of exterior points with contact set $W$ and $z_x(W)$ for the number
of these that see $x$. For $U\subseteq B$ let $N_B(U)$ be its common
neighbours in $B$, with $N_B(\varnothing)=B$. Write $b(U)$ for the
number of common neighbours in the whole quadrangle.
\begin{enumerate}
\item A contact set meets each line in $B$ exactly once.
If it contains an edge it contains the entire \emph{trace} $D$ of
its line, the intersection of the line with $B$.
\item The counts and their restrictions to one neighbourhood satisfy
\begin{align}
 \sum_{W\supseteq U} n(W)&=b(U)-|N_B(U)|,\label{eq:frame}\\
 \sum_{W\supseteq U} z_x(W)&=b(U\cup\{x\})-|N_B(U)\cap W_x|,
       \qquad 0\le z_x(W)\le n(W).\label{eq:localframe}
\end{align}
\item For a line $L$ of trace $D$, put
\[
 U_D=\{u\in B\setminus D:N_X(u)\cap D=\varnothing\}.
\]
The $s+1-|D|$ sets $W_x\setminus D$ for $x\in L\setminus D$ are
disjoint and cover $U_D$. Empty sets are allowed. When $|D|\ge2$
the points in question are exactly the exterior points whose contacts
contain $D$.
\end{enumerate}
\end{proposition}
\begin{proof}
Projection proves the assertion for a line in $B$. An exterior
point seeing both ends of an edge lies on their line. Its trace
is the two ends together with their common neighbours in $B$.
For the equations count the common neighbours of $U$ first in the
whole graph and then among the neighbours of $x$. Remove the known
points in $B$ in each case. Finally project $B\setminus D$ onto $L$.
Exactly the points of $U_D$ project outside $D$.
\end{proof}

The empty set, singletons and pairs in \eqref{eq:frame} have known
right sides by \eqref{c:counts}. At $t=s^2$ we can also use triples
there and pairs in \eqref{eq:localframe}. Indeed the number of edges
on $U\cup\{x\}$ is determined by $W_x$ and the graph on $U$.
For $|D|\ge2$ and $u\in U_D$ the last assertion says that the sum of
$n(W)$ over $W\supseteq D\cup\{u\}$ is one. These equations express
projection even when general triple counts are unknown.

\begin{corollary}\label{m:partition}
Let a line $L$ have trace $D$ in $B$. A line contained in $B$
and disjoint from $D$ contributes one point of $U_D$ to each part
indexed by $L\setminus D$. A collinear subset of $U_D$ with more
than $s+1-|D|$ points lies in a single part.
\end{corollary}
\begin{proof}
The first line misses $L$, so it projects bijectively onto $L$.
In the second assertion two points have the same projection.
That projection lies on their line, so all the other projections
are the same.
\end{proof}

In particular, for a frame with $s=4$ each part is nonempty when
$1\le |D|\le3$, since a point outside the frame has five column
contacts. When $|D|=3$ a disjoint frame line contributes a pair split
between the two parts and every collinear triple in $U_D$ stays in one.

\subsection{Three sheets on five columns}

\begin{lemma}\label{r:ten}
Let $X$ be a cover of $K_5$ with three sheets.
Suppose that each edge and all its common neighbours form a clique.
Suppose also that no maximal clique has size four.
Up to permutations of columns and sheets there are ten possibilities.
The table gives their sizes after transport from column zero.
The exponents in the fourth column count cliques of each size.
\[
\begin{array}{c|c|r|c|c}
\text{type}&\text{code}&\text{size}&
\text{maximal cliques}&\text{fixed sets off zero}\\ \hline
0&000000&1&5^3&****\\
1&033443&40&2^{21}3^3&----\\
2&034430&30&2^{12}3^6&----\\
3&034431&60&2^{12}3^6&--00\\
4&111111&3&2^{20}5&0000\\
5&123444&180&2^{18}3^4&-21-\\
6&123454&72&2^{15}3^5&--12\\
7&123541&90&2^{12}3^6&12--\\
8&125521&6&3^{10}&1200\\
9&333333&24&2^{30}&----
\end{array}
\]
\end{lemma}

\begin{proof}
Use residual labels $0,1,2$ in $\fld_3$.
The six entries in order $12,13,14,23,24,34$ give the maps $t(i,j)$.
The digits $0,1,2,3,4,5$ give image lists $012,021,102,120,201,210$.
Set $t(i,i)=1$, $t(0,i)=1$ and $t(j,i)=t(i,j)^{-1}$.
Transport permits this choice because the four maps from zero are bijections.

For an order $\pi$ of the columns and a permutation $h$ at the new root put
\[
m(0)=h,\qquad m(i)=t(\pi(0),\pi(i))h\quad(i>0).
\]
The new map is $m(j)^{-1}t(\pi(i),\pi(j))m(i)$.
This accounts for every change of names.
The same formula applies to any number of columns and sheets.
In particular a change of root gives a bijection between normalized tables in any invariant family.

A triangle either belongs to a full clique of size five or projects to three distinct points of every unused column.
Indeed two equal images give a second triangle on one edge.
The edge condition gives four mutually adjacent points and thus a full clique.

With a full clique the two other labels form a double cover.
Any triangle there gives two further full cliques by bijectivity.
Without such a triangle every map off zero exchanges the other labels.
This gives types 0 and 4 with one and three choices.

Suppose now that there is no full clique.
First let some triangle of columns have identity return.
Put it at $012$.
The maps from $1,2$ to $j=3,4$ must be opposite shifts $p_j,-p_j$, with $p_j=\pm1$.
Indeed the images of $x,x,x$ must be distinct.
Write $e=t(3,4)$.
\begin{itemize}
\item If $p_3=p_4$, any fixed letter of $e$ gives a triangle on $034$ with equal images in column 1.
Thus $e$ is a nonzero shift.
There is no further identity triple because the three candidate shifts on $34$ are all zero.
\item If $p_3=-p_4$ and $e$ is even, exactly one of $034,134,234$ has identity return.
The three shifts to compare with $e$ are $0,2p_4,-2p_4$.
\item If $p_3=-p_4$ and $e$ is odd, each of those three triples has one fixed letter.
\end{itemize}
For equal shifts, exchange $1,2$ and exchange $3,4$ to set the two signs independently.
In the second case we can put the common column of the two identity triples at zero.
Then $e$ is the identity.

In the third case conjugate by a translation to put the fixed letter of $e$ at zero.
Exchange $1,2$ to set $p_3$ in either case.
Thus each case gives one type.
The sizes are $10\cdot2\cdot2$, $10\cdot2\cdot3/2$ and $10\cdot2\cdot3$ respectively.

Now suppose that there is no identity return and no full clique.
Call a column triple \emph{negative} if its return is odd.
Make a graph $\Gamma$ on the five columns with edges complementary to the negative triples.

Every degree is even because each edge sign occurs twice on a set of four columns.
With at most five edges the graph is empty or consists of one cycle and any isolated vertices.
Indeed its edges split into cycles.
Complementation preserves even degrees, so this gives all cases.

On the four columns off zero, colour each transposition edge by its fixed letter.
All other maps are shifts by $1$ or $-1$.
The coloured edges are the opposite edges in $K_4$ of the edges of $\Gamma$ off zero.
We use four rules on these columns.
A transposition with fixed letter $v$ sends $x$ to $2v-x$.
\begin{enumerate}
\item Incident colours differ. Otherwise a triangle through zero has two equal projections.
\item On a triangle of shifts, orient the edges in the direction of shift $+1$.
A directed cycle gives identity return.
\item For one colour and two shifts into the opposite vertex, the shifts differ.
Apply the projection test to the triangle through zero on the coloured edge.
\item If $ij,jk$ have colours $u,v$ and $ik$ has shift $p$, then $p=v-u$.
The images in $k$ of the triangle through zero on $ij$ are $u,2v-u,u+p$.
They must be distinct.
In $\fld_3$ this excludes $p=0$ and $p=u-v$.
\end{enumerate}

We now count the possibilities for each $\Gamma$.
A permutation of the labels acts on the colours and conjugates shifts by a common sign.
\begin{itemize}
\item For empty $\Gamma$ the tournament is transitive, so all $24$ orders give one type.
For complete $\Gamma$ the opposite edges have equal colours.
The six orders of the three colours give one type.
\item For a triangle take zero outside the triangle.
The coloured graph is a star.
The three colours force a directed cycle on the leaves by rule 4, contrary to rule 2.
For the complement take zero at a vertex of degree four.
The coloured graph is a triangle and an isolated vertex.
Rule 3 requires three distinct shifts into that vertex, which is impossible.
\item For a four-cycle take zero at the isolated vertex.
The coloured graph is a four-cycle $1234$.
Set its first two colours to $0,1$.
For successive colours $0,1,u,v$, the two paths from 1 to 3 give $1=u-v$.

Thus $(u,v)=(0,2)$ or $(2,1)$.
Both satisfy the other diagonal equation.
A rotation and a permutation of colours identify them.
For each cycle the first two colours have six orders.
The $15$ cycles give $15\cdot12=180$ tables.
\item For a five-cycle the coloured graph is a path.
Write its successive colours $u,v,w$.
Rule 4 gives shifts $v-u,w-v$ on the two forward diagonals.
Rule 3 makes both opposite to the forward shift between the ends.
Thus $u,v,w$ are distinct.
The $12$ cycles give $12\cdot6=72$ tables.
\item For the complement of a four-cycle put zero at the vertex of degree four.
Take the coloured edges to be $13,24$, with colours $0,v$ after translation.
Rule 3 gives the same shift on the directed edges $12,23,34,41$.
Normalize it to $+1$ by negation.

The points with labels $2,0,1$ on $1,2,3$ form a triangle.
Their images at 4 have labels $1,2v,2$, so $v=0$.
The $15$ graphs give $15\cdot3\cdot2=90$ tables.
\end{itemize}
Each count so far is an upper bound.
All choices within each case differ only by the changes of names just given.

For a direct check of attainment, compare $t(i,k)$ and $t(j,k)t(i,j)$ for $i<j<k$.
The last column of the table gives the letters of agreement for $123,124,134,234$ in order.
A dash means none and a star means all.
At $0ij$ use the fixed letters of $t(i,j)$ itself.
The labels of a triangle from letter $x$ are $x,t(i,j)(x),t(i,k)(x)$.

In types 1, 2, 3 and 5 to 9 these lists use each matched edge at most once.
For example, in type 7 the two triples off zero use labels $120$ on $123$ and $210$ on $124$.
The four triples through zero use the constant labels $0,2,1,0$ on $012,013,023,034$.
The same comparison uses at most four triples off zero in each row.

Thus the edge condition holds and there is no clique of size four in these cases.
Subtract three edges per triangle from 30 to get the counts of single edges.
Types 5 to 9 have $4,5,6,10,0$ negative triples respectively.
This verifies every upper bound and gives $506$ tables.
\end{proof}

\begin{corollary}\label{r:shapes}
Let $P$ be a pair of skew lines in a $\GQ(4,t)$.
If no three skew lines have five common transversals, the residual table has type 5 to 9.
In order from 5 to 9 the numbers of column pairs with $0,1,2,3$ extra intersections are
\[
(2,4,4,0),\quad(0,5,5,0),\quad(0,4,4,2),\quad
(0,0,0,10),\quad(10,0,0,0).
\]
\end{corollary}
\begin{proof}
Retain the three points on each column off the two lines of $P$.
Projection gives a cover of $K_5$.
Triangles are collinear, and four points of a line on four columns force the fifth.
In fact an exterior point already projects to both initial lines in distinct columns.

A full clique gives a third row with five common transversals.
An identity triple gives three columns with five common transversals.
Both contradict the hypothesis.
For each pair $ij$ an extra intersection gives a fixed letter of the triangle on $ij$ and a third column.
This counts exactly the edges of $\Gamma$ on the other three vertices,
since each such edge complements a negative triple containing $i,j$.
This gives the five lists.
\end{proof}

\subsection{Components on two symbols per coordinate}

\begin{lemma}\label{m:component}
Let $t>2$ and suppose every skew pair in a $\GQ(4,t)$ has type 0 or 8.
At any line $\ell$ join words on at least two agreements.
Each component consists of four copies of one word or of the
16 even words on five pairs of symbols, after a choice of zero
word. Accordingly, each skew pair lies in a unique full grid
or a unique full subquadrangle of order $(4,2)$.
\end{lemma}
\begin{proof}
Fix $\ell$ and a line $M$ skew to it, with word $x$.
In type 0 the full grid gives four copies of $x$ and these
exhaust all occurrences of any two of its entries.
We may therefore work in a component in which every line
forms a pair of type 8 with $\ell$.
In code $125521$ every triple of columns has one further transversal.
Each such line misses the other two columns.
Indeed each triangle return fixes just one label and the residual table has ten maximal cliques of size three.

By Lemma~\ref{c:agreements} the ten further transversals give all other words with at least two agreements with $x$.
Thus words in this component are distinct, and each such word agrees in exactly three places.
Write $x^{ij}$ for the unique word that differs at exactly $i,j$.
For distinct $i,j,k$, the words $x^{ij},x^{ik}$ agree outside $\{i,j,k\}$.
They must also agree at $i$, because they differ at $j,k$.

Thus each coordinate has a pair of symbols, the original and the unique alternative.
The pairs stay fixed across the edge $x,x^{ij}$.
For $i,j$ return to $x$.
For $k$ outside that pair take the step from $x^{ij}$ to $x^{ik}$.
Each step changes two symbols, and all pairs of positions are available.
Thus we get precisely the 16 even words.

There are $4\cdot2^2$ words on the two symbols per coordinate.
Proposition~\ref{arr:full} gives the full subquadrangle through
$\ell,M$, unique by Proposition~\ref{arr:component}.
\end{proof}

\begin{theorem}\label{m:onlyeight}
Among the $\GQ(4,t)$ with $t\ge4$, the Hermitian quadrangle
$H(4,4)$ is characterized by having type 8 at every skew pair.
\end{theorem}
\begin{proof}
By Lemma~\ref{m:component} each skew pair lies in a proper full
subquadrangle of order $(4,2)$. An exterior point needs nine
lines to reach its nine contacts there, so $t\ge8$ by
Proposition~\ref{arr:full}. By the gap theorem the possibilities
are $8$ and $16$. But $6\mid t(t+1)$ by \eqref{eq:subquad-count},
excluding sixteen. Alternatively, the last quotient in that formula
alone excludes both $6$ and $16$.

At eight we have equality $t=su$ with $u=2$.
Theorem~\ref{arr:hermitian} identifies the quadrangle.

Conversely two skew lines in $H(4,4)$ correspond to disjoint
totally isotropic two-spaces. Their sum is nondegenerate, since a
nonzero vector of one space perpendicular to the other would extend
the other to a totally isotropic three-space. They therefore belong
to a full $H(3,4)$ of order $(4,2)$ by the Hermitian model of
\cite[3.1.1]{PT}. This subquadrangle contains all five common
transversals and all matches between them. In order $(4,2)$ a span
of skew lines has size at most two by the dual of \eqref{eq:thas}. Each residual point has four matched
neighbours on the other columns and just two lines available
off its column. Neither line can meet four columns since it would
then meet all five. Thus both meet three, and the table has ten
residual triangles. Only type 8 has this property without a full row.
\end{proof}

\subsection{Opposite pairs}

\begin{lemma}\label{r:opposite}
For two skew lines of a $\GQ(4,t)$ and two of their common transversals,
the two normalized tables give transpose incidence matrices of the extra lines.
There are $14999$ ordered pairs of normalized tables that pass this condition.
\end{lemma}

\begin{proof}
Use columns 0 and 1 for the chosen transversals.
Index the extra rows by their labels on column zero.
Index the extra columns by their labels on row zero.
The extra row $R_{u+2}$ meets extra column $j$ precisely when $t(1,j)$ fixes $u$.
Indeed equal projections from the two points of the row force the intersection.
Thus reversal transposes the incidence matrix.

Apart from full rows and columns the marks form a partial matching.
This follows from the projection test for a triangle.
The next table gives the counts for a fixed column pair.
The headers give the size of a partial matching, a full column, a full row and the full square.
\[
\begin{array}{c|rrrr|rrr}
 &0&1&2&3&C&R&F\\ \hline
 0&0&0&0&0&0&0&1\\
 1&28&0&0&0&12&0&0\\
 2&12&0&0&0&18&0&0\\
 3&0&36&0&6&18&0&0\\
 4&0&0&0&0&0&3&0\\
 5&36&72&72&0&0&0&0\\
 6&0&36&36&0&0&0&0\\
 7&0&36&36&18&0&0&0\\
 8&0&0&0&6&0&0&0\\
 9&24&0&0&0&0&0&0
\end{array}
\]
Count the shapes on all ten pairs of each representative by its triangle list.
Multiply by the orbit size and divide by ten.
Column permutations act transitively on the ten choices.
Independent permutations of extra rows and columns distribute each total equally among the matrices of its shape.
Thus the number is
\[
100^2+9\cdot20^2+18\cdot8^2+6\cdot5^2+2\cdot3\cdot16+1=14999.
\]

For any further test we can keep the labelled pairs directly.
For a shorter list we can exchange the two initial rows, exchange the two initial columns or interchange the two families.
We can permute the extra rows and the extra columns separately.

Use each extra permutation on the same residual labels in the opposite description.
An exchange of initial columns preserves the row labels by identity transport, and dually for rows.
These operations rename the same ten lines.
They require no transitivity of the quadrangle.
\end{proof}
\section{Full grids in the four classifications}\label{sec:grids}
\subsection{The stars on five rows}\label{m:stars}

Fix a cell $p$ of a full grid in a $\GQ(s,t)$.
Call the cells off its row and column \emph{interior cells}.
Write $d=t-1$.

The $d$ lines through $p$ apart from its row and column are the \emph{star lines}.
Their points off $p$ are the \emph{star points}.
We call a point off the grid and off those lines a \emph{distant point}.

A distant point $x$ has $s-1$ interior contacts by Lemma~\ref{r:grid}.
For each such contact $g$, project $p$ onto $xg$.
Neither $x$ nor $g$ sees $p$, so the projection is a star point $y$.
Then $y$ is the projection of $x$ onto its star line.
The points $x,y$ share just $g$ among their grid contacts.
Thus these contacts require $s-1$ distinct star lines.

On every other star line the projection of $x$ has no grid contact in common with $x$.
Indeed a common contact must be interior and must give the same star line by projection of $p$.
Thus the line from $x$ to this projection misses the grid.

For grids there is also a direct count behind
Corollary~\ref{m:constant}. In a constant star use the $s$
permutations of the partition for colours. The $s-1$ interior
contacts of a distant point have distinct colours, or a projection
would see two of them. The remaining $d-s+1$ star projections have
the unused colour.

If $t>s$, take a star point $y$ and a line through it missing
the grid. The other $s$ points on the line are distant and each
has the colour of $y$ unused. By bijective projection to each other
star line, exactly one of them projects to this colour there.
Thus $s(d-s)=d-1$, giving $d=s+1$.

\begin{lemma}[computer-assisted]\label{m:star}
In a $\GQ(4,6)$ with a full grid every star of that grid is constant.
A $\GQ(4,8)$ has no full grid.
\end{lemma}
\begin{proof}
Test S in Section~\ref{m:teststar} excludes all nonconstant stars at both orders.
Corollary~\ref{m:constant} excludes a constant star at eight.
\end{proof}

\subsection{The affine plane on a grid}

We first give the small plane argument by hand.

\begin{lemma}\label{m:square}
Partition a square of order five into five permutations.
Up to permutations of the rows and columns there are two types.
The cyclic type consists of the maps $x\mapsto x+b$ on $\fld_5$.
Only this type admits a partition into common transversals.
Here a \emph{common transversal} is a permutation that meets each of the five permutations once.
\end{lemma}

\begin{proof}
We first suppose that two permutations have different signs.
Their quotient is an odd derangement, of cycle type $(2,3)$.
Give the two permutations the names 0 and 1.
Order the rows and columns by the two cycles.

The two permutations fill a square of order two and six cells of the opposite square of order three.
The three vacant cells there lie in distinct rows and columns.
Make them diagonal and give them the names $2,3,4$.

Each of the last three permutations must use both small rows in large columns.
Thus each uses just its own diagonal cell in the large square.
In the top right rectangle each row gives a derangement of $2,3,4$.
The two rows give opposite cycles.
The two columns of the bottom left rectangle have the same property.

We can exchange either pair of cycles independently.
In fact, interchange the two small rows and conjugate the large square by a transposition.
Rename the diagonal symbols accordingly and interchange the names 0 and 1.
This restores the two original permutations and reverses only the cycles in the bottom left rectangle.
Use the transpose operation on this argument for the other exchange.
Thus we get the single form
\[
\begin{pmatrix}
0&1&2&3&4\\
1&0&4&2&3\\
4&3&0&1&2\\
2&4&3&0&1\\
3&2&1&4&0
\end{pmatrix}.
\]
The three vacant cells before completion form a cycle in this display.
A permutation of the last three columns gives the diagonal convention.

Number the rows and columns from zero.
No common transversal uses cell $(0,0)$.
The cyclic permutation of the three large indices and symbols lets us take column 2 in row 1.
We need symbols $1,2,3$ in rows $2,3,4$ and columns $1,3,4$.
Rows 3 and 4 force columns 4 and 1.
The entry left for row 2 repeats symbol 1.

Now suppose that all signs agree.
The quotient of two distinct permutations is a five-cycle.
Normalize two permutations to $x$ and $x+1$.
Every other permutation $f$ has even sign.

The map $f(x)-3$ moves each point by $0,1$ or $-1$ on a pentagon.
Thus it is the identity, a rotation by one step, or a product of disjoint edge swaps.
In the last case it needs two swaps by parity.

Three such products need six distinct edges, which the pentagon lacks.
A rotation precludes every swap because one directed edge agrees.
If the identity occurs, every product of two swaps agrees at its fixed point.
Thus the three maps are the translations by $2,3,4$.

A common transversal now has both $f(x)$ and $f(x)-x$ permutations.
Subtract $f(0)$.
On $1,2,3,4$ the possible image lists are $2413,3142,4321$.

Indeed the permutation has no fixed point there.
Of the three double transpositions only $4321$ has distinct differences.
Direct subtraction for the six four-cycles leaves $2413$ and $3142$.
Thus the transversals are exactly $x\mapsto mx+b$ for $m=2,3,4$.
Each slope gives a partition.
\end{proof}

There are six subgroups of order five in the symmetric group of degree five.
Their cosets give $6\cdot24=144$ cyclic partitions.
Each coset determines the subgroup by the quotients of its members.

The other type has four permutations of one sign and one of the opposite sign, by the displayed square.
A quotient of type $(2,3)$ has $\binom52\cdot2=20$ choices.
Thus there are $120\cdot20$ ordered pairs of opposite signs with disjoint graphs.
Each pair has four completions by the two independent choices of cycles.
Each partition occurs eight times, so we get $1200$ more partitions.

\begin{corollary}\label{m:plane}
An affine plane of order five with two designated directions admits coordinates over $\fld_5$ with those two coordinate directions.
\end{corollary}
\begin{proof}
Use the two directions for rows and columns.
A third direction partitions the square into permutations.
The other three directions supply fifteen distinct common transversals.
The lemma gives exactly the lines of $\mathrm{AG}(2,5)$.
\end{proof}

\subsection{An example with a sign}

\begin{proposition}\label{m:AS}
The Ahrens--Szekeres quadrangle $\mathrm{AS}(5)$ has order $(4,6)$ and a full grid.
At one line the monodromy group is dihedral of order eight and has a sign on the four sheets.
\end{proposition}
\begin{proof}
We use the Payne derivative of $W(5)$ at $(1,0,0,0)$.
De Bruyn identifies this expansion with $\mathrm{AS}(5)$ in \cite[Section~2.1]{DB}.
Use the symplectic form $xw'-wx'+yz'-zy'$.
The points off the polar plane have representatives $(x,y,z,1)$.
Write $u=(y,z)$.

Each old line that misses the chosen point gives an affine line.
Its direction in the $u$ coordinates is nonzero by the symplectic equation.
The hyperbolic lines through the chosen point give the verticals of fixed $u$.
Indeed the double orthogonal complement of two points is their projective line.
Thus the lines on the affine points $(x,u)$ are the verticals and
\[
 \{(x+\lambda\det(u,v),u+\lambda v):\lambda\in\fld_5\},
 \qquad 0\ne v\in\fld_5^2 .
\]
Two distinct points $(x,u),(x',u')$ are adjacent exactly when $u=u'$ or $x'-x=\det(u,u')$.

Each point lies on seven lines.
Two adjacent points determine just one line.
A triangle with a vertical edge lies on that vertical.
In any other triangle, the three planar coordinates $u,u',u''$ satisfy $\det(u'-u,u''-u)=0$.
Thus the triangle lies on one line by the formula.
The $5\cdot6\cdot4=120$ edges from a line to points off it now give unique projection.

For fixed $y$, the two families $z=\text{constant}$ and $x-yz=\text{constant}$ give a full grid.
Take the vertical $u=0$ for $\ell$.
For each planar direction $L$ fix a representative $v_L\ne0$.
The fibre at $(x,L)$ has points $(x,\lambda v_L)$ for $\lambda\in\fld_5^*$.
For $x\ne x'$ transport from $(x,L)$ to $(x',M)$ gives
\[
 \lambda\longmapsto
 \begin{cases}
 \lambda & L=M,\\
 (x'-x)/(\lambda\det(v_L,v_M)) & L\ne M .
 \end{cases}
\]
Thus monodromy acts by dilations and dilations times inversion.
Triangles on parts $0,i,j$ with directions $L,M,M$ for $L\ne M$ give $\lambda\mapsto(j/i)\lambda$.
Three distinct directions give a dilation times inversion.
Thus we get the full dihedral group of order eight.
It permutes the two pairs of squares and nonsquares, which gives a sign.
\end{proof}

\begin{corollary}[computer-assisted]\label{m:grid}
Every $\GQ(4,6)$ with a full grid is isomorphic to $\mathrm{AS}(5)$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{m:star}, Corollary~\ref{m:arc} and Proposition~\ref{m:AS}.
\end{proof}
\begin{corollary}\label{s:orders}
Among finite thick quadrangles of order $(4,t)$ a line with a sign
occurs for exactly $t=4,6,16$. A regular line cover occurs for exactly
$t=4,16$.
\end{corollary}
\begin{proof}
Higman's inequality gives $t\le16$. By Lemma~\ref{g:sign}, a sign
requires even $t$ with $4+t\mid20t$, equivalently $4+t\mid80$.
This leaves $4,6,12,16$, and Swartz~\cite{Swartz} excludes twelve.
A regular cover gives a deck involution, hence a sign by
Lemma~\ref{g:sign}. Propositions~\ref{g:models} and~\ref{m:AS}
supply the examples.

At six a regular cover would give a $\mathrm{TD}(5,6)$ by
Lemma~\ref{g:design}. Drop one part and use two of the other parts
for row and column indices. The final two parts give a pair of
orthogonal Latin squares of order six, contrary to
Stinson~\cite{Stinson}.
\end{proof}
\subsection{A grid at order five}\label{f:gridintro}

Fix a full grid in a $\GQ(5,5)$.
Use the terms for a star from Section~\ref{m:stars}.
By Lemma~\ref{r:grid}, the $120$ exterior points give permutations of six letters.
Each of the six lines on an exterior point contains a different grid contact.
Thus every line off the grid meets the grid once.
Two adjacent exterior points have exactly one common grid contact.

Call two cells \emph{compatible} if they differ in both coordinates.
Each compatible pair occurs in four permutations, with multiplicities.
The other two common neighbours are the opposite corners of the rectangle.

\begin{lemma}\label{f:multiplicity}
In a $\GQ(5,5)$ with a full grid, every exterior permutation has multiplicity $1,2$ or $4$.
If two distinct permutations agree in $k\ge2$ places, each has multiplicity at most $4-k$.
Some cell has a nonconstant star.
\end{lemma}
\begin{proof}
Let $\pi$ have multiplicity $r$.
Take a point $y$ with permutation $\theta\ne\pi$ and a cell $q\in\theta\diff\pi$.
Exactly four cells of $\pi$ are compatible with $q$.
They project to exterior points of $qy$.

Each copy of $\pi$ also projects to an exterior point of $qy$.
Two copies are nonadjacent and already have six common neighbours in the grid.
Thus their projections are distinct.
Each projection sees exactly one of the four cells by adjacency to its copy.

If $y$ sees $k\ge2$ of the four, it differs from all these projections.
Thus $r+k\le4$.
A pair in a permutation of multiplicity three needs a fourth occurrence in a different permutation.
The inequality excludes this possibility.

If all stars are constant, Proposition~\ref{m:fivegrids} gives an
affine plane of order six. Completing by a line at infinity gives
a projective plane of order six.
Bruck and Ryser exclude this plane, by the argument at the end of Corollary~\ref{g:plane}.
\end{proof}

Choose a cell with a nonconstant star and call it $p=(\infty,\infty)$.
Write $I=\fld_5$ and use $I\cup\{\infty\}$ on both axes.
The interior is $I^2$. The ten cells with one infinite coordinate form the \emph{border}.

Write $L_0,\ldots,L_3$ for the four star lines through $p$ off the grid.
Their $20$ exterior points are the star points.
For each $L_b$ and interior cell $g$, let $y(b,g)$ be the star point on $L_b$ that sees $g$.

There are $100$ distant points.
Take one such point.
It has border contacts $(i,\infty),(\infty,j)$.
Its four interior contacts give a bijection $I\diff\{i\}\to I\diff\{j\}$.
The projection of this distant point onto each $L_b$ is a star point.
The star point and the distant point have one common grid contact $g_b$, necessarily interior.

The line to $g_b$ contains $y(b,g_b)$.
This star point is the projection of $p$ on that line.
Thus the four $g_b$ are distinct.
The tuple $(i,j,g_0,g_1,g_2,g_3)$ specifies the six grid contacts and the four star points.

We use a nonnegative integer variable for the number of distant points of each possible tuple.
Require the bound of Lemma~\ref{f:multiplicity} against each star permutation with its known multiplicity.
Require also that the contacts of $y(b,g_b)$ meet the six grid contacts just at $g_b$, for each $b$.

For each $b,g$ consider the line $m$ through $g$ and $y(b,g)$.
It contains four distant points, precisely those with $g_b=g$.
Use the grid and all star points as $B$ in Proposition~\ref{r:traces}.
Projection onto $m$ gives two sets of \emph{unit equations}.
In each equation, sum the variables of the indicated tuples on $m$ and set the sum equal to one.
\begin{enumerate}
\item For each cell compatible with $g$ outside the permutation of $y(b,g)$, take the tuples that contain that cell.
\item For each $d\ne b$ and each star point on $L_d$ other than $y(d,g)$, take the tuples that project there.
\end{enumerate}
Indeed each cell or star point in these rules misses both specified points on $m$.
Two star points on different star lines cannot be adjacent because both see $p$.

There are $4\cdot25(20+12)=3200$ equations.
Each tuple enters $4(5+3)=32$ equations.
At each assigned cell the tuple gives five other grid contacts and three other projections in the lists.
In particular, the variables are zero or one.
Each solution uses $100$ tuples and gives precisely four on each $m$.

\begin{lemma}[computer-assisted]\label{f:stars}
In a $\GQ(5,5)$ with a full grid, take a cell with a nonconstant star.
Up to labels, the star consists of two copies of each of the partitions
\[
 T:\ v-u=\text{constant},\qquad S:\ v+u=\text{constant}
 \quad ((u,v)\in\fld_5^2).
\]
\end{lemma}
\begin{proof}
The test in Section~\ref{f:branch} gives $89$ cases for a star with one specified partition.
In $62$ cases some unit equation has no term.
In another $26$ cases the equations have no simultaneous solution.
The last case has the indicated partitions.
\end{proof}

\subsection{The four solutions at the last star}

We solve the unit equations at this star by hand.
The two copies of each partition force a symmetry of the contacts about the pair of border indices.

\begin{lemma}\label{f:border}
In a full grid of a $\GQ(5,5)$ suppose that the star at $p$ has two copies each of $T$ and $S$.
The unit equations have four solutions.
At most two extend to the border, and these give at most one isomorphism type.
\end{lemma}
\begin{proof}
Write $T_0,T_1,S_0,S_1$ for the four star lines, in order of their partitions.
Call $T(u,v)=v-u$ and $S(u,v)=v+u$ the two \emph{intercepts}.
For a tuple call the two cells assigned to $T_0,T_1$ its $T$ contacts.
Define its $S$ contacts in the same way.

Put $D=(1,-1)$ and $E=(1,1)$.
Take the line from an interior cell $g$ to its star point on $T_0$.
The other four cells on $g+\grp{D}$ are compatible with $g$ and have different $T$ intercepts from $g$.
Thus each must occur once.
An assignment to either $S$ copy forces the projection there to see both cells, which is impossible.
Each such contact must use $T_1$.

Each tuple on this line has just one $T_1$ contact.
Thus each of the four tuples uses exactly one such cell.
The same argument applies with the copies or the partitions interchanged.

The two contacts on the $T$ copies now differ by a multiple of $D$.
The two on the $S$ copies differ by a multiple of $E$.

Translate the omitted row and column to zero.
The four row entries and the four column entries each sum to zero.
Thus the two midpoints have the form $m,-m$.
We show that the midpoint $m$ of the $T$ contacts is zero.
The row pairs partition $\{1,2,3,4\}$.

Let the rows be $r\pm x,-r\pm y$ and the columns $q\mp x,-q\pm y$.
If $r\ne0$, the two complementary row pairs are not opposite pairs.
Then $y=\pm x$, by the three partitions of the four letters.

Still suppose that $r\ne0$.
Then $q\ne0$ because otherwise the column entries repeat.
The nonopposite partitions are $12|34$ and $13|24$.
Their half differences up to sign are $2$ and $1$ respectively.
Thus the columns use the same partition and $q=\pm r$.

A $T$ contact and an $S$ contact cannot have the same $T$ value.
Otherwise the star point of the $T$ contact sees both cells.
This contradicts the requirement of just one common grid contact.
The same argument excludes a common $S$ value.

The $T$ values at the two $T$ contacts are $q-r\mp2x$.
Neither may equal $r-q$ at the $S$ contacts.
The $S$ values at the two $S$ contacts are $-q-r\pm2y$.
Neither may equal $q+r$ at the $T$ contacts.

For a nonopposite partition we have $r=\pm2x$ and $y=\pm x$.
If $q=r$, then $q+r=\pm y$, contrary to the second test.
If $q=-r$, then $q-r=\pm x$, contrary to the first test.
Thus $r=0$ and $y=\pm2x$.
The column pairs have different half differences up to sign.
Thus they too are opposite, and $q=0$.

Restore $z=(i,j)$.
The contacts in order $T_0,T_1,S_0,S_1$ are
\[
 z+xD,\quad z-xD,\quad z+yE,\quad z-yE,
 \qquad x\ne0,\quad y=\pm2x.
\]

For fixed $z,x$ use the line for $T_0$ at $g=z+xD$.
It requires the second cell $z-xD$ once.
These two cells determine $z,x$.
Thus exactly one value of $y$ occurs.
For fixed $z,y$ the two $S$ contacts force exactly one value of $x$.

For each $z$ we have a bijection $x\mapsto y$ of the nonzero letters.
The inputs $x,-x$ must have distinct outputs in $\{2x,-2x\}$.
Thus $y=2\epsilon(z,x)x$ with sign $\epsilon(z,x)=\epsilon(z,-x)$.

Fix $g$ assigned to $T_0$. The four projections onto $S_0$ must differ.
Their sums of coordinates are the sum at $g$ plus $2y$.
Thus the inputs $x,-x$ give distinct values of $y$.
These values belong to the same pair of opposite letters.
Thus
\[
\epsilon(g-xD,x)=\epsilon(g+xD,x).
\]
Iteration gives constancy along $D$.

The same argument with $S_0$ first gives constancy along $E$ for the inverse choice of $x$ from $y$.
Because $\{y,-y\}=\{2x,-2x\}$, this gives constancy along $E$ for each $x$ too.
Thus only the two signs at $x=1,2$ are free.

Conversely, use either sign on each opposite pair of inputs.
Take all $25$ choices of $z$ and all four nonzero $x$ for these signs.
This gives $100$ tuples.
The row and column offsets $\pm x,\pm y$ in each tuple exhaust the four nonzero letters.

We verify the unit equations.
For each direction the four contacts have three distinct intercepts, one of them twice.
The repeated intercept belongs to the two contacts of the other partition.
Thus each assigned star point sees just its own contact.
The multiplicity test at the star permits all these choices.

At fixed $g$ assigned to $T_0$, the other interior contacts have offsets
\[
 -2xD,\qquad -xD+2\epsilon x E,\qquad -xD-2\epsilon x E.
\]
The four nonzero choices of $x$ give every nonzero vector of slopes $-1,2,3$ once.
These slopes give all the compatible interior cells outside the star permutation.
The two border indices also exhaust their four possibilities.

The changes of intercept on the three other copies are $4x,2y,-2y$.
Here we measure each change from the intercept for $g$.
Each exhausts the four nonzero letters.

An exchange of two equal copies negates both signs.
Negation of the second coordinate interchanges the two families and takes the rule to its inverse.
The inverse has the same form because $1/2=-2$ in $\fld_5$.
Thus the same checks apply at every copy.

Take a line off the grid at $(i,\infty)$.
Its five exterior points are distant because no star permutation contains the border cell.
They have distinct $j$ because two adjacent points share just one grid contact.

For $r\ne0$ the contact in row $i+r$ has column $j-r$ if $r=\pm x$, and $j+r$ otherwise.
Thus for two points with $x'\ne\pm x$ the columns in this row are $j\pm r$ and $j'\mp r$.
The signs reverse between the two pairs of nonzero rows.

On each opposite pair of rows the offset differences are $2r,-2r$ for one representative $r$.
Together the differences exhaust the nonzero elements.
One difference equals $j'-j$.
The points share another contact, which is impossible.

For $x'=-x$ the four differences of offsets in the star intercepts are $\pm4x,\pm4y$.
These again exhaust the nonzero elements.
Thus one difference equals $j'-j$, so the two points project to the same star point on one copy.
A repeated projection onto a star line is impossible because the border line misses that star line.

Thus the five points have constant $x$.
For each $i,x$ there are exactly five choices of $j$.
Thus the value of $x$ specifies the line at this border cell.

Transposition gives the same conclusion on the other border because it sends $x$ to $-x$ and preserves $y$.

Exchange the $S$ copies to make the sign at 1 positive.
Suppose that the sign at 2 is negative.
Use triples $(i,j,x)$ to name the distant points.
The points $(0,0,1)$ and $(0,1,1)$ lie on one border line.
The point $(2,3,3)$ sees the first on the interior line for $T_1$ at $(4,1)$.
It sees the second on the interior line for $S_1$ at $(3,4)$.

The point $(2,3,3)$ misses the border point, contrary to unique projection.
Thus the signs agree.
An exchange of the two $S$ copies identifies the two choices.
The grid, the star, the interior lines and the border lines now determine the geometry.
\end{proof}

\begin{proposition}[computer-assisted]\label{f:grid}
A $\GQ(5,5)$ with a full grid is isomorphic to $Q(4,5)$.
A $\GQ(5,5)$ whose point graph contains an induced $K_{6,6}$ is isomorphic to $W(5)$.
Equivalently, a single regular pair of skew lines suffices in the first assertion.
A single regular pair of noncollinear points suffices in the second.
\end{proposition}
\begin{proof}
Lemmas~\ref{f:multiplicity}, \ref{f:stars} and \ref{f:border} give uniqueness in the grid case.
In $Q(4,5)$ take the section $z=0$ of $x_0x_1+x_2x_3+z^2=0$.
The points of this section are the projective matrices of rank one
\[
 \pmat{x_0&x_2\\-x_3&x_1}=u v^\top,\qquad [u],[v]\in\mathrm{PG}(1,5).
\]
Each fixed $[u]$ gives a line and each fixed $[v]$ gives a line.
These two families give the grid.

An induced $K_{6,6}$ on points gives a full grid in the dual geometry.
Use the duality in Proposition~\ref{g:models}.

In either geometry a skew pair is \emph{regular} if its span has size six.
Its six common transversals and the six lines in the span give a full grid.
Conversely, two rows of a full grid form a regular pair.
\end{proof}
\section{Five points per line}\label{m:middle}

The second parameter need not be specified to recover a line
from some of its points. We will use this observation to prove
that a $\GQ(4,t)$ with $t\ge4$ and no full grid is $H(4,4)$.
The same argument singles out a frame that determines all of
$\mathrm{AS}(5)$.

\subsection{Completing a line}

Suppose the known points $B$ are a union of lines, with all
adjacencies known. Take a maximal clique $D$ of the induced graph,
where $2\le |D|<s+1$. It is the trace of a unique line $L$.
Put $h=s+1-|D|$. To add the $h$ missing points of $L$, we have
only to decide where the points of $U_D$ project
(Proposition~\ref{r:traces}). Call these points free and give them $h$ colours according to
their projections. As in Lemma~\ref{r:extension}, a colour class
is built out of cliques of the old graph.

\begin{lemma}\label{r:completion}
In such a colouring the following conditions hold.
\begin{enumerate}
\item On every full line of $B$ disjoint from $D$, each colour
occurs once among the points of $U_D$.
\item In each colour class every component is a single vertex
or a maximal clique of the old graph of size at most $s$.
\end{enumerate}
Conversely, any colouring with these properties extends the graph
to a diamond-free graph with cliques of size at most $s+1$, and
with unique projection onto $L$ and the old full lines.

If $h=2$, join two points of $U_D$ when they lie together on a
trace of size at least three. If this graph is connected, the
colouring is unique up to interchange whenever it exists.
\end{lemma}
\begin{proof}
The first condition is Corollary~\ref{m:partition}.
If two adjacent points have the same colour, their line contains
their projection. Thus its whole trace has that colour. Two such
traces through one point coincide, since they have the projection
in common as well. This proves the second condition.

For the converse, add a clique of $h$ vertices, each joined to
$D$ and its own colour class. On $D$ the old clique becomes $L$.
Off $D$ an old edge gains at most one common neighbour, and
if it does, its entire clique sees that neighbour. For an edge
from a new vertex to its colour class, the common neighbours are
the rest of the component containing its old end. These checks
give the clique assertions, since there are no edges from $D$ to
$U_D$. Projection onto $L$ holds by construction. An old full
line meeting $D$ contains no free point, and all others satisfy
the first condition.

Finally let $h=2$. On a trace of size at least three lying in
$U_D$ all colours coincide by Corollary~\ref{m:partition}.
On any other trace two free points have different colours, by the
second condition. Each edge therefore determines one colour from
the other.
\end{proof}

\subsection{A frame determining the quadrangle}

Recall that $r$ counts intersections of extra rows with extra
columns, after the two initial lines in each direction have been
specified.

\begin{theorem}[computer-assisted]\label{m:frames}
In a $\GQ(4,t)$, a frame with $r<3$ forces $r=0$ and the
quadrangle is $\mathrm{AS}(5)$. Up to labelling and interchange
of rows and columns the two codes are $334303$ and $334430$.
Conversely this frame occurs in $\mathrm{AS}(5)$.
\end{theorem}
\begin{proof}
Lemmas~\ref{r:ten} and~\ref{r:opposite} give the possible
tables in the two directions. Lemma~\ref{r:frame} gives the graph
on the $34-r$ frame points. Choose an incomplete trace and try
every colouring in Lemma~\ref{r:completion}, identifying colourings
that differ only in the names of the colours. Each gives the
whole induced graph on a larger union of lines, so repeat.
A trace with no colouring ends a branch. In a quadrangle one
branch must persist, since every projection on the next line
supplies one of the colourings.

Up to the changes of labels in Section~\ref{m:completiontest},
the numbers of frames for $r=0,1,2$ are $58,21,7$. With the single
exception in the statement the branches all end within nine
line completions. Section~\ref{m:completiontest} gives the
enumeration, including a check by two different ways of listing
the colourings.

For the exception, realize the frame in the coordinates of
Proposition~\ref{m:AS}. Take the two rows
\[
 R_0=\{(0,0,z): z\in\fld_5\},\qquad
 R_1=\{(a,1-a,a): a\in\fld_5\}.
\]
Use the columns through the points on $R_0$ in the order
$z=0,4,2,3,1$. Take the rows through the points $(0,y,0)$ of
the first column in the order $y=0,1,3,4,2$. This gives the
specified graph.

We can now use the model to specify which line to add next.
Take a trace of size four whenever possible. Otherwise take a
trace of size three with the connectedness property of
Lemma~\ref{r:completion}. In either case any isomorphism of the
known graph into an induced subgraph of a quadrangle extends to
the next line, since the model supplies a colouring and it is
unique up to names. The check in Section~\ref{m:completiontest}
uses 16 traces of size three and 59 of size four. We reach
$34+2\cdot16+59=125$ points. Each line of the model is now a
clique of size five and hence a full line in the quadrangle.
A proper full subquadrangle of order $(4,6)$ would give
$t\ge4\cdot6$ by Proposition~\ref{arr:full}, contrary to
$t\le16$.
\end{proof}

\begin{corollary}[computer-assisted]\label{m:type}
In a $\GQ(4,t)$ other than $\mathrm{AS}(5)$ every skew pair
has type 0 or 8. In particular, for $t\ge4$ the only quadrangle
of order $(4,t)$ without a full grid is $H(4,4)$.
\end{corollary}
\begin{proof}
By Theorem~\ref{m:frames}, every choice of two columns gives
at least three extra intersections. The table in
Lemma~\ref{r:opposite} leaves only types 0, 4 and 8.
In type 4 the intersections form a full row. The opposite table
must have a full column, which requires one of types 1 to 3.
This leaves 0 and 8.

Type 0 gives a full grid, as does $\mathrm{AS}(5)$ itself.
Theorem~\ref{m:onlyeight} now gives the characterization in
both directions.
\end{proof}
\subsection{Can the two kinds of components coexist?}

The next test uses the same completion rule on a union of
two subquadrangles.

\begin{lemma}[computer-assisted]\label{m:cross}
A full grid and a full subquadrangle of order $(4,2)$ in a
$\GQ(4,t)$ cannot have two intersecting lines in common.
\end{lemma}
\begin{proof}
Suppose that in a full subquadrangle $Y$ of order $(4,2)$
the lines $A,B$ of the grid meet at $p$. No grid belongs to
$Y$, by Proposition~\ref{arr:full}. In fact $Y$ has no further
point of the grid. Indeed such a point and its projection onto $B$ would give
a grid line in $Y$ skew to $A$, contrary to the uniqueness in
Proposition~\ref{arr:component}.

Write $A\setminus\{p\}=\{a_1,\ldots,a_4\}$ and
$B\setminus\{p\}=\{b_1,\ldots,b_4\}$. The other sixteen cells
$x_{ij}$ project to $a_i,b_j$. Their contacts in $Y$ are ovoids
$O_{ij}$ by Proposition~\ref{arr:full}. We have
\[
  a_i,b_j\in O_{ij},\qquad
  O_{ij}\cap O_{ik}=\{a_i\}\quad(j\ne k),\qquad
  O_{ij}\cap O_{kj}=\{b_j\}\quad(i\ne k).
\]
Indeed two cells in the same row have all their common neighbours
on that row, which meets $Y$ in one point. The column argument
is identical.

Section~\ref{m:completiontest} reconstructs $Y$ from a frame.
It has 200 ovoids. The numbers of possible arrays after one,
two, three and four rows are $26,10,2,2$. In both remaining
graphs take the contact of $x_{11}$ on the third line of $Y$
through $p$. The line from $x_{11}$ to this contact has no
colouring as in Lemma~\ref{r:completion}.
\end{proof}

\begin{theorem}[computer-assisted]\label{m:final}
Every $\GQ(4,6)$ is isomorphic to $\mathrm{AS}(5)$.
Every $\GQ(4,8)$ is isomorphic to $H(4,4)$.
\end{theorem}
\begin{proof}
Assume first that the quadrangle is not $\mathrm{AS}(5)$.
By Corollary~\ref{m:type} and Lemma~\ref{m:component}, each
skew pair lies in a full grid or in a full subquadrangle $Y$
of order $(4,2)$. The latter requires $t\ge8$.

At eight, every line meets $Y$ by Proposition~\ref{arr:full}.
If a grid shares a line with $Y$, take a parallel grid line
and project its point of contact with $Y$ onto the shared line.
The joining line belongs to both, contrary to Lemma~\ref{m:cross}.
Thus no line belongs to both kinds of subquadrangles. They cannot
even occur on different lines. Indeed choose one line in a grid
and a skew line in $Y$. The subquadrangle containing this pair
would give a line of both kinds.

It remains to exclude the case of grids only at both orders.
At six, every word at a line would occur four times. Keeping
one copy of each gives an orthogonal array of length five
on six symbols of index one, by Lemma~\ref{c:array}. Four
positions already give two orthogonal Latin squares of order
six, impossible by Stinson~\cite{Stinson}. At eight the grid
count in \eqref{eq:subquad-count} with $u=1$ would be
\[
      \frac{8^2\cdot9\cdot33}{10},
\]
which is not an integer. Thus six is excluded under our
assumption, and at eight every pair has type 8.
Apply Theorem~\ref{m:onlyeight}. Propositions~\ref{m:AS}
and~\ref{g:models} give existence.
\end{proof}
\subsection{At sixteen}\label{q:section}

In this section \emph{classical} means isomorphic to $Q^-(5,4)$.
The point graph $X$ has parameters $(325,68,3,17)$.
Corollary~\ref{m:type} forces a grid. To see why one grid suffices,
we use the triple counts $N(e)$ of Corollary~\ref{ev:triple}.
They determine the multiplicities of permutations up to parity
and count the edges between certain copies of these permutations.
A second count at the grid points gives the contradiction in the
nonclassical case.

\begin{lemma}\label{q:centres}
In a $\GQ(s,s^2)$ suppose $Z=A\cup T$ induces a complete bipartite graph with
$|A|=s+1$, $|T|=b$. Put $n_x=|N_X(x)\cap Z|$ and
$w(n)=(n-1)(n-2)/2$. Then
\begin{equation}\label{eq:contactweight}
 \sum_{x\notin Z}w(n_x)=\binom{s}{2}(s+1-b)^2,\qquad
 \sum_{x\notin Z}n_x w(n_x)=\binom{s}{2}(s+1)(s+1-b).
\end{equation}
In particular an induced $K_{4,5}$ in a $\GQ(4,16)$ forces classicality.
\end{lemma}

\begin{proof}
Write $a=s+1$. To sum $w(n)=1-n+\binom n2$ over points outside $Z$,
count incidences with singletons and pairs in $Z$, then subtract
the contributions from $Z$. By \eqref{c:counts} the sum is
\begin{align*}
 &a(s^3+1)-(a+b)s(s^2+1)
 +(s^2+1)\left(\binom a2+\binom b2\right)+(s-1)ab\\
 &\hspace{30mm}{}-a w(b)-b w(a)=\binom{s}{2}(a-b)^2.
\end{align*}
An outside point seeing both sides sees just one point of each,
since it lies on their line. No outside point sees three members
of $T$, since $A$ supplies all their centres. Thus $n_x\ge3$ outside
$Z$ means all contacts lie in $A$. Each triple in $A$ has $a-b$
centres outside $Z$. Now $n w(n)=3\binom n3$ gives the second sum.

For $b=s$ the weighted mean of $n_x$ is $s+1$, its maximum.
The weights are nonnegative with positive sum, so some outside point
sees all of $A$. It completes an induced $K_{s+1,s+1}$.
For $s=4$ any triad in one side is then \emph{3-regular}. Its
centres form the other side, and any three of these have precisely
the first side for their centres. The theorem of
Thas~\cite[6.3.2]{PT} gives classicality.
\end{proof}

Inoue~\cite[Corollary~3.15]{Inoue} gives the stronger conclusion
at $(4,16)$ that even an induced $K_{4,4}$ forces classicality.
For $K_{4,5}$ one can already use his Lemmas~3.3 and~3.4.
Fix two points on the smaller side. The other two determine
the same block of size five on the $17$ common neighbours of
the fixed pair. A repeated block forces classicality.

We will use a local version of \eqref{eq:contactweight} for
$s=4$ and $b=3$. If $y\notin Z$ sees no point of $T$ and sees
$r$ points of $A$, then
\begin{equation}\label{q:localweight}
 \sum_{x\sim y,\ x\notin Z}w(n_x)=12-\frac{3r(5-r)}2.
\end{equation}
Indeed on the 68 neighbours of $y$ the single-contact sum is
$17(8-r)+3r$. Each pair in $Z$ contributes $N(e)$ to the pair sum,
where $e$ counts edges of the pair together with $y$. There are
$\binom{5-r}2+3$ edgeless triples and $(r+3)(5-r)$ with one edge.
The others contribute zero. Subtracting the $r$ neighbours in $A$
gives
\[
 68-(136-14r)+5\left(\binom{5-r}2+3\right)+(r+3)(5-r)-r,
\]
as asserted.

\begin{lemma}\label{q:grid}
A $\GQ(4,16)$ is classical if it contains a full grid or three skew lines with five common transversals.
\end{lemma}

\begin{proof}
Assume first that a nonclassical example contains a full grid.
We use the permutations of Lemma~\ref{r:grid}.
Three grid points in distinct rows and columns have no centre in the grid.
Just two permutations contain those three points, and they differ by a transposition.
By Corollary~\ref{ev:triple} their multiplicities sum to five.

Transpositions generate $S_5$.
Thus each parity has constant multiplicity.
Four copies of one permutation give an induced $K_{4,5}$, because two copies share five neighbours.
Thus the two multiplicities are three and two.
Call the respective permutations \emph{majority} and \emph{minority} permutations.

\smallskip\noindent\emph{A count at a majority permutation.}
Let $T$ be the three copies of a majority permutation $\sigma$ and
$A$ its five grid points. Use $Z,n_x,w$ from Lemma~\ref{q:centres}.
Outside $Z$ at most three contacts are possible, since another
permutation agrees with $\sigma$ at most three times and a grid
point outside $A$ sees two members of $A$. Thus the weight is the
indicator of two sets
\[
 O=\{x\notin Z:n_x=0\},\qquad D=\{x\notin Z:n_x=3\}.
\]
By \eqref{eq:contactweight}, $|O|+|D|=24$ and $3|D|=60$.
The twenty points of $D$ are the two copies of each $\sigma\tau$
for a transposition $\tau$. The four points of $O$ are independent.
Indeed a line on two of them must receive all eight projections
from $Z$ at its other three points. At least two would receive
three each, requiring six projections from $A$.

Apply \eqref{q:localweight} with $r=0$ on $O$ and $r=3$ on $D$.
Every point of $O$ sees twelve in $D$, and every point of $D$ sees
three in $D\cup O$. The number of edges in $D$ is
\[
 \frac{20\cdot3-4\cdot12}{2}=6 .
\]

\smallskip\noindent\emph{Edges at grid points.}
Each grid point belongs to twelve minority permutations.
Their 24 copies lie on the fifteen lines through the point other than the grid lines.
Thus at least nine adjacent pairs of copies occur there, by $\binom m2\ge m-1$ on each line.
Each pair agrees in just that position.

The relative permutation is even and fixes no other position.
Thus it is a double transposition.
The two orders of its disjoint factors give two intermediate majority permutations.
Both count this edge in their sets $D$.
This contradicts $60\cdot6<25\cdot9\cdot2$ and proves the grid assertion.

\smallskip\noindent\emph{Three rows.}
Three skew rows with five common transversals give either a full
grid or an induced $K_{5,5}$ by Lemma~\ref{r:twopoints}.
The grid case was just proved, and Lemma~\ref{q:centres} handles
the other case.
\end{proof}

\begin{proposition}\label{q:proper}
If the monodromy group at one line of a $\GQ(4,16)$ is a proper subgroup of $S_4$, then the quadrangle is classical.
\end{proposition}

\begin{proof}
At the specified line $\ell$, transitivity gives group order $4,8$ or $12$.
The only subgroup of index two is $A_4$, because the transpositions form one conjugacy class and generate $S_4$.
Lemma~\ref{g:bound} excludes $A_4$.

Each subgroup of order four or eight lies in a Sylow 2-subgroup.
The stabilizer of a partition into two pairs has order eight, so every such subgroup preserves two pairs.
The simultaneous exchange within both pairs centralizes the group.
Thus it gives a deck involution by Lemma~\ref{g:transport}.

Take a line $M$ skew to $\ell$.
Its image occupies the same five fibres, one point in each, and has no point on $M$.
Thus the five fibre lines meet three skew lines.
Lemma~\ref{q:grid} applies.
\end{proof}

\begin{theorem}[computer-assisted]\label{q:classical}
Every $\GQ(4,16)$ is isomorphic to $Q^-(5,4)$.
\end{theorem}
\begin{proof}
Corollary~\ref{m:type} forces a full grid. Lemma~\ref{q:grid}
then gives classicality, and Proposition~\ref{g:models} gives
existence.
\end{proof}
\section{Alternative tests on the contacts}\label{sec:alternatives}

Here we give a second route to the three classifications.
We keep the initial point set fixed and count how often each
set of contacts can occur. At six and eight we use all ten
lines of a frame. At sixteen, triple counts allow us to use
just five columns. Neither argument uses the search by line
completion in Theorem~\ref{m:frames}.

\subsection{A grid from three lines}

\begin{lemma}\label{m:K55}
A $\GQ(4,6)$ has a full grid if either condition holds.
\begin{itemize}
\item Its point graph has an induced $K_{5,5}$.
\item Three pairwise skew lines have five common transversals.
\end{itemize}
\end{lemma}
\begin{proof}
First take the two independent sets $U,V$ of an induced $K_{5,5}$.
Each of the 25 lines between them has three interior points.
Each interior point sees only the two ends among $U\cup V$ by projection onto the line.
Thus the 75 interior points differ.
The other $125-85=40$ points each see members of at most one set.
Indeed any common neighbour of two adjacent points lies on their line.

Let $m(x)$ count neighbours in $U\cup V$ for each of the 40 points.
Each vertex of $U\cup V$ has two further lines through it, each with four of the 40 points.
Each pair in the same set has two further common neighbours beyond the opposite set.
Thus
\[
 \sum_x m(x)=80,\qquad
 \sum_x\binom{m(x)}2=2\binom52\cdot2=40,\qquad
 \sum_x(m(x)-2)^2=0.
\]
Every $m(x)$ equals two.

At each vertex of $U$ take its pair of further lines.
Between any two pairs the intersections give a bijection.
Indeed the two further common neighbours use distinct lines at each vertex by projection.
Three lines from distinct pairs cannot meet pairwise.
They must then concur at a point with at least three neighbours in $U$.

The intersection graph on these ten lines is therefore triangle-free
and regular of degree five, counting the intersection within each
pair. As in Lemma~\ref{r:twopoints} it is $K_{5,5}$. Its two classes
are the rows and columns of a full grid.

For the second condition apply Lemma~\ref{r:twopoints}. Its two
outcomes are a full grid and the first condition just treated.
\end{proof}

\subsection{Partitions of the contacts on a frame}

Here and below a frame has two initial rows $R_0,R_1$ and two initial columns $C_0,C_1$.
Write $c_{ji}$ for position $i$ on $C_j$ and $r_{ij}$ for position $j$ on $R_i$.
We use positions $2,3,4$ for residual labels $0,1,2$, respectively.
A pair of codes always gives the column code first.
We give three direct arguments that avoid a computer search on ten of the cases in Section~\ref{m:testframe}.

\begin{lemma}\label{m:four}
In a $\GQ(4,t)$ take two skew rows $R_0,R_1$ and their common transversals $C_0,\ldots,C_4$.
Complete the rows by the other transversals of $C_0,C_1$.
Use the six digits of the three-sheet table in each direction.
No frame has column code $134430$ or $134431$ together with row code $134431$ or $134521$.
\end{lemma}

\begin{proof}
Write $c_{ji}$ for point $i$ of $C_j$ and $r_{ij}$ for point $j$ of $R_i$.
Positions $2,3,4$ have residual labels $0,1,2$.
Projection from line zero preserves these labels in each family.
Here $c_{ji}=r_{ij}$ if $i<2$, $j<2$ or $i=j=2$.
The codes give no other intersections.

The points $c_{02},c_{32},c_{42}$ lie on a line $L$.
Indeed transport from zero gives the first two edges, and either last digit fixes label zero.
The projections of these three points are
\[
\begin{array}{c|ccc}
 &c_{02}&c_{32}&c_{42}\\ \hline
R_1&c_{01}&c_{31}&c_{41}\\
R_3&c_{03}&r_{32}&c_{13}\\
R_4&c_{04}&c_{14}&r_{42}
\end{array}
\]
For a skew row and column the first two positions in both directions give four pairs by Lemma~\ref{r:frame}.
The unused positions give the fifth.
For instance, on $R_3,C_3$ the first two row positions project to $c_{33},c_{34}$.
The first two column positions project to $r_{33},r_{34}$ in some order.
Thus $c_{32}$ sees $r_{32}$.

The line misses the other two columns because a fourth residual point forces a full transversal.
Such a point in column 1 or 2 must have label zero by projection from $c_{02}$.
The maps on $13,23$ do not fix zero.

The line misses $R_0$ by projection of each point on its own column.
It meets $R_2$ at $c_{02}$.
The displayed projections show that it misses the other rows.
Thus the three points form the whole trace.

The unused pairs on $R_3,R_4$ are $r_{33},r_{34}$ and $r_{43},r_{44}$.
Let $U$ consist of the frame points outside the trace with no neighbour in the trace.
The points $c_{21},r_{33},r_{44}$ lie in $U$ and are collinear.
The row maps on $13,14$ send zero to $1,2$ and the last row digit exchanges these letters.
Thus all three project to one point of $L$ by Corollary~\ref{m:partition}.

The unused pairs on $R_3,R_4$ force $r_{34},r_{43}$ to project to the other exterior point.
But both lie on a line with $c_{22}$.
The maps on $23,24$ send zero to $2,1$ in both row codes.
Thus $c_{22}$ sees that same exterior point and also $c_{02}$ on $L$, a contradiction.
\end{proof}

\begin{lemma}\label{m:single}
Let $X$ be the point graph of a generalized quadrangle of order $(4,t)$.
Take two skew rows $R_0,R_1$ and their five common transversals
$C_0,\dots,C_4$.  Let $R_2,R_3,R_4$ be the other common transversals
of $C_0,C_1$.  Call the lines of indices $2,3,4$ extra rows and columns.

Write $c_{ji}$ for point $i$ on $C_j$ and $r_{ij}$ for point $j$ on $R_i$.
Use $c_{ji}=r_{ij}$ at the intersections with $i<2$ or $j<2$.
On each family, use labels $0,1,2$ for points $2,3,4$.
Choose the labels so that projection from line zero preserves them.

For each family, record the maps on these labels in the order
$12,13,14,23,24,34$.  Let digits $0,1,2,3,4,5$ denote the image lists
$012,021,102,120,201,210$, respectively.
The column and row codes cannot be $133454$ and $134424$, respectively.
\end{lemma}

\begin{proof}
Suppose that the codes hold.  Let $B$ denote the union of the ten lines.
Two adjacent points in $X$ and all their common neighbours form a line.
For a line $L$, its trace is $L\cap B$.
A point outside $B$ has one contact on each of the ten lines.

Take $i,j\ge 2$.  The lines $R_i,C_j$ meet if and only if
the map from $C_1$ to $C_j$ fixes label $i-2$.
The only such intersection is
$c_{22}=r_{22}$.  For each skew pair, the codes give the images of
the first two points in each direction.  These four pairs force the
last pair.  For example, the images on $C_4$ of the five points on
$R_3$, in order, are $c_{43},c_{44},c_{41},c_{42},c_{40}$.

Consider the lines $A,D,E$ with the traces below.  The first two
points in each trace specify the line.  The last two columns list the
possible contacts on $R_3$ and $C_3$ for points outside $B$.
\[
\begin{array}{c|c|c|c}
 & \text{trace} & R_3 & C_3\\ \hline
 A & c_{24},c_{33},c_{42} & r_{32},r_{34} & c_{33}\\
 D & r_{24},r_{44},c_{40} & c_{03},c_{13} & c_{32},c_{34}\\
 E & r_{23},r_{42} & c_{03},c_{13},r_{34} & c_{32},c_{33},c_{34}
\end{array}
\]
To check a trace, take the common neighbours in $B$ of the first
two points.  Take a frame line disjoint from the trace.
To check its contact list, delete the projections of all trace
points onto that line.
For instance, $c_{24},c_{33},c_{42}$ exclude $c_{13},c_{03},r_{33}$
on $R_3$.  They exclude $c_{04},r_{44},c_{14}$ on $R_4$.
Thus $A$ also permits just $r_{42},r_{43}$ on $R_4$.

The point $r_{23}$ has no neighbour in the trace of $A$.
Let $x$ be its projection onto $A$.  If $x$ has contact $r_{32}$,
then $x$ lies on the line through $r_{23},r_{32},c_{41}$.
This contradicts contact $c_{42}$ on $C_4$.
Thus $x$ has contact $r_{34}$.

If $x$ has contact $r_{43}$, then it lies on the line through
$r_{34},r_{43},c_{22}$.
This contradicts contact $c_{24}$ on $C_2$.
Thus $x$ has contact $r_{42}$ and lies on $E$.

The point $c_{23}$ has no neighbour in the union of the traces of $D$ and $E$.
Let $y$ and $z$ be its projections onto $D$ and $E$, respectively.
The point $x$ has contact $c_{24}$ on $C_2$, so $z\ne x$.
The contacts $r_{34},c_{33}$ of $x$ cannot recur at $z$ by projection onto $E$.
Thus both $y$ and $z$ have contacts in
$\{c_{03},c_{13}\}$ and $\{c_{32},c_{34}\}$.

Contact $c_{03}$ forces $c_{43}$ on the line through
$c_{03},c_{23}$.  But $c_{43}$ has neighbours $c_{40}$ on $D$
and $r_{42}$ on $E$.
Contact $c_{32}$ forces $c_{14}$ on the line through
$c_{32},c_{23}$.  But $c_{14}$ has neighbours $r_{44}$ on $D$
and $r_{42}$ on $E$.

Thus both $y$ and $z$ lie on the line through $c_{13},c_{34}$.
The point $c_{23}$ is not adjacent to $c_{13}$.
Its unique projection onto this line gives $y=z$.
This point has two contacts $r_{24},r_{23}$ on $R_2$, a contradiction.
\end{proof}

\begin{lemma}\label{m:two}
Let $X$ be the point graph of a generalized quadrangle of order $(4,8)$.
Take skew rows $R_0,R_1$ with common transversals $C_0,\ldots,C_4$.
Complete the rows by the other three transversals of $C_0,C_1$.
Use $c_{ji}$ for point $i$ on $C_j$ and $r_{ij}$ for point $j$ on $R_i$.
Identify $c_{ji}=r_{ij}$ when $i<2$ or $j<2$.

Use residual labels $0,1,2$ at positions $2,3,4$ by transport from line zero in each family.
Code the maps on $12,13,14,23,24,34$ by ranks from zero in lexicographic order.
If the column code is $333343$, then the row code is neither
$334334$ nor $334404$.
\end{lemma}

\begin{proof}
Suppose that the column code is $333343$ and the row code is $334334$
or $334404$.  No extra row meets an extra column.
Let $B$ denote the union of the ten lines.

Let $U$ be the set of points outside $B$ with two contacts among
$c_{00},c_{01},c_{10},c_{11}$.  The contacts must be opposite corners.
Each pair of opposite corners has nine common neighbours, of which
just two lie in $B$.  Thus $|U|=14$.

The cycle $2\mapsto3\mapsto4\mapsto2$ on column indices preserves
the data.  It acts on the first index of $c_{ji}$ and the second
index of $r_{ij}$.  The column maps for $23,34,42$ are equal.
The same holds for $12,13,14$.  All row maps commute with the cycle.
We use the cycle to repeat deductions, without any assumption on
automorphisms of $X$.

Here are four traces for each case.  Use $P_1$ for $334334$ and
$P_2$ for $334404$.  Write $P$ for the applicable line.
The two middle columns list possible contacts for points of each
line outside $B$.  Each list omits the projections of the trace
onto the indicated row.  No point in the last column has
a neighbour in the trace.
\[
\begin{array}{c|c|c|c|c}
 &\text{trace}&R_0&R_1&\text{points to project}\\ \hline
 A& c_{22},c_{33},c_{44}& c_{00},c_{10}& c_{01},c_{11}& -\\
 P_1& r_{33},r_{22}& c_{00},c_{10},c_{40}& c_{01},c_{11},c_{31}&r_{44}\\
 P_2& r_{33},r_{24}& c_{00},c_{10},c_{20}& c_{01},c_{11},c_{41}&r_{43}\\
 Q& r_{33},r_{42}& c_{00},c_{10},c_{40}& c_{01},c_{11},c_{41}&c_{44}\\
 S& r_{33},c_{42}& c_{00},c_{10},c_{20}& c_{01},c_{11},c_{31}&c_{22},c_{24}
\end{array}
\]
The codes give four pairs between each skew row and column.
The unused pair completes the projection.  For example, the projections
of $r_{30},\dots,r_{34}$ onto $C_4$ are
$c_{43},c_{44},c_{41},c_{42},c_{40}$, in order.
The line $A$ permits the pairs
\[
 \{r_{22},r_{24}\},\qquad \{r_{32},r_{33}\},\qquad
 \{r_{42},r_{43}\}
\]
on $R_2,R_3,R_4$, respectively.  On each row its two exterior points
use the two contacts once each.

The line $A$ gives two points of $U$.  The three lines in its cyclic
orbit have different contacts on $C_2$.  They give six distinct points.

We next find three points of $U$ with contact $r_{33}$.
Project the indicated point of $R_4$ onto $P$.
The projection has contacts on all three extra rows outside $C_0,C_1$.
Thus its contacts on $C_0,C_1$ must be corners.
On $Q$, the projection of $c_{44}$ cannot use $c_{40}$ or $c_{41}$.
It also belongs to $U$.

The line $C_2$ misses $S$.  Thus $c_{22}$ and $c_{24}$ have
distinct projections onto $S$.
Neither projection can use $c_{20}$.
At most one can use $c_{31}$.  Choose one that does not.

The lines $P,Q,S$ meet only at $r_{33}$, so the three points differ.
The cycle gives nine distinct points, three per contact on $R_3$.

None of the nine points can lie on $A$.
For $S$ and its cyclic copies, the required pairs of column contacts
are
\[
 (c_{42},\{c_{22},c_{24}\}),\quad
 (c_{22},\{c_{32},c_{34}\}),\quad
 (c_{32},\{c_{42},c_{44}\}).
\]
Each pair conflicts with a contact of $A$.
For $Q$, the three source points are $c_{44},c_{24},c_{34}$.
Only the first agrees with $A$.
The row code permits only $c_{02},c_{12},r_{23}$ on $R_2$ for $Q$.
A point of $U$ on $Q$ must use $r_{23}$, which $A$ excludes.
For $P_1$, the three required triples on the extra rows are
\[
 (r_{22},r_{33},r_{44}),\quad (r_{23},r_{34},r_{42}),\quad
 (r_{24},r_{32},r_{43}).
\]
Only the last fits the lists for $A$.  It forces the other
exterior point of $A$ to use $r_{22},r_{33},r_{42}$.
The points $r_{22}$ and $r_{42}$ are nonadjacent neighbours
of $r_{33}$.  No point outside $B$ can be adjacent to all three.

For $P_2$, the three required triples on the extra rows are
\[
 (r_{24},r_{33},r_{43}),\quad (r_{22},r_{34},r_{44}),\quad
 (r_{23},r_{32},r_{42}).
\]
Only the first fits the lists for $A$.  It forces the other
exterior point of $A$ to use $r_{22},r_{32},r_{42}$.
The line through $r_{22},r_{42}$ contains $c_{20}$, contrary to
contact $c_{22}$.

The same argument applies to the other two copies of $A$.
Thus $|U|\ge 6+9=15$, a contradiction.
\end{proof}

\subsection{A second proof for six and eight}

\begin{lemma}[computer-assisted]\label{m:local}
Let $t=6$ or $8$.
If a $\GQ(4,t)$ has no full grid, every skew pair has type 8.
\end{lemma}
\begin{proof}
By Lemma~\ref{r:ten} the types run from 0 to 9, and type 0 gives a full grid.
At six, types 1 to 3 have identity return on the triple $012$ of the representative.
Thus three columns have five common transversals.
Type 4 gives a third full row.
Lemma~\ref{m:K55} excludes both configurations at six.

Section~\ref{m:testframe} tests the opposite tables at a specified pair of columns for each type in turn.
It uses Lemmas~\ref{m:four}, \ref{m:single} and~\ref{m:two} and tests on the other 31 cases.
These tests exclude types 5 to 7 at both orders.
At eight they also exclude types 1 to 4 and 9.
We only need to exclude type 9 at six.

In code $333333$, take the points $x,y$ at labels $0,1$ in columns $0,1$, respectively.
They are nonadjacent.
On each of columns $2,3,4$ their projections have labels $0,2$, respectively.
Thus just two of their seven common neighbours lie on the columns.
These are the projections onto each other's columns.

Each line from $x$ to one of its last three projections meets no other column.
Indeed this table has no residual triangle.
Project $y$ to these three lines.
Neither end on the columns sees $y$.
Thus the three projections are distinct common neighbours off the columns.

Exchange $x,y$ to get three more.
Any overlap gives a point off the columns with four distinct residual contacts, contrary to Lemma~\ref{r:residual}.
This gives six common neighbours in five places.
\end{proof}

To finish this alternative argument at six, in the absence
of a grid Lemma~\ref{m:local} would force type 8 everywhere,
contrary to Theorem~\ref{m:onlyeight}. Now apply
Corollary~\ref{m:grid}. At eight Lemma~\ref{m:star} excludes
a grid, so Lemma~\ref{m:local} and Theorem~\ref{m:onlyeight}
identify $H(4,4)$.
\subsection{Partitions at the points of five columns}\label{q:fivecolumns}

Fix two skew rows and their five common transversals, the columns.
Let $B$ consist of the 25 points on the columns. We know the graph
on $B$ from the residual table. Write $N_B(u)=N_X(u)\cap B$.

Every point $x$ outside $B$ sees one point on each column. List
these five points in column order to obtain its \emph{column word}
$W_x$. We also use $W_x$ for the set of its entries. The word has
one point on each initial row and three residual points. Let $n(W)$
count points with word $W$. We call the list of these counts the
\emph{profile}. We need only this one set of columns.

\paragraph{The whole profile.}
For a triple $U$ on distinct columns with $e$ edges, \eqref{eq:frame} gives
\begin{equation}\label{q:triple}
 \sum_{W\supset U} n(W)=N(e)-\left|\bigcap_{u\in U}N_B(u)\right|.
\end{equation}
Both sides count its centres off the columns. In particular, a
triple of residual points has only two possible completions, according
to the order of the two row entries. Their multiplicities sum to the
known right side.

\paragraph{Lines meeting the columns in just one point.}
For $u\in B$ take all words containing $u$ and avoiding $N_B(u)$,
with their multiplicities. These count exactly the exterior
neighbours of $u$ on lines with trace $\{u\}$. Each such line has
four exterior points. By Proposition~\ref{r:traces} their four words
with $u$ deleted partition
\[
 B\setminus(\{u\}\cup N_B(u))
\]
into sets of size four. The set being partitioned has size sixteen,
since $u$ sees four points on its column and one on each other column.

\begin{lemma}[computer-assisted]\label{q:partitions}
Among types 5 to 9, only type 8 admits a nonnegative integral
profile satisfying \eqref{q:triple} and the partition condition at
every column point.
\end{lemma}
\begin{proof}
Appendix~\ref{q:tests} enumerates the profiles. For each column
point $u$ take the multiset above. Pick a word still present and
try every partition containing it, subtracting its four words and
continuing until the multiset is empty or a word cannot be covered.
The following counts include both orders of the initial rows.
\[
\begin{array}{crrrrr}
\toprule
\text{Type}&5&6&7&8&9\\
\text{Code}&123444&123454&123541&125521&333333\\ \midrule
\text{Profiles}&212&20&14&1&253412\\
\text{After the residual points}&0&0&4&1&0\\
\text{After the two rows}&0&0&0&1&0\\
\bottomrule
\end{array}
\]
The choices of partitions at distinct points are independent in
this test. Only their separate existence is required.
\end{proof}

This gives another proof of Theorem~\ref{q:classical}. In a
nonclassical example, Lemma~\ref{q:grid} and
Corollary~\ref{r:shapes} leave only types 5 to 9.
Lemma~\ref{q:partitions} forces type 8 at every skew pair,
contrary to Theorem~\ref{m:onlyeight}. For a different use of
the same profiles see Section~\ref{q:second}.
\section{Order \texorpdfstring{$(5,5)$}{(5,5)}}\label{sec:five}

We will prove that every $\GQ(5,5)$ has a full grid in at least one of the two dual geometries.
We first exclude a span of size three by hand.
For the next two tests we assume only the absence of both grids.
At the end a local property of words of length six forces their
number to be divisible by three.

\subsection{Spans and concurrency}

First we give a property of three-sheet covers. We call the six
fibres \emph{groups}, and the matched vertex in a different group
the \emph{mate} there.

\begin{lemma}\label{f:deletion}
Let $X$ be a three-sheet cover of $K_6$ in which each edge lies
in at most one triangle. Write $d(U)$ for the number of triangles
through $U$ and $e(U,V)$ for the number of common neighbours of
$U,V$. Some nonadjacent vertices in different groups satisfy
\[
                  d(U)+d(V)+e(U,V)\le3 .
\]
\end{lemma}
\begin{proof}
Suppose that every such sum is at least four. Delete any one group
and denote the new counts by $d',e'$. Restoring the group adds
at most one to each count, since the edge from a vertex to its
mate lies in at most one triangle. Thus
\[
 d'(U)+d'(V)+e'(U,V)\ge1,
\]
and equality forces $U,V$ to have the same mate in the deleted
group. Also, the vertices of a triangle have three different
mates in any other group. A repeated mate would give a second
triangle on one edge.

\smallskip
\noindent\emph{An identity return.}
If some triangle of groups has identity return, label its groups
$0,1,2$ so that all three matchings preserve the labels in $\fld_3$.
Transport from group zero to the remaining groups. The three copies
of each label project bijectively onto each further group. Hence
the maps there from $1,2$ are opposite shifts by $\pm1$.
Two further groups, say $3,4$, have the same choice of shifts.

Delete group $5$. From any $U$ in group $3$ all three two-step
paths to group $4$ end at the same vertex. It cannot be the mate
of $U$, since no two triangles share an edge. No triangle can use
two of $0,1,2$ and one of $3,4$ either. Thus for $V$ in group $4$
different from the endpoint and the mate all three counts vanish.

\smallskip
\noindent\emph{Delete one group.}
In the cover on any five groups each edge lies in at most one
triangle. Thus Lemma~\ref{r:ten} applies. Since we have already
excluded an identity return, only types 5 to 9 remain. In fact
one deletion must give type 5.

To see this, let $T$ count triangles in $X$. A triple of groups
gives one triangle if its return is odd, and none otherwise.
Thus $T$ is even, since each edge sign occurs four times in the
product over all triples. Also $T>0$. Otherwise, from a vertex to
any other group the four two-step paths would have to reach each
of its two nonmates at least four times.

In type 9 there are no triangles. Take vertices of labels $0,1$
in groups $0,1$ of code $333333$. They have no common neighbour in
the five groups. Again all three counts vanish.
Type 8 has ten triangles, accounting for every edge in the five
groups. No new triangle can run through the deleted group. Taking
it as root, every matching then has even sign, contradicting $T>0$.

If only types 6 and 7 occurred, let $h$ count deletions of type 7.
Each triangle occurs in three deletions, so
\[
                     3T=5(6-h)+6h=30+h .
\]
As $T$ is even we have $h=0$ or $6$. Now count vertices in two
triangles. Such a vertex uses all but one group in its two triangles,
so it is counted in just one deletion. In type 6 each vertex is in
one triangle. In type 7 five vertices are in two, as seen from
the triangle list of Lemma~\ref{r:ten}. Thus there are $5h$ such
vertices in $X$. For $h=6$ this exceeds 18. For $h=0$ we would
have $3T\le18$. This proves that type 5 occurs.

\smallskip
\noindent\emph{The missing group.}
Write $ia$ for vertex $a$ in group $i$ in the five groups of
code $123444$. Use $d',e'$ for the counts before restoring the sixth
group. The following pairs have $d'(U)+d'(V)+e'(U,V)=1$.
\[
 (00,22),\qquad(01,20),\qquad(30,41),\qquad(31,42).
\]
Indeed each pair has one vertex on a triangle, the other on none,
and no common neighbour. Thus the two vertices of each pair must
have the same mate in the sixth group.

Write $p_i(a)$ for the label of that mate, normalizing $p_0$ to
the identity. The first two pairs give $p_2=(1,2,0)$ in image-list
notation. The last two give $p_4=(p_3(2),p_3(0),p_3(1))$.
A triangle projects bijectively onto the sixth group. Applying
this to $00,10,20$ and to $11,30,42$ gives
\[
 p_1(0)=2,\qquad p_1(1)=p_3(2)=p_4(0)=a\in\{0,1\}.
\]
Now use just one more pair, according to $a$.
\[
\begin{array}{c|cc|c|c}
 a & U&V &\text{common neighbour in the five groups}
           &\text{neighbours of }V\text{ in the five groups}\\ \hline
 0&01&32&41&02,12,20,41\\
 1&22&40&31&00,12,21,31
\end{array}
\]
In either row $d'(U)=0$, $d'(V)=1$, and the mates of $U,V$ are
different. The last column contains no vertex with mate $a$, the
mate of $V$. So $V$ gains no triangle. This gives
$d(U)+d(V)+e(U,V)\le1+1+1$, the final contradiction.
\end{proof}

For a noncollinear point pair call its six common neighbours the \emph{centres}.
Its \emph{span} consists of all points adjacent to every centre.
The centres form an independent set by unique projection, and so does the span.
The span has size at most six because two centres already have only six common neighbours.
\begin{lemma}\label{f:span}
In a $\GQ(5,5)$ no noncollinear pair of points has a span of size three.
The dual assertion holds for skew lines.
\end{lemma}

\begin{proof}
Suppose that the span $P$ has three points.
Write $B$ for the six centres.
At each centre the three lines that miss $P$ form a \emph{group of lines}.
Join two such lines from different groups if they meet.

Projection gives a cover $X$ of $K_6$ with three sheets.
Indeed on one such line any other centre projects away from the first centre.
No point of $P$ sees this projection because each projects onto the line at the first centre.
Thus the line from the second centre to the projection misses $P$.
This construction is reversible.

A triangle consists of concurrent lines.
At most three lines from different groups concur.
Indeed four concurrent lines force a repeated projection into each absent group.
Two mates on the same line force concurrency with that line.
Thus the common point lies on a line through every centre and belongs to $P$.
This contradicts the choice of lines.

Thus each edge of $X$ lies in at most one triangle.

The number $d(U)$ in Lemma~\ref{f:deletion} also counts points on $U$ off its centre with exactly one neighbour in $B$.
In fact the five other centres project onto the five points with multiplicities zero, one or two.
The numbers of zeros and twos agree.
The zeros give the stated points, and each two gives one triangle.

For nonadjacent $U,V$ in different groups we will show that
\[
d(U)+d(V)+e(U,V)\ge4.
\]
Projection between these lines gives four pairs $x,y$ that avoid both centres.
Neither endpoint sees any member of $P$, by projection onto $U$ or $V$.
If $xy$ meets $B$, it contributes to $e(U,V)$.
Indeed it misses $P$ because $x$ sees no member of $P$.

Otherwise each point of $P$ projects onto $xy$ at an interior point of a line to $B$.
Indeed its six lines to $B$ exhaust its pencil.
Each such interior point sees just one member of each set by the triangle axiom.
Thus the three projections are distinct and differ from $x,y$.

At most three of the six projections from $B$ remain for $x,y$ and the last point.
Both endpoints see at least one centre, so at least one sees exactly one.
The four pairs have distinct endpoints and distinct lines, which proves the inequality. This contradicts Lemma~\ref{f:deletion}. Duality gives the line assertion.
\end{proof}

\begin{lemma}\label{f:pair}
In a $\GQ(5,5)$ without a full grid in either dual geometry, each noncollinear point pair has span of size two.
So does each skew line pair.
\end{lemma}
\begin{proof}
A skew line pair has six common transversals. If its span contains
four lines, Lemma~\ref{r:twopoints} gives a full grid or an induced
$K_{6,6}$, which is a full grid in the dual. A span of size three
is excluded by Lemma~\ref{f:span}. Hence its size is two.
Apply the same argument in the dual.
\end{proof}

\subsection{Four residual points per column}

\begin{lemma}\label{f:remote}
Fix two skew rows in a $\GQ(5,5)$ without a full grid in either dual geometry.
The graph $X$ on their residual points across columns covers $K_6$ on four sheets.
No triangle of columns has identity return.
Every line other than a column has at most four residual points.
For every pair of nonadjacent residual points in distinct columns, the remote lines satisfy \eqref{eq:f55-three} and \eqref{eq:f55-two} below.
\end{lemma}
\begin{proof}
Use Lemma~\ref{r:residual} for the cover.
An identity return gives six common transversals of three columns.
Then the span of two of these columns contains the third.
By Lemma~\ref{r:residual}, a noncolumn line with at least five residual points must meet all six columns.
This gives a third line in the span of the rows.
Both cases contradict Lemma~\ref{f:pair}.

Call a noncolumn line with exactly $m$ residual points an \emph{$m$-line}. For $m\geq 2$ its residual points form a maximal clique of $X$.
We call this clique a \emph{block}. All common neighbours of two adjacent
points lie on their line. Each edge lies in just one block. Thus
$X$ is diamond-free.

If $x$ lies in $b$ blocks, we write
$d(x)=5-b$ for the number of $1$-lines through $x$.

Let $x,y$ be nonadjacent
residual points in distinct columns. A noncolumn line through $x$ is \emph{remote} from $y$
if it misses the column of $y$ and avoids $N_X(y)$. There are
\[
 n(x,y)=4-|N_X(x)\cap N_X(y)|
\]
such lines. We exclude the column of $x$ and the line to the
projection of $x$ on the column of $y$. We also exclude one line
for each common neighbour in $X$. These lines are distinct by unique projection.

Projection from $y$ onto a remote line through $x$ gives a point $z$
off the columns. The projection of $x$ onto $yz$ is $z$.
Thus $yz$ misses the column of $x$ and avoids $N_X(x)$.
In particular $yz$ is remote from $x$. The converse projection recovers
the first line. Thus the two sets of remote lines have a bijection.

The point $z$ sees one point on each column. Its two row contacts lie
in distinct columns, so it sees just four residual points. The residual
sets of the two lines through $z$ use distinct columns.
Any edge between the sets forces both lines to coincide.
A $4$-line cannot be remote.
Its four residual points project to the four residual points of each column it misses.

Write $n_3(x,y)$ for the number of $3$-lines through $x$ remote from $y$.
Let $Y(x,y)$ be the bipartite graph on the two sets of remote $2$-lines.
We join two lines if their four residual points use distinct columns
and there are no edges of $X$ across the two blocks. Thus
\begin{align}
 n_3(x,y)&\leq d(y), \label{eq:f55-three}\\
 |E(Y(x,y))|&\geq n(x,y)-d(x)-d(y). \label{eq:f55-two}
\end{align}
Indeed, a $3$-line must pair with a $1$-line. At most $d(x)+d(y)$ pairs can
involve a $1$-line. The other pairs give disjoint edges of $Y(x,y)$.

For fixed $y$, the sum of
\eqref{eq:f55-three} over the $15$ choices of $x$ counts each remote
$3$-line three times. Thus at most $5d(y)$ distinct $3$-lines are remote from $y$.
\end{proof}

\begin{lemma}[computer-assisted]\label{f:109}
In a $\GQ(5,5)$ without a full grid in either dual geometry, take any two skew rows.
Up to changes of labels and order, at most $109$ residual tables remain.
\end{lemma}
\begin{proof}
Apply the enumeration in Section~\ref{f:enumerate}.
The conditions of Lemma~\ref{f:remote} give the tests.
\end{proof}

\subsection{Capacities of contact sets}\label{f:cap}

Fix two skew rows $P=\{R_0,R_1\}$ and let $C_0,\ldots,C_5$ be the columns.
We work in a $\GQ(5,5)$ without a full grid in either dual geometry.
Each of the $120$ points off the columns has four residual contacts.
Write $w$ for this \emph{contact set} and $D(w)$ for its pair of absent columns.
We count the sets with multiplicities.

Apply \eqref{eq:frame} to the union of the columns and then forget
the order of the two row contacts. This gives $195$ pair counts.
\begin{itemize}
\item Each of the $15$ pairs $D(w)$ occurs eight times.
For either order $i,j$ of a pair, $R_0\cap C_i$ and $R_1\cap C_j$ have six common neighbours.
Exactly two lie on the columns.
\item Each of the $180$ nonadjacent residual pairs $x,y$ in distinct columns occurs $n(x,y)$ times.
Indeed two common neighbours lie on their own columns.
The others on columns are the common neighbours in $X$.
\end{itemize}
Summing the first fifteen counts recovers the total $120$.

If $w$ contains two points of a block $L$, it contains $L$.
The point off the columns must lie on the line of $L$.
Each column that $L$ misses receives distinct projections of its points.
Call the other $4-|L|$ residual points in that column \emph{free} for $L$.

By Proposition~\ref{r:traces}, the $6-|L|$ exterior points on the
line of $L$ account for these free points exactly once.
Thus a block of size four gives its own contact set twice.
A block of size three gives three contact sets, each with a different free point.
Two blocks of size at least three cannot contribute the same exterior point.
Indeed their lines through that point give disjoint sets of at least three residual contacts each.

Subtract these contributions from the counts.
The \emph{capacity} $r(e)$ of count $e$ is its residue.

For a block $L$ of size two the four exterior points on its line partition the eight free points into pairs.
Each pair uses distinct columns and completes $L$ to a contact set.
A pair in a larger block forces that whole block into the contact set.
The larger block misses $L$ because the two points of the pair are free.
This gives at least five contacts.

Call a partition with no pair in such a larger block an \emph{option} at $L$.

We can list the options directly.
On the four absent columns the pairs give a loopless multigraph of degree two.
\begin{itemize}
\item Each of three four-cycles gives $2^4$ choices for the free points at the vertices.
\item Each of three pairs of double edges gives $2^2$ choices, one bijection per double edge.
\end{itemize}
Thus there are $60$ partitions before the test on larger blocks.
The four pairs $D(w)$ of the option give the same multiset of edges because they are the complementary pairs.

A contact set with two blocks of size two comes from the unique intersection of their lines.
Call it \emph{shared}.
The actual options at those blocks must agree on that set.
For every count $e$ charge each set that contributes to $e$ twice.
For a shared set put one charge at each block.
For a set with just one block put both charges there.

Write $u(e,o)$ for the sum of charges to $e$ in option $o$.
The actual options use at most $2r(e)$ in count $e$ because we ignore sets without blocks.
Thus each option must fit even with the minimum charges at all other blocks.
This gives the first test in Section~\ref{f:reverse}.

\begin{lemma}[computer-assisted]\label{f:35}
In a $\GQ(5,5)$ without a full grid in either dual geometry, take any two skew rows.
At most $35$ of the $109$ tables up to labels and order pass the capacity test.
\end{lemma}
\begin{proof}
Use Lemma~\ref{f:109} and the first test in Section~\ref{f:reverse}.
\end{proof}

\subsection{Exchange of two pairs}\label{f:exchange}

Fix two skew rows $P$ in a $\GQ(5,5)$ without a full grid in either dual geometry.
Keep the notation of Section~\ref{f:cap}.
Let $t(i,j)$ project residual labels from $C_i$ to $C_j$.

For $Q=\{C_i,C_j\}$ with $i<j$, index the four extra rows by their labels $b$ on $C_i$.
Use the indices $k\notin\{i,j\}$ for the four extra columns.
For each extra column form the permutation
\[
 f_k=t(j,i)t(k,j)t(i,k).
\]
This is the return around $C_i,C_k,C_j$ on the four extra
row indices. Call its unoriented cycles its \emph{decoration}.
All four column decorations are thus known from $P$ and $Q$.

Each extra row comes with a list of possible decorations.
If it meets an extra column, its loops already determine its
decoration since at most three indices remain. Otherwise the
row has a block of size two. For each option at the block,
take the four edges $D(w)$ with multiplicities. By
Proposition~\ref{r:return}, the actual option gives exactly
the cycles of the return around the three rows. These cycles
will be known from the table of $Q$ after exchange.

\begin{lemma}[computer-assisted]\label{f:5}
Suppose that neither a $\GQ(5,5)$ nor its dual has a full grid.
Each skew pair admits an order and labels with one of these codes
\[
 \mathtt{bbbgqxgxqg},\quad \mathtt{bbbgrwgwrg},\quad
 \mathtt{bcfjnwovgd},\quad \mathtt{bcfjsnovgn},\quad
 \mathtt{hhhhhhhhhh}.
\]
\end{lemma}
\begin{proof}
Use the least codes of Section~\ref{f:enumerate}.
Start with Lemma~\ref{f:35}.
For each $Q$, the exchange must identify all four column decorations with row decorations in the opposite description.
The same identification must work in reverse.
The second test in Section~\ref{f:reverse} leaves the five codes.
\end{proof}

\subsection{The five tables on six columns}

\begin{lemma}\label{f:types}
Let $P$ be two skew lines in a $\GQ(5,5)$ without a full grid in either dual geometry.
Suppose that every skew pair admits a choice of labels and order with one of the five codes below.
Then the last code cannot occur.
The other codes have the types in the table.
The type agrees for $P$ and every pair of columns.
\[
\begin{array}{c|c|l}
 &\text{code}&\text{frequencies of the totals}\\ \hline
 A_1&\texttt{bbbgqxgxqg}&4^{12},8^3\\
 A_2&\texttt{bbbgrwgwrg}&4^{12},8^3\\
 B_1&\texttt{bcfjnwovgd}&1^4,4^1,6^6,7^4\\
 B_2&\texttt{bcfjsnovgn}&0^5,6^{10}\\
 U&\texttt{hhhhhhhhhh}&0^{15}
\end{array}
\]
The type is the letter.
Each total counts intersections of extra rows with extra columns for a choice of column pair.
In type A the $4$-lines omit $01,23,45$ twice each.
In type B they omit the five pairs through 4 once each.
Every $3$-line in type B meets column 4.
\end{lemma}

\begin{proof}
We check these five tables by hand.
Transport four labels from column zero.
The order of the ten column pairs is
\[
12,13,23,14,24,34,15,25,35,45 .
\]
The maps $t(i,j)$ go from $i$ to $j$. Here are the image lists.
\[
\begin{array}{c|rrrrrrrr}
 &b&c&d&f&g&h&j&n\\
 &0132&0213&0231&0321&1023&1032&1230&2031\\
 &o&q&r&s&v&w&x\\
 &2103&2301&2310&3012&3120&3201&3210
\end{array}
\]
For $i<j<k$ compare the lists of $t(i,k)$ and $t(j,k)t(i,j)$.
An agreement at $u$ gives the triangle with labels $u,t(i,j)(u),t(i,k)(u)$.
Write $I/w$ for the labels $w$ on the columns $I$ in order.
Every four-letter entry below contributes its four restrictions to triples.
These are all the triangles.
\[
\begin{array}{c|l}
 A_1,A_2 &0123/0000,\ 0123/1111,\ 0145/2222,\ 0145/3333\\
 A_1\ \text{also}&2345/2301,\ 2345/3210\\
 A_2\ \text{also}&2345/2310,\ 2345/3201\\ \hline
 B_1,B_2 &0123/0000,\ 0125/1111,\ 0135/3333,\ 0235/2222,\ 1235/2310\\
 B_1\ \text{also}&045/000,\ 145/012,\ 245/023,\ 345/031\\
 U &\varnothing
\end{array}
\]
For clarity, the ten triples through zero use just the fixed letters of the ten maps.
For the other ten triples the next rows give the agreement sets at the first column.
A dash denotes the empty set.
\[
\begin{array}{c|cccccccccc}
&123&124&125&134&135&145&234&235&245&345\\ \hline
 A_1,A_2&01&-&-&-&-&23&23&23&23&23\\
 B_1&02&-&12&-&23&0&-&23&0&0\\
 B_2&02&-&12&-&23&-&-&23&-&-\\
 U&-&-&-&-&-&-&-&-&-&-
\end{array}
\]
For example, at $123$ in $B_1$ we compare $0213$ with the list $0312$.
Two triangles on one edge lie on one line.
The four-letter entries give exactly the lines with four residual points.
No two such entries share an edge. No other triangle shares an edge with them.

Fix a column pair $Q=ij$.
The matrix $D(P,Q)$ has rows indexed by the four labels at $i$ and columns indexed by the other four columns.
Each triangle on $ij$ puts a one in the position of its label and its third column.
This follows by projection from the line through the matched pair.
Thus a four-letter entry through $ij$ contributes two ones in one row.

In type A each of $01,23,45$ belongs to four entries.
Each other pair belongs to two entries on the same four columns.
Thus total four gives row and column sums $0,0,2,2$ up to order.

In type B each pair off 4 belongs to three four-letter entries, and each pair through 4 belongs to none.
Only $B_1$ adds triangles.
They add four at $45$ and one at each of $i4,i5$ for $0\le i\le3$.
At $45$ the four labels in column 4 are distinct.
Thus both margins at total four are $1,1,1,1$.
These counts give the stated frequencies.

In type U, swap 0 and 1 on column zero.
Every map between columns exchanges those two labels.
The edges inside columns complete an induced $K_{6,6}$, contrary to the dual grid hypothesis.
By Lemma~\ref{r:frame}, reversal transposes $D(P,Q)$ up to permutations.
Only total four occurs in both A and B, and its margins distinguish the types.
\end{proof}

\subsection{Triples and sets of six}

At a line $\ell$, two words agree in $m\ge2$ places exactly when
the second line is an $m$-line for the first together with $\ell$.
This follows from Lemmas~\ref{c:agreements} and~\ref{r:residual}.
The last step needs only the patterns of the $4$-lines and one
property of the $3$-lines.

\begin{lemma}\label{f:sixes}
Let $\mathcal W$ be a finite set of words of length six.
Call words at distance two neighbours. Suppose each word $x$ has
one of the following two descriptions.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item The pairs of positions changed by its neighbours form a
partition of the six positions into three pairs, each used twice.
\item There is a position $i$ such that its neighbours change
$\{i,j\}$ once each for $j\ne i$. Every word at distance three
from $x$ agrees with it at $i$.
\end{enumerate}
Suppose distinct words have distance at least two.
Then the words of type A partition into triples and those of
type B into six-element cliques of neighbours. In particular
$3\mid|\mathcal W|$.
\end{lemma}
\begin{proof}
On fixing four positions and their entries, a nonempty class
has size one, two or three. In a class of size three every word
is A, and in a class of size two every word is B. This follows
by counting neighbours changing the remaining pair.

Fix one position. Every A word belongs to precisely one triple
whose changed pair includes this position. These triples partition A.

For a B word $x$ let $y_j$ be its neighbour changing $i,j$.
Each $y_j$ is B and its distinguished position belongs to $\{i,j\}$,
by the edge back to $x$. For distinct $j,k$, the words $y_j,y_k$
differ at $j,k$ and possibly at $i$. If they also differed at $i$,
they would differ at the distinguished position of $y_j$, contrary
to the rule for distance three. Thus the six words form a clique.
They have no further neighbours since each already has five.
\end{proof}

\begin{theorem}[computer-assisted]\label{f:class}
Every $\GQ(5,5)$ is isomorphic to $W(5)$ or $Q(4,5)$.
These two geometries are dual and distinct.
\end{theorem}
\begin{proof}
Suppose that neither dual geometry has a full grid.
At any one line the $125$ words are distinct by Lemma~\ref{f:pair}
and have minimum distance at least two by Lemma~\ref{f:remote}.
Lemmas~\ref{f:5} and~\ref{f:types} give precisely the two descriptions
in Lemma~\ref{f:sixes}. But $3\nmid125$. The classification now follows
from Propositions~\ref{f:grid} and~\ref{g:models}.
\end{proof}

\subsection{A second obstruction from the array}

The intersection totals in Lemma~\ref{f:types} yield a different
ending. It does not require the locations of the $3$-lines in type B.

\begin{lemma}\label{f:cut}
Take a $\GQ(5,5)$ without a full grid in either dual geometry.
Suppose that every skew pair has one of the five codes in Lemma~\ref{f:types}.
Fix a line $\ell$ and give each word at $\ell$ the type of its skew pair.
Then words of different types agree exactly once.
\end{lemma}
\begin{proof}
The $125$ words are distinct by Lemmas~\ref{c:array} and~\ref{f:pair}.
Suppose that two words agree in at least two coordinates.
By Lemma~\ref{c:agreements} their lines are skew.
Each has a residual contact on every common column for the other pair.
Any two of those columns give a pair opposite to both pairs.
Thus the words have the same type by Lemma~\ref{f:types}.

Apply Lemma~\ref{arr:projection} with $k=6$, $q=\lambda=5$
to the partition into types A and B, when both occur.
\end{proof}

In fact the type A side of this cut must be empty.
Let $\cA$ denote the type A words and use $M=NN^\top-J$ from
Lemma~\ref{arr:projection}.
Write $x(i)$ for the symbol of word $x$ at coordinate $i$.

Each word $x$ of type A shares exactly three restrictions to four coordinates with other words.
Each such restriction gives a triple of type A words.
Indeed the $4$-lines for the pair of $x$ omit three disjoint pairs of columns twice each.
These lines give all words with four agreements, by Lemma~\ref{c:agreements}.
Five or six agreements are impossible by Lemmas~\ref{f:remote} and~\ref{f:pair}.

Fix $i$ and a letter $b$.
Count incidences of words in $\cA$ with $x(i)=b$ and triples whose restriction includes this coordinate and symbol.
Each such word belongs to two such triples, and each triple contributes three incidences.
Thus $3$ divides $|\{x\in\cA:x(i)=b\}|$.
Sum over $b$ to get $3\mid|\cA|$.

If $x\in\cA$, the row sum of $M$ and the zero entries across the cut give
\[
 25=\sum_{i=0}^5|\{y\in\cA:y(i)=x(i)\}|-|\cA|.
\]
The right side is divisible by three.
Thus $\cA$ is empty.

Were all $125$ words of type B, joining on four agreements would
give a regular graph of degree five on an odd number of vertices.
Thus the cut gives the contradiction independently of
Lemma~\ref{f:sixes}.
\subsection{Conclusion of the classification}
\begin{proof}[Proof of Theorem~\ref{main:class}]
The divisibility calculation in Section~\ref{sec:small} and
Theorem~\ref{thm:gap} leave precisely $t=2,4,6,8,16$ for $s=4$.
At two use duality and \cite[5.3.2(ii)]{PT}, and at four Payne's
theorem~\cite[6.3.1]{PT}. Theorems~\ref{m:final}
and~\ref{q:classical} give the other three cases with $s=4$. Theorem~\ref{f:class}
gives the two isomorphism types at order five. They are dual, and
their different line monodromy groups in Proposition~\ref{g:models}
also distinguish them.
\end{proof}

In particular every quadrangle of order $(4,8)$ has monodromy $S_4$
at every line. The computation enters this statement through
uniqueness. The calculation for the Hermitian model in
Proposition~\ref{g:hermitian} works directly for all prime powers.
\Needspace{.38\textheight}
\fi
\section{Questions}\label{sec:questions}

\paragraph{Equality in the gap.}
Does a quadrangle of order $(s,s^2-2s)$ exist for any $s\ge5$?
Already at $(5,15)$, Corollary~\ref{g:five} leaves just $A_5$ and
$S_5$ on the sheets of each line. Theorem~\ref{alg:failures} forces at least
$2567$ unordered pairs to fail \eqref{eq:matching}. Can any line pass the test at every one of its
pairs?

\paragraph{Below equality.}
The next arithmetic possibility in Theorem~\ref{thm:levels} has
$k(k+1)=2s^2$. Its first feasible pair is $(6,22)$.
Is there a geometric obstruction common to all the pairs on this
Pell equation? By Proposition~\ref{g:growth}, along any sequence of
examples with $s\to\infty$ the minimum constituent dimension in
the deleted module would tend to infinity uniformly over all lines.

\ifcomplete
\paragraph{Direct characterizations.}
Can one recognize $\mathrm{AS}(5)$ by hand from a frame with
fewer than three extra intersections, as in Theorem~\ref{m:frames}?
This would give a proof by hand at $(4,16)$ as well. At eight
one would still need to rule out the common lines in
Lemma~\ref{m:cross}.
At order five, can one force a full grid in one of the two dual
geometries without the enumeration of contact sets?

\fi
\fi
\ifproofextract\Needspace{.45\textheight}\fi
\section*{Methods and computational material}
\markboth{Methods and computational material}{}
\addcontentsline{toc}{section}{Methods and computational material}
\ifproofextract
This extract contains Theorems~\ref{thm:gap} and~\ref{thm:family}
and their proofs. Neither requires enumeration.
The accompanying programs illustrate the two exceptional cases
on $(2,2)$ and $(3,5)$, including the ovoid bases and the
six-coordinate array.
\else
The arguments through Section~\ref{sec:models} are by hand.
The accompanying programs check the two ovoid bases at $(2,2)$
and $(3,5)$ and test the parameter formulas for $2\le s\le160$.
In $H(4,4)$ they check the reflections at all $165$ points,
recover the $176$ subquadrangles arising as nondegenerate
hyperplane sections, compute $S_4$ on all $297$ lines and verify
$MM^\top M=16M+12J_{32}$ for all $2,970$ pairs of parts.
They also test the grid and dihedral constructions in small fields.
\ifcomplete

Theorem~\ref{main:class} uses the enumerations in
Appendix~\ref{sec:tests}. The accompanying programs include
reference outputs and integer certificates at $(4,8)$.
The two alternative tests at $(4,16)$ share their profile enumeration.
\fi
\fi

\ifcomplete\else
See \codelink\ for the programs and the Lean proofs.
\fi

\paragraph{Formal verification.}
The Lean~4 files are in the folder \texttt{lean} \ifcomplete at \codelink\else there\fi.
The proofs \texttt{GQGap.gap}, \texttt{GQGap.no\_exceptional} and
\texttt{GQGap.swartz\_ovoids} in \texttt{Gap.lean} establish
Theorems~\ref{thm:gap} and~\ref{thm:family} and
Proposition~\ref{prop:swartz}, respectively,
from incidence. The first applies Lemma~\ref{alg:ovoid} twice over
the rationals, on the space of constant line sums and on the local
algebra. The project uses a port of Swartz's formalization~\cite{Swartz}.
It includes both proofs of Theorem~\ref{thm:family}, the ovoid
decomposition and both directions of Proposition~\ref{ov:hex} at $(3,5)$.
\ifproofextract\else
Lean also checks the arithmetic of Section~\ref{sec:parameters},
the numerical bounds on blocks in Section~\ref{sec:groups},
the Jordan trace calculation and the comparison of the two
orders of multiplication. The formal proof of the count $2567$ in
Theorem~\ref{alg:failures} assumes the dimension bound and local
constraints on failures proved here by hand.
\ifcomplete

In Part~II Lean checks the contact and projection rules of
Proposition~\ref{r:traces} and Corollary~\ref{m:partition},
insertion in Lemma~\ref{r:extension}, two-colour propagation in
Lemma~\ref{r:completion}, preservation of actual choices by the
capacity and exchange tests, and the partition in Lemma~\ref{f:sixes}.
It verifies all 18 separating vectors at $(4,8)$ on the exported
equations. The generation of the equations and completeness of
the enumerations rely on Appendix~\ref{sec:tests}.
\fi
\fi

\paragraph{Use of artificial intelligence.}
OpenAI Codex assisted with mathematical discovery, proof development,
writing, editing and verification. Its mathematical contributions include the
projection and trace arguments, the ovoid formulation and the
\ifproofextract
analysis of the surviving order $(3,5)$.
\else
arguments on the Pell families, reflections, full subquadrangles
and monodromy.
\fi
It also helped check references and write and run the programs and Lean proofs.
\ifcomplete
The finite reductions build on earlier AI-assisted implementations
and reviews. Claude (Anthropic) also helped review the manuscript,
trace earlier results and check the frame and crossing calculations
independently. Codex helped develop the partition and neighbourhood
tests at $(4,16)$ and the arguments on spans and word patterns at
order five.
\fi

\paragraph{Acknowledgements.}
This paper is part of a larger project on strongly regular graphs whose
existence is open. The computations of that project ran in 2026 on
Snellius, the Dutch national supercomputer. The results in this paper do
not depend on them.
\ifcomplete
\Needspace{.3\textheight}
\appendix
\section{Verification of the finite lemmas}\label{sec:tests}
We give the tests in three groups.
All file names in this section refer to the folder \texttt{programs}
at \codelink.
The programs implement the same reductions that we use in the proofs.
We knew the target counts when we wrote the programs.
Agreement of counts does not check the necessity of the geometric conditions.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Order & Finite assertions & Programs in each directory\\
\midrule
$(4,t)$ & \ref{m:frames}, \ref{m:cross} & \texttt{m468/completion.py}, \texttt{m468/cross.py}\\
$(4,6),(4,8)$ & \ref{m:star}, \ref{m:local} & \texttt{m468/stars.cpp}, \texttt{m468/schedule.py}\\
$(4,16)$ & \ref{q:partitions} & \texttt{q416/check.py}, \texttt{q416/partitions.py}\\
& \ref{q:exclude} (second test) & \texttt{q416/check.py}, \texttt{q416/bounds.cpp}\\
$(5,5)$ & \ref{f:stars} & \texttt{f55/grid.cpp}\\
 & \ref{f:109} & \texttt{f55/tables.cpp}, \texttt{f55/columns.cpp}\\
 & \ref{f:35}, \ref{f:5} & \texttt{f55/reversal.py}\\
\bottomrule
\end{tabular}
\end{center}

We count a labelled choice before a symmetry test and an orbit after that test.
All orders of lists start at zero unless we specify another convention.
A choice of labels carries all later tests with it.
In particular a choice of a representative of a skew pair does not imply transitivity on such pairs.
We include some tests on cases with hand proofs to give the counts for the complete domains.
The finite exclusions use only exact arithmetic.
\subsection{Line completion with five points per line}\label{m:completiontest}

The test for Theorem~\ref{m:frames} uses \texttt{tables.py},
\texttt{frames.py} and \texttt{completion.py} in \texttt{m468}.

\paragraph{Tables and changes of labels.}
Use the six digits and transport of Lemma~\ref{r:ten}.
Test T forms all $6^6=46656$ tables.
For each edge add all its common neighbours in the residual graph.
Reject if this gives four vertices or fails to give a clique.
The $5!3!$ changes of columns and initial labels give 152 orbits before this test.
The test leaves 506 tables in the ten orbits of Lemma~\ref{r:ten}.

Test R takes all $506^2=256036$ ordered pairs.
It keeps the 14999 pairs with transpose patterns of extra intersections.
Keep the lexicographically least pair under the $2^3(3!)^2=288$ changes below.
These give 98 orbits.

\begin{itemize}
\item Exchange the two initial rows or the two initial columns independently.
\item Permute the extra rows and columns independently.
Each such permutation acts on the order in one table and on the residual labels in the other.
\item Normalize both tables by transport and optionally interchange them.
\end{itemize}

These changes rename the lines in the same frame.
In particular, an exchange of initial lines preserves the residual labels for the opposite table by identity transport.
Thus each orbit needs only one test.

\paragraph{Choice of traces.}
Of these orbits, 11 have three extra intersections and one has
nine. Remove them and set aside $334303$ opposite $334430$.
Construct the induced graph of each remaining frame by
Lemma~\ref{r:frame}. Number $c_{ji}$ by $5j+i$, and the points
$r_{ij}$ outside the columns from 25 in lexicographic order
of $(i,j)$, as in Section~\ref{m:testframe}. Encode a subset
$D$ by the mask $\sum_{x\in D}2^x$.

The file \texttt{traces.txt} gives one list per frame, in order
of the code pairs. An entry is the mask of an incomplete trace
$D$ to use at the current graph. A list records only these
choices. To verify a list, read its first entry and check that
it is a maximal clique of size $2,3$ or $4$. Enumerate all
colourings below. For each in turn, add its new points and
call the same procedure on the resulting graph, continuing
to read entries from the list. With no colouring, return at
once. Each call consumes an entry. Require the list to last
through all branches and to be exhausted exactly at the end.

\paragraph{Colourings.}
Recover the maximal cliques by taking each edge together with
its common neighbours. Use $h=5-|D|$ colours. The full lines
disjoint from $D$ cover $U_D$ since each point lies on a known
full line. There is at least one such line among the five
original columns. Each contributes $h$ free points. On the first
such set fix a bijection to the colours. On every subsequent
set try all bijections preserving the colours already assigned.
To fix the order, take the set with most points already coloured,
breaking ties by largest mask. For each final colouring require
every component in each class to be isolated or an entire old
maximal clique of size at most four. By Lemma~\ref{r:completion}
this includes every actual extension.

Order the classes by least point and the colourings lexicographically
by the resulting tuple of class masks. Number the new vertices
consecutively in this class order. Make them a clique, joining
each to $D$ and to its class. The following counts include
the initial graphs and the leaves with no colouring. Depth counts
the lines added on a path.
\[
\begin{array}{c|rrr|rrr|rr}
 r &\text{Frames}&\text{Graphs}&\text{Leaves}& |D|=2 &3&4&
 \text{Max.\ depth}&\text{Max.\ points}\\ \hline
 0 &57&5276&2669&965&4261&50&9&58\\
 1 &21&104&27&16&86&2&7&45\\
 2 & 7& 98&33&25&67&6&7&46
\end{array}
\]
The largest numbers of children are $12,2,3$ respectively.

The program \texttt{complete.cpp} recovers the choices without
the file. Take a trace with the fewest colourings, preferring
larger traces and then smaller masks. For each trace, generate
all possible single colour classes as transversals of the free
sets on the full lines. Keep a class only if it passes
\eqref{eq:complete-block} for one neighbour of each nonisolated
vertex and its cliques have size at most four. Cover $U_D$
by disjoint classes, always taking a class through the least
uncovered point. The last class is determined by complement.
This gives the same unordered colourings as the successive
bijections in \texttt{completion.py}. When comparing traces
one may stop as soon as the best count so far is reached.

\paragraph{Recognition of the remaining frame.}
Use the adjacency formula of Proposition~\ref{m:AS}. List the
175 lines as the distinct cliques on edges. Construct the two
rows and five columns of Theorem~\ref{m:frames} and the remaining
three rows by projection. Transport from the first column and
the first row gives the order of the labels. Compare all
adjacencies on the 34 points with the prescribed pair of tables.

Starting with these points, take the largest incomplete trace of
size at least three that satisfies the rule in the proof of
Theorem~\ref{m:frames}. Break ties by the lexicographically least
list of five points of the model line, each point a triple
with entries $0,\ldots,4$. For a trace of size three, start at
the least free point and repeatedly include all free points
sharing a trace of size at least three with a point already
reached. Require that this reaches the whole free set. After
75 steps all points are known.
\paragraph{Two intersecting lines.}
For Lemma~\ref{m:cross} work first inside a quadrangle of
order $(4,2)$. As in the converse of Theorem~\ref{m:onlyeight}
every skew pair there has type 8. Choose a frame with $A,B$
as its first row and first column. To do this, take for the
second row another line meeting $B$ off $A$, and then any
second common transversal of the two rows. In type 8 there
is exactly one normalized table per permutation matrix of
extra intersections, by Lemma~\ref{r:opposite}. Labelling
the extra lines gives $125521$ in both directions, since
its matrix is symmetric.

Starting at these 31 points, take the first incomplete trace
with exactly one colouring, in decreasing order of size and
then increasing order of mask. The program \texttt{cross.py}
uses three traces of size three and eight of size four.
The final graph has 45 vertices of degree 12 and 27 full
lines. Each step is forced, so this suffices for every possible
$Y$ with the specified lines.

To list ovoids, choose the least uncovered line by mask and
select one of its points whenever all three lines on that
point remain uncovered. Remove these three lines and continue
to exhaustion. Each ovoid occurs once by its unique choice at
each stage. For row $i$ form all four-tuples by taking in
position $j$ an ovoid containing $a_i,b_j$ and disjoint from
the preceding choices outside $a_i$. Append a row whenever
each entry in column $j$ meets every earlier entry of that
column just at $b_j$. For a check, run this procedure for
all 135 pairs of intersecting lines of $Y$, ordering the four
points on each by number. Each gives the counts of
Lemma~\ref{m:cross}.

In each of the two arrays, the graph on the 61 points is
specified by the two subquadrangles and the ovoids. If $y$
is the contact on the third line through $p$, then
$\{x_{11},y\}$ is a whole trace. Apply the colouring test
above with $h=3$. The list is empty in both cases.
\subsection{Stars at orders \texorpdfstring{$(4,6)$ and $(4,8)$}{(4,6) and (4,8)}}\label{m:teststar}

Test S proves the finite assertion in Lemma~\ref{m:star}.
We give the full check of \texttt{m468/stars.cpp}, which includes constant stars.
The proof needs only the nonconstant stars.

\paragraph{The cases.}
Put $p=(0,0)$ and label the other rows and columns by $1,2,3,4$.
Encode an interior permutation by its image list minus one in every position.
Use lexicographic order throughout, with ranks from zero.

\begin{enumerate}
\item List all 24 permutations and all sets of four with pairwise disjoint graphs.
Sort each set by permutation rank.
This gives 24 partitions of the interior.
\item Start with the empty list.
Append each partition to each representative of the previous length and sort the new list.
\item Take all independent permutations of the four other rows and columns.
Allow transposition after each of these maps.
Sort each image and keep only the least list of the $1152$ images.
Discard duplicates and continue to length seven.
\end{enumerate}

The star lines have no prescribed order, so the sort loses no case.
The other maps rename the coordinates at $p$ and preserve the conditions on contacts.
Every longer list has a sublist of the previous length.
A map to its representative carries the deleted partition to some partition in our list.
Thus each orbit occurs by induction.

For length $d$ we count $\binom{23+d}d$ sorted lists before the coordinate changes.
For a check, sum $1152$ divided by the stabilizer order over the orbits.
We give the orbit counts after each extension.
\[
\begin{array}{c|rrrrrrr}
d&1&2&3&4&5&6&7\\ \hline
\text{lists}&24&300&2600&17550&98280&475020&2035800\\
\text{orbits}&2&9&33&126&444&1558&5143
\end{array}
\]

\paragraph{Descriptions.}
At length $d=5,7$ set $t=d+1$.
For each representative give the star lines indices $i=0,\ldots,d-1$ in list order.
Number their points off the grid by the positions $j=0,1,2,3$ of the permutations in each partition.
Write $y(i,j)$ for a star point and $D(i,j)$ for its four interior contacts.

There are $20d-4d=16d$ distant points.
A \emph{description} gives five grid contacts and one projection per star line.
Generate all descriptions in this order.

\begin{enumerate}
\item Take each permutation of the five columns on the five rows that avoids $(0,0)$.
This gives $120-24=96$ contact sets $T$.
\item For successive $i$ try $j$ in order.
Take $y(i,j)$ if $T\cap D(i,j)$ is empty or a single interior contact without a previous assignment.
Assign this contact to $i$ in the latter case.
\item Keep a description exactly when all three interior contacts have assignments.
Stop a branch if too few star lines remain or some unassigned contact has no possible later assignment.
\end{enumerate}

Section~\ref{m:stars} proves that this list includes the description of each distant point.
For each selected $y=y(i,j)$ impose a requirement $(i,j,r)$ on the description.
Set $r=0$ if there is no assignment.
Otherwise $r$ is the row of the unique contact $g$ in $T\cap D(i,j)$.
Thus there are $20d$ requirements in total, each with its own list of candidate descriptions.

\paragraph{The sets to partition.}
Delete the forced entries of each candidate at the requirement in question.
The entries left form its \emph{part}.
At a fixed requirement this part determines the description.
Use the two cases below.

\begin{itemize}
\item For $r>0$ the forced entries are $y,g$.
The line $yg$ needs three distant points because $p$ projects onto $y$.
The available cells are the 12 cells off the row and column of $g$ outside $D(i,j)\cup\{p\}$.
On each other star line allow the three star points that do not see $g$.
\item For $r=0$ remove only $y$.
Each of the $d-3$ lines through $y$ disjoint from the grid needs four distant points.
Allow the 20 cells outside $D(i,j)\cup\{p\}$.
Allow all four star points on each other star line.
\end{itemize}

Indeed no further common entry can occur for two distant points on such a line.
That entry lies on their line by the triangle property.
Only $y$ on this line sees $p$.
There is no further grid cell on it.

In the first case the projections on other star lines cannot see $g$ by unique assignment.
Thus the parts partition the available entries because
\[
 3(d+3)=12+3(d-1),\qquad 4(d+4)=20+4(d-1).
\]
For $r=0$ we require support in just one partition per candidate.
This weaker condition suffices for exclusion.

\paragraph{Order of deletion.}
A candidate has \emph{support} at a requirement if some partition there uses it.
All requirements start active.
Use the current candidate lists.

\begin{enumerate}
\item Reject the star if any active list has fewer candidates than the number of parts it needs.
Accept if no active requirement remains.
\item For $r>0$ use the list size for the score.
For $r=0$ use four times the list size.
Choose the active requirement of least score, then least $(i,j,r)$.
\item Test each candidate there for support before any deletion at this requirement.
Delete the candidates without support from all their lists.
Activate every requirement whose list lost a candidate.
\item Retire the chosen requirement, even if its list lost candidates.
Reject if this list now has too few candidates.
Otherwise repeat from step 1.
\end{enumerate}

To test support, fix the candidate part and remove its entries from the available set.
Use a fixed order of entries by frequency in the current list, least first.
For ties use cells in row order then star points in index order.
At the first uncovered entry try each part through it that lies within the uncovered set.
Remove that part and repeat recursively.
With one part left, look up the uncovered set itself among the candidate parts.

This visits a witness if one exists because each partition covers the chosen entry.
Stop at the first witness and mark all its parts with support.
Skip candidates that already have this mark at the same step.
The deletion cannot destroy a witness at the chosen requirement.
Thus we need only test it again after a loss elsewhere.

Inductively all actual descriptions retain support from actual lines.
The procedure stops because a new activation requires a deletion.
The counts of initial descriptions sum over all orbit representatives.
\[
\begin{array}{c|r|r|r|r}
t&\text{orbits}&\text{nonconstant}&\text{descriptions}&\text{orbits left}\\ \hline
6&444&442&1042109&1\\
8&5143&5141&134203049&0
\end{array}
\]
Indeed the two orbits at length one give exactly two constant orbits at each length.
At six the full test leaves $(1,1,1,1,1)$.
Partition 1 consists of $0123,1032,2310,3201$.
Thus all nonconstant stars fail at both orders.

\subsection{Frames at orders \texorpdfstring{$(4,6)$ and $(4,8)$}{(4,6) and (4,8)}}\label{m:testframe}

We give the tests for Lemma~\ref{m:local} in \texttt{m468/schedule.py}.
We include the cases with separate hand proofs to give the counts for the full test.

The tables and label changes are T and R of
Section~\ref{m:completiontest}.

\paragraph{Order of exclusion.}
Start with types 5 to 9 at six and 1 to 9 at eight.
The grid argument in the proof of Lemma~\ref{m:local} permits this choice.
The table below gives the order of tests.
For each row use the representative of type $k$ from Lemma~\ref{r:ten}.

\begin{enumerate}
\item Move the specified pair of columns to the front in the indicated order.
Keep the other columns in numerical order.
Normalize from the new first column with its original labels.
\item Try every opposite table of every type still on the list, subject to test R.
Take the least representative of each frame orbit.
\item Apply test P and then F0 or F1 below.
After all frames fail, delete type $k$ before the next row.
\end{enumerate}

A skew pair of type $k$ always admits the specified labels.
Its frame on the two specified columns occurs up to these changes.
Thus the deletion uses no assumption on automorphisms.
For the last row at eight, type 4 gives a full row of extra intersections.
The opposite table needs an identity triangle.
Neither type 4 nor type 8 has one.

The column $N$ counts opposite tables before the orbit test.
The column $W$ counts the initial contact sets over the selected orbits.
The last three columns count exclusions.
\[
\begin{array}{c|cc|rrr|rrr}
t & k & \text{pair} & N & \text{orbits} & W & \mathrm{P} & \mathrm{F0} & \mathrm{F1}\\ \hline
6&5&03&16&4&3191&4&0&0\\
6&6&03&8&2&1392&2&0&0\\
6&7&04&4&2&1264&2&0&0\\ \hline
8&5&03&20&5&4145&2&3&0\\
8&6&03&12&3&2220&2&1&0\\
8&7&04&8&4&2688&4&0&0\\
8&3&03&4&2&1349&2&0&0\\
8&1&03&64&11&13101&2&9&0\\
8&9&01&36&6&8648&1&3&2\\
8&2&13&12&2&1612&2&0&0\\
8&4&01&0&0&0&0&0&0
\end{array}
\]

\paragraph{Frame points and traces.}
Construct the graph on the union $B$ of the ten frame lines by Lemma~\ref{r:frame}.
Number $c_{ji}$ by $5j+i$ and the points $r_{ij}$ outside the columns from 25 in lexicographic order of $(i,j)$.
For a subset $D$ of these indices use the integer
\[
 \nu(D)=\sum_{x\in D}2^x .
\]
Write $N(x)$ for the neighbours of $x$ in $B$.
Check every projection from a point of $B$ to a frame line off it.
For each edge $xy$ check that $\{x,y\}\cup(N(x)\cap N(y))$ is a clique.
List these traces without repeats.

In the 41 cases only the ten frame lines have size five.
All other traces on this list have size two or three.
Call them \emph{partial traces}.
For each point $x$ let $h(x)$ be $t+1$ minus the number of listed traces through $x$.
This counts lines with trace $\{x\}$.
For a partial trace or singleton $D$ put
\[
 U(D)= B\diff \bigcup_{x\in D}(\{x\}\cup N(x)).
\]

\paragraph{Initial contact sets.}
We seek the contacts $W\subseteq B$ of points outside $B$.
Order the five columns first and then the five rows, each in index order.
Use these steps.

\begin{enumerate}
\item Choose the first frame line without a contact.
Try each of its points unless some frame line through it already has a contact.
Use numerical order.
Continue recursively until all ten frame lines have one contact each.
\item If $W$ meets a partial trace in at least two points, require the whole trace.
Require all partial traces in $W$ to be pairwise disjoint.
\item Keep the set only if
\[
 |W|-\sum_{D\subseteq W}(|D|-1)\le t+1,
\]
where $D$ runs over partial traces.
\end{enumerate}

The first step gives each choice exactly once.
An edge in $W$ forces the point outside $B$ onto its line.
Two of these lines can only meet there.
Thus step 3 counts the lines from this point to its contacts.
The 41 cases give 39610 initial sets, with 5847 at six and 33763 at eight.

\paragraph{Count equations.}
For each $W$ let $n(W)$ count the exterior points with that set of contacts.
Write $\Zb(T)$ for the exterior count on the right of~\eqref{eq:frame}.
Use
\[
 \sum_{W\supseteq T}n(W)=\Zb(T)
\]
in the order below.
List points in numerical order, unordered pairs lexicographically with smaller point first, and partial traces by $\nu$, least first.
\[
\begin{array}{c|l}
 T& \Zb(T)\\ \hline
 \varnothing &20t+5-|B|\\
 \{x\}&4(t+1)-|N(x)|\\
 \{x,y\}&
 \begin{cases}
  3-|N(x)\cap N(y)| & x\sim y,\\
  t+1-|N(x)\cap N(y)| & x\not\sim y
 \end{cases}\\
 D\cup\{z\}&1\qquad (D\text{ partial},\ z\in U(D))
\end{array}
\]
In the last row order first by $D$, then by $z$.
The first three rows count exterior points by Proposition~\ref{r:traces}.
In the last row project $z$ onto the unique line of $D$.
Its projection lies outside $B$ and gives the sole occurrence of those contacts together.

\paragraph{Test P.}
A set $W$ is \emph{eligible} at $D$ if
\[
 D\subsetneq W,\qquad W\diff D\subseteq U(D).
\]
For a partial trace this holds at exactly the exterior points of its line.
For $D=\{x\}$ the line through the exterior point and $x$ must have singleton trace.
Indeed any further point of the trace belongs to $W$ and sees $x$.
Conversely any other contact adjacent to $x$ lies on that line.

\begin{enumerate}
\item Reject the frame for a negative $h(x)$ or $\Zb(T)$.
Delete each $W$ eligible at a singleton $\{x\}$ with $h(x)=0$.
\item Give each set $W$ the bound $\mu(W)=\min_{T\subseteq W} \Zb(T)$ over its equations.
Delete sets with zero bound.
\item Visit all partial traces in order of $\nu$, then the singletons $\{x\}$ with $h(x)>0$ in order of $x$.
At trace $D$ seek all partitions of $U(D)$ into $5-|D|$ parts $W\diff D$ from current eligible sets.
Reject if there is no partition.
Delete all eligible sets without a partition there before the next visit.
\item Repeat step 3 until a pass deletes no set.
Skip a trace if its eligible list has not changed after its previous test.
\item Reject if any equation has $\sum_{W\supseteq T}\mu(W)<\Zb(T)$ on the sets left.
\end{enumerate}

To form partitions, order the points of $U(D)$ by the number of eligible parts through each.
Break ties by point number.
At the first uncovered point try all parts through it within the uncovered set.
Remove the part and repeat with the same point order.
For the last part look up the entire uncovered set.
Each part specifies its set $W$ uniquely by union with $D$.

The recursion visits each partition once.
On later visits delete precisely the partitions that use a deleted set.
By Corollary~\ref{m:partition} an actual line supplies a partition.
For $h(x)>0$ we require support on just one possible line per eligible set.
We do not require $h(x)$ distinct partitions.
Induction now preserves all actual contact sets.

The count equations give the upper bounds in step 2.
Thus step 5 also preserves every solution.
The first two steps delete no set in these cases.
Eight frames lack a partition at a trace of size two.
Another 14 lack one at a trace of size three.
The last case, $334303$ opposite $334430$ at eight, fails step 5.

\paragraph{Tests F0 and F1.}
System 0 uses just the count equations on the sets left.
System 1 adds variables $p(D,O)$ for all final partitions $O$ at partial traces $D$.
Identify each partition with the set of its choices $W$.
Append equations for each partial trace in order of $\nu$.
In each case the choice equation precedes the equations for eligible
sets $W$, taken in order of $\nu(W)$. The equations are
\[
 \sum_O p(D,O)=1,\qquad
 n(W)+\sum_{O:\, W\notin O}p(D,O)=1.
\]
An actual partial trace has just one line, so take the indicator of its partition.
Every eligible $W$ can occur only on this line and at most once there.
This proves the equations.
There are no extra equations for singletons.

Write the system in the form $A\Zu=\Zb$ with $\Zu\ge0$.
Test F0 or F1 checks a certificate for system 0 or 1, respectively.
An integer vector $\Zy$ with
\[
 A^\top\Zy\ge0,\qquad \Zb^\top\Zy<0
\]
excludes a solution because $\Zb^\top\Zy=\Zu^\top A^\top\Zy$.
The table gives the test, the two codes, the counts before and after P and the dimensions of $A$.
It also gives the least entry of $A^\top\Zy$ and the value of $\Zb^\top\Zy$.
\[
\begin{array}{c|cc|rr|rr|rr}
 & \text{columns} & \text{rows} & \text{before} & \text{after} &
 \#\text{rows} & \#\text{variables} & \min & \text{value} \\ \hline
F0&133454&134424&877&705&1124&705&0&-2\\
F0&134424&134424&894&677&1126&677&1&-635\\
F0&134424&134425&834&686&1091&686&1&-25107\\
F0&134425&134425&778&614&1056&614&1&-1722\\
F0&333333&334334&1356&1168&1424&1168&0&-16665\\
F0&333333&334404&1364&1208&1424&1208&0&-61280\\
F0&333343&334334&1077&918&1310&918&0&-8\\
F0&333343&334404&1098&969&1310&969&0&-1\\
F0&334334&334334&1165&973&1316&973&1&-13923\\
F0&334334&334340&1162&951&1316&951&1&-15456\\
F0&334334&334344&1376&1240&1424&1240&1&-3563\\
F0&334334&334404&1179&954&1316&954&2&-62167\\
F0&334334&334444&1384&1261&1424&1261&1&-6679\\
F0&333333&333333&1583&1514&1532&1514&1&-402\\
F0&333333&333334&1585&1515&1532&1515&1&-9180\\
F1&333333&334344&1611&1547&3224&2526&0&-463243\\
F0&333333&334430&1127&823&1316&823&2&-137219\\
F1&333333&334444&1623&1560&3259&2590&0&-117805\\
\end{array}
\]

The file \texttt{m468/vectors.json} uses the two codes with a hyphen between them for each key.
The field \texttt{level} gives the system number.
The field \texttt{weights} gives the nonzero entries by equation number from zero.
Evaluate every sum by integer arithmetic.
The 18 vectors have 27524 entries, of which 9637 are nonzero.
The largest absolute entry is 67258.

To find certificates without this file, solve
\[
 A^\top(\Zy^+-\Zy^-)\ge0,\qquad
 \Zb^\top(\Zy^+-\Zy^-)\le-1,\qquad \Zy^+,\Zy^-\ge0
\]
over the rationals, for example by the simplex method with Bland's rule.
Minimize the sum of the entries of $\Zy^++\Zy^-$.
Clear denominators of the difference.
The size of the weights need not agree with the table.
We used a numerical search for candidates and exact sums for the proof.

Lemma~\ref{m:four} handles all six cases in the two rows for type 7.
Lemma~\ref{m:single} handles $133454$ opposite $134424$ at both orders.
Lemma~\ref{m:two} handles $333343$ opposite $334334$ or $334404$ at eight.
Thus the proof needs only 16 exclusions by P, 13 by F0 and two by F1.
\subsection{Order \texorpdfstring{$(4,16)$}{(4,16)}. Partitions on five columns}
\label{q:tests}

This test verifies Lemma~\ref{q:partitions}. The directory
\texttt{q416} contains the programs. Lists are indexed from zero
and ordered lexicographically unless specified otherwise.

\paragraph{Input.}
For each of the five codes in Lemma~\ref{q:partitions}, number a point
of $B$ by $5i+a$ for column $i$ and symbol $a$. The residual labels
are $0,1,2$ and the two row labels are $3,4$. In \texttt{frames.py}
use the column cliques and the matchings of Lemma~\ref{r:ten},
extending each matching to fix both row labels.

Use all $10\cdot5^3=1250$ equations of \eqref{q:triple}. Order
triples by the three column indices in increasing order and then
by the three symbols in this order. Among the 270 residual triples
discard both words for each zero target. For each positive target
$b$, list the two words with that residual triple, first with 3
before 4, then with 4 before 3. Substitute $x,b-x$ for the two
multiplicities. This gives one variable per positive residual
triple. Every column word occurs in exactly one such pair or was
discarded at a zero target.

\paragraph{Elimination.}
For each residual match reserve the first variable of target one
whose triple contains that match and no other. Skip a match with
no such variable. Order the reserved variables by first occurrence.
Process the unreserved variables first and then the reserved ones,
using \texttt{profiles.py}.
\begin{enumerate}
\item For each variable choose among unused rows the first one with
smallest nonzero absolute coefficient in its column. If there is
none, mark the variable free.
\item Otherwise swap the chosen row into the first unused position.
To eliminate from any other row multiply it by the pivot coefficient,
subtract its old coefficient times the pivot row, and divide by
the gcd of the new entries including the target. Leave zero rows
unchanged.
\item Check that all unused rows vanish and that each free variable
has target one. Let $D$ be the least common multiple of the absolute
final pivot coefficients. Express $Dx$ for every variable as an
integral affine form in the free bits. Substitute these forms in
all the original equations to check them.
\end{enumerate}
All operations preserve the solutions over the rationals. The
program checks an absolute bound below $2^{30}$ before each
elimination, so the two products and their difference fit in
signed 64-bit integers. The following are the results. The final
column bounds the coefficients of the forms, including constants.
\[
\begin{array}{crrrrr}
\toprule
\text{Type}&\text{Variables}&\text{Pivots}&\text{Free bits}&D&\text{Maximum}\\
\midrule
5&144&130&14&4&20\\
6&135&125&10&15&52\\
7&126&118&8&2&5\\
8&90&90&0&1&2\\
9&180&150&30&6&24\\
\bottomrule
\end{array}
\]

\paragraph{Integral profiles.}
For types 5 to 8 try every assignment of the free bits. Retain it
if every form is divisible by $D$ and lies between zero and $Db$
for its target $b$. This is exactly integrality and nonnegativity
of both multiplicities.

In type 9 exchange of the two rows complements each free bit.
Set the first bit to zero. List the contributions from the next
14 bits, including the constant terms, and separately those from
the last 15 bits. Pair the lists by opposite residues modulo six
in every coordinate. There are 8,880,128 such pairs, of which
126,706 satisfy the bounds. All sums fit in signed 16-bit integers
since $31\cdot52<2^{15}$. Row exchange permutes the
points where the partitions are tested, so we may count both
members of a pair after the tests.

\paragraph{Partitioning the multiset.}
For a point $u$ use as parts the sets $W\setminus\{u\}$ from
words containing $u$ and avoiding $N_B(u)$. To list partitions of
the sixteen available points, choose the least remaining point
and branch on the parts containing it and contained in the remaining
set. Remove the chosen part and repeat. A full partition uses four
different words and is listed once.

For each profile, \texttt{partitions.py} takes the vector of the
multiplicities of these words. Accept the zero vector. Otherwise
pick a positive entry with the fewest available partitions, breaking
ties by word order. A partition is available when all its entries
are positive. Try subtracting one copy of each of its four words
and applying the same rule to the remainder. Accept if any branch
succeeds. This is exhaustive since some partition must cover the
chosen entry. Repetitions of a partition are allowed. Store results
for identical vectors at the same point.

Test the fifteen residual points in numerical order and then the
ten remaining points in numerical order. At type 9 the successive
counts before restoring row exchange are
\[
\begin{array}{rrrrrrrr}
38714&13354&4854&2273&1069&453&313&207\\
126&95&69&48&27&11&0&
\end{array}
\]
This completes the test used in the classification.

\subsection{A second test at order \texorpdfstring{$(4,16)$}{(4,16)}}
\label{q:second}
There is a different way to use the same profiles. It excludes
all five types, including the type 8 profile above, by looking at
the neighbours of a single point off the columns. This gives a
separate check on the conclusion of Theorem~\ref{q:classical}.
It shares the profile computation and does not use the partitions
or the subquadrangle count. We use the notation of
Section~\ref{q:fivecolumns}.

\paragraph{A repeated word.}
Suppose three points $T$ have the same word $A$. They are independent,
since adjacent points have only three common neighbours. Their five
centres $A$ are independent as well, since two adjacent centres
would put $T$ on a line. In a nonclassical quadrangle a fourth
point seeing all of $A$ would contradict Lemma~\ref{q:centres}.

Use $Z=A\cup T$ and $n_x$ as in that lemma. Outside $Z$ let $V_i$
be the set of points with $n_x=i$, and put $h=|V_4|$. The nonzero
weights occur on $V_0,V_3,V_4$ and are $1,1,3$. Hence
\[
 |V_0|+|V_3|+3h=24,\qquad 3|V_3|+12h=60,\qquad |V_0|=4+h.
\]
For $y\in B\setminus A$ put $r=|N_B(y)\cap A|$ and
$d_i=|N_X(y)\cap V_i|$. Since $y$ sees no point of $T$,
\eqref{q:localweight} gives
\begin{equation}\label{q:omit}
 0\le d_0=12-\frac{3r(5-r)}2-d_3-3d_4\le4+h .
\end{equation}
We can read $h,d_3,d_4$ from the profile. Indeed a point outside
$Z$ with at least three contacts in $Z$ has all of them in $A$.
For a point off the columns its contacts with $A$ are the entries
where its word agrees with $A$.

\paragraph{One neighbourhood.}
We now use the second count in Proposition~\ref{r:traces}.
Choose any word $W$ with $n(W)>0$ and a point $x$ with $W_x=W$.
Let $z(V)$ count the neighbours of $x$ off the columns with word $V$.
For every pair of distinct points $u,v\in B$, \eqref{eq:localframe} gives
\begin{equation}\label{q:neighbours}
 \sum_{V\supset\{u,v\}}z(V)
   =N(e)-|W\cap N_B(u)\cap N_B(v)|,\qquad
 0\le z(V)\le n(V),\quad z(V)\in\mathbb Z ,
\end{equation}
where $e$ is the sum of the edge indicator of $uv$ and
$|\{u,v\}\cap W|$. This is just the count of centres of $x,u,v$.
The unknown point $x$ enters the system only through its five
contacts.

\begin{lemma}[computer-assisted]\label{q:exclude}
For each residual table of types 5 to 9, every nonnegative integral
profile satisfying \eqref{q:triple} and the repeated-word test
\eqref{q:omit} has a word of positive multiplicity for which
\eqref{q:neighbours} is infeasible.
\end{lemma}
\begin{proof}
The following table gives the results, with verification details below.
The columns count profiles before and after \eqref{q:omit}, their
orbits under changes of labels, and the representatives for which
a single word gives a contradiction.
\[
\begin{array}{ccrrrr}
\toprule
\text{Type}&\text{Code}&\text{Profiles}&\text{After \eqref{q:omit}}&
 \text{Orbits}&\text{Excluded}\\
\midrule
5&123444&212&62&12&12\\
6&123454&20&10&1&1\\
7&123541&14&6&2&2\\
8&125521&1&1&1&1\\
9&333333&253412&4202&76&76\\
\bottomrule
\end{array}
\]
The same word need not work for different profiles. For each of the
92 representatives it suffices to exhibit one required word and
exclude its neighbourhood by integer bounds.
\end{proof}

\paragraph{The contact test.}
For each word $A$ of multiplicity three, compute the count of
contacts with $A$ for all points. For a column point $y$ it is
$|N_B(y)\cap A|$, and for a word $V$ it is $|V\cap A|$ with
multiplicity $n(V)$. Count those with four contacts to get $h$.
For each $y\in B\setminus A$ count those with three or four
contacts adjacent to $y$, giving $d_3,d_4$ in \eqref{q:omit}.
For a word, adjacency here means $y\in V$. Reject any violation.
All multiplicities in the five lists before this test are at most
three.

\paragraph{Orbits.}
Use the changes of labels of Lemma~\ref{r:ten} preserving the code.
Try all $5!$ column orders and six choices of the root permutation,
extending the resulting maps to the two row labels in either common
order. These changes preserve the graph on $B$, hence all three
tests. Partition the retained profiles into orbits and use the
lexicographically least vector in each. Check that each orbit
is contained in the list and that these orbits partition it.

\paragraph{One word per orbit.}
The file \texttt{witnesses.txt} gives one row per code, followed
on that row by the indices of the words in order of the orbit
representatives. The word order is the order of the two completions
per positive residual triple described above. The verifier
\texttt{check.py} checks the profile and positive multiplicity of
the designated word before constructing \eqref{q:neighbours}
for all $\binom{25}2=300$ pairs. The indices are only choices
of which neighbourhoods to test. They can be found by trying
positive words until one gives an infeasible system.

Start each variable $z(V)$ in $[0,n(V)]$. For a row of target $b$
write $L,H$ for the sums of current lower and upper bounds. If
$b\notin[L,H]$, discard the box. Otherwise replace the interval
$[l,h]$ of each participating variable by
\[
 [\max(l,b-H+h),\ \min(h,b-L+l)].
\]
This keeps precisely the values consistent with that row and
the current bounds on the other variables. Repeat to stability.
A box of singletons then gives a solution. Otherwise choose a
nonsingleton interval and try each of its integers in turn.
Every step either tightens bounds or fixes another variable.
Thus rejection of every branch proves infeasibility.

For reproducibility, \texttt{bounds.cpp} initially queues rows by
increasing length, retaining pair order for ties. A changed interval
queues its incident rows in pair order if absent. For branching,
a row of length at most 60 with $k\ge2$ unfixed variables adds
$\lfloor4096/k^2\rfloor$ to the score of each. Divide the score
by the interval width $h-l$, round down and choose the first
maximum among unfixed variables. Try values in increasing order.
The search visits the following numbers of boxes including the roots.
\[
\begin{array}{c|rrrrr}
 \text{Type}&5&6&7&8&9\\ \hline
 \text{Systems}&12&1&2&1&76\\
 \text{Boxes}&8194&275&2084&27&83541\\
 \text{Largest search}&2517&275&2075&27&3711
\end{array}
\]
All 92 systems are infeasible.
\subsection{The stars at order five}\label{f:branch}

The program \texttt{grid.cpp} tests the unit equations of Section~\ref{f:gridintro}.
First choose a cell with a nonconstant star.
Lemma~\ref{f:multiplicity} permits this choice.
We can name its row and column $\infty$ and order all other rows and columns freely.
The four star lines have arbitrary order.

\paragraph{Indices.}
Use the letters $0,1,2,3,4$ of $\fld_5$ in this order.
Number the $120$ permutations from zero in lexicographic order of image lists.
Each \emph{factorization} is a partition into five permutations of the interior.
List all tuples of permutation numbers $p_0<p_1<p_2<p_3<p_4$ with pairwise disjoint cell sets.
Number these $1344$ tuples from zero in lexicographic order.

The group of order $2(5!)^2$ permits all row and column permutations and transposition.
The two orbits of Lemma~\ref{m:square} stay distinct because transposition preserves the cyclic orbit.
For representatives $0,14$ apply the whole group, sort each image and record all maps back to the representative.
The factorizations $14$ and $1298$ are $T$ and $S$ respectively.

\paragraph{The four factorizations.}
Call two factorizations compatible if distinct permutations from them have at most two common interior cells.
All the permutations already agree at $p$.
Thus Lemma~\ref{f:multiplicity} requires compatibility.
\begin{enumerate}
\item If a noncyclic factorization occurs, put one first and change its index to $0$ by the group action.
Allow all compatible factorizations in the pool for the other three positions.
\item Otherwise put a cyclic factorization first and change its index to $14$.
Use only compatible cyclic choices in the pool.
\item In each case try all triples $i\le j\le k$ from the pool.
Require compatibility between each two members.
Count these triples before removal of the constant star.
\item Delete the constant star.
Keep a triple if it is least under the stabilizer of the first factorization.
Sort the three indices after each map.
\item Discard multiplicity three among the $20$ permutations.
For each ordered pair of distinct permutations apply the inequality in Lemma~\ref{f:multiplicity}.
Include $p$ in the number of agreements.
\end{enumerate}
The orbit tests only choose names.
Several first choices can represent the same star.
Each actual nonconstant star has a representative.
The last column gives the cases after the inequality.
\[
\begin{array}{c|rr|rr|rrr}
\text{First}&\text{Orbit}&\text{Stabilizer}&\text{Pool}&\text{Triples}&
 \text{Least}&\text{No triple copy}&\text{Cases}\\ \hline
0&1200&24&156&34584&1715&1195&42\\
14&144&200&74&64840&445&370&47
\end{array}
\]

\paragraph{Candidates for distant points.}
For each case take all $120$ permutations $\pi$ of $I$ and all $i\in I$.
Replace $(i,\pi(i))$ by $(i,\infty),(\infty,\pi(i))$.
This gives all $600$ sets of six cells for a distant point exactly once.
The border indices recover the deleted cell.

For each star permutation of multiplicity $r$, count its $k$ common cells with this set.
If $k\ge2$, require $k+r\le4$.
This leaves $20620$ sets over the $42$ cases and $22700$ over the $47$ cases.
For each set try all $24$ orders $g_0,g_1,g_2,g_3$ of its interior cells.
For each $b$ require that exactly one of the six cells belongs to the permutation of $y(b,g_b)$.
This gives the candidates for the unit equations.

\paragraph{Exact cover.}
Use integer representatives $0$ to $4$ to number the cells.
Number the interior cells by $5u+v$ at $(u,v)$.
Number $(i,\infty),(\infty,j),p$ by $25+i,30+j,35$ respectively.
Number the star points by $36+5b+d$ for factor $d$ in the sorted tuple at $L_b$.
Here $b,d$ start at zero.
Order the equations first by $b$, then by $g$, then by the required cell or star point.

\begin{enumerate}
\item Start with all candidates available.
If some equation has no candidate, reject the case before recursion.
\item At each call scan the uncovered equations in order.
Stop at the first equation with zero or one available candidate.
Otherwise take the first with the fewest choices.
If no equation remains, record the solution and return.
\item For each available candidate of the selected equation, cover its $32$ equations.
Remove all candidates that use any of them.
Recur and then restore the previous state.
If no candidate is available, return without a solution.
\end{enumerate}
Each solution contains exactly one choice at each branch.
Thus the search exhausts the solutions.
The counts of calls include the initial calls after the test for an empty equation.
\[
\begin{array}{c|rrrrrr}
\text{First}&\text{Cases}&\text{Candidates}&\text{Empty cases}&
  \text{Searches}&\text{Calls}&\text{Solutions}\\ \hline
0&42&30571&31&11&58&0\\
14&47&35296&31&16&428&4
\end{array}
\]
Only $(14,14,1298,1298)$ succeeds.
It gives $1400$ candidates and takes $301$ calls.
Thus the other $88$ cases require $185$ calls.
This proves the finite assertion of Lemma~\ref{f:stars}.

\paragraph{Check of the border.}
Lemma~\ref{f:border} deals with the successful star by hand.
We include the extra check in the program.
Use the $12$ grid lines, the four star lines and the $100$ lines from the unit equations.
For each border cell take the $20$ distant points that see it.
Join two of them if they meet both conditions.
\begin{itemize}
\item Their sets of six grid contacts and four star points intersect just at this cell.
\item They have no common neighbour on the $116$ known lines.
\end{itemize}
Indeed two points on a new border line cannot share another contact.
Any common neighbour from known lines must lie on the new line by unique projection.
Then two distinct lines share two points, contrary to the axioms.

Reject if any vertex has degree less than four.
In two solutions a degree is zero.
In each other solution check that every graph is four disjoint $5$-cliques.
Add each clique and its border cell to the line set.
Both completions give $156$ lines.

Check that each point pair occurs at most once and each line has six points.
Check that each point lies on six lines and sees exactly one point on every other line.
Exchange the first two star lines by correspondence of equal permutations.
Fix the other star points and all cells.
Identify distant points by the images of their ten contacts.
Check that this gives a bijection that carries one line set to the other.

\subsection{The four sheets on six columns}\label{f:enumerate}

Two programs verify Lemma~\ref{f:109}. They use the same codes
and inequalities but construct the tables differently.
Write $t(i,j)$ for projection from column $i$ to column $j$ on the labels $0,1,2,3$.
Put $t(i,i)=1$ and $t(j,i)=t(i,j)^{-1}$.
Transport from column zero, so $t(0,j)=1$.
Code the $24$ permutations by $\mathtt{a},\ldots,\mathtt{x}$ in lexicographic order of their image lists.
Append $t(1,k),\ldots,t(k-1,k)$ for $k=2,\ldots,5$ in turn.

\paragraph{Canonical codes.}
For $m$ columns use all orders $i_0,\ldots,i_{m-1}$ and all $h\in S_4$.
The new entry in position $jk$ is
\[
 h^{-1}t(i_k,i_0)t(i_j,i_k)t(i_0,i_j)h.
\]
Indeed $t(i_0,i_j)h$ sends a new label in column $j$ to its old label.
These maps account for every choice of labels compatible with transport.
Take the least code.

Any choice of order and labels on the first columns extends to the whole table.
Thus each prefix that ends at a column must also be least.
If $d$ changes preserve the code, the number of normalized tables in its orbit is $24m!/d$.
Indeed every image admits exactly $d$ changes from the original table, by composition with a fixed change.
Here we count actual bijections of the labelled columns.

\paragraph{Partitioning the old columns.}
In \texttt{columns.cpp} start with two columns and one matching.
On a representative with $m$ columns try all $4^m$ sets $S$ with
one vertex per column. For each $x\in S$ with a neighbour in $S$,
test \eqref{eq:complete-block} with the least such neighbour.
Order the new vertices by their mates in column zero. Choose
pairwise disjoint passing sets for the first three. Their complement
has one point in each column. Require it to pass for the fourth.
By Lemma~\ref{r:extension} this gives every possible extension once.

Up to five columns retain one representative for each least code
by trying all $24m!$ changes on $m$ columns. At six columns test
the inequalities below before computing the least code. The program
tests \eqref{eq:f55-three} at every ordered pair directly, omitting
the weaker preliminary test on triples. In the labelled counts
each extension has weight the orbit size of its prefix. Indeed a
change of names of the prefix extends by transport to the new column.
Use 64-bit integers for the totals.
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{\text{Before inequalities}}&
   \multicolumn{2}{c}{\text{Retained}}\\
 \text{Columns}&\text{Extensions}&\text{Labelled}&\text{Labelled}&\text{Least codes}\\ \hline
3&24&24&24&5\\
4&845&4368&4368&34\\
5&26895&3109424&3109424&1543\\
6&2214452&4209215216&570303&109
\end{array}
\]

\paragraph{Extending the matchings.}
The second program \texttt{tables.cpp} builds the same list by
permutations. On four columns try all $24^3$ normalized tables.
Reject if one vertex per column gives exactly five edges. A diamond
must use four columns since vertices in one column have no common
neighbour. Store the least code and all changes attaining it for
each passing table.

Starting with the $34$ least codes, append columns five and six,
trying all $24$ choices for each new matching. Test each four-column
subset as soon as its last entry is available. At each size keep
only the least codes. To compare, try every four-column subset in
the first four positions. A smaller least prefix rejects the table.
For each tie try every change attaining the prefix and every order
of the remaining columns. A smaller full code rejects the table.
Otherwise count the changes preserving the code. For transport on
a subset with least index $i$ and new root $j$ compose its stored
$h$ with $t(i,j)$ on the left. This converts its labels to those
of the whole table.

The extension and labelled counts agree in both programs on five
and six columns. The second also counts all $253690$ least codes
at six columns before the inequalities, and checks the labelled
totals by summing the orbit sizes.

\paragraph{The tests on six columns.}
We give the order of the tests in \texttt{tables.cpp}.
Take each edge and all common neighbours to form a block.
Remove duplicates.
For $x$ set $d(x)$ equal to five minus the number of blocks through $x$.
Use the next tests in order.
\begin{enumerate}
\item Reject a block of size greater than four.
\item Reject an identity return on any triangle of columns.
\item For each $y$ count the blocks of size three that miss its column and avoid $N_X(y)$.
Require at most $5d(y)$.
\item Take every nonadjacent pair $x,y$ in distinct columns.
For each endpoint list the sizes of the blocks through it remote from the other endpoint.
Include $d(x)$ entries of size one at $x$ and $d(y)$ at $y$.
Sort one list up and the other down.
Require each pair of sizes to have sum at most four.
\item For each such pair $x,y$ count the edges in the graph $Y(x,y)$ of Lemma~\ref{f:remote}.
Require \eqref{eq:f55-two}.
\end{enumerate}
The two lists have length $n(x,y)$ by the column and diamond conditions.
A block of size four projects onto all labels in each absent column.
Thus each list has maximum entry at most three.
The test on opposite orders pairs each three with a one exactly when \eqref{eq:f55-three} holds in both directions.
The previous bound $5d(y)$ then follows by summation.
We give the separate counts to specify the order of the tests.
\[
\begin{array}{l|rrr}
\text{Test}&\text{Orbits lost}&\text{Labelled tables lost}&\text{Orbits left}\\ \hline
\text{Block size}&9&11207&253681\\
\text{Identity}&8069&119701200&245612\\
\text{Remote triples}&240196&4023160560&5416\\
\text{Opposite orders}&2398&38096640&3018\\
\text{Edges}&2909&27675306&109
\end{array}
\]
The programs agree on all $109$ least codes and their individual
orbit sizes. The second program also counts admissible prefixes after exclusion of both identity returns and cliques of size five.
At four, five and six columns the counts are $30,1457,245612$, respectively.
It uses the full lists before these two tests to extend the prefixes.

\subsection{Capacities and exchange of pairs}\label{f:reverse}

The program \texttt{reversal.py} reads the $109$ least codes.
We specify the two tests of Lemmas~\ref{f:35} and~\ref{f:5}.

\paragraph{Fit of an option.}
Use the $195$ pair counts of Section~\ref{f:cap}.
Each contact set contributes one to the count for its absent pair.
It also contributes one for each nonadjacent pair that it contains.
All other contributions vanish.
Subtract the contributions of the blocks of size three and four with the stated multiplicities.

For each block of size two, order its free points first by column and then by label.
Pair the least unused point with each unused point in another column in turn.
Recur on the unused points until all have mates.
Test the four pairs of each partition against the blocks of size greater than two.

Next compute each $u(e,o)$ by addition over all four contact sets $L\cup\{x,y\}$ of the option $o$.
Use weight one for that set if $\{x,y\}$ is a block and weight two otherwise.
Multiply all its contributions by this weight.
The option fits individually if $u(e,o)\le 2r(e)$ for every count.
The totals over the $109$ tables are
\[
\begin{array}{lr}
\text{Blocks of size two}&3117\\
\text{Partitions}&187020\\
\text{Options after the test on larger blocks}&125056\\
\text{Options that fit individually}&114828
\end{array}
\]

Write $U(L)$ for the current options at each block $L$ of size two.
Reject negative capacities and empty sets $U(L)$.
For each count compute
\[
 m(e,L)=\min_{o\in U(L)}u(e,o),\qquad
 v(e)=2r(e)-\sum_L m(e,L).
\]
Reject if some $v(e)<0$.
Delete an option $o\in U(L)$ if either condition holds.
\begin{itemize}
\item A shared set $L\cup M$ in $o$ occurs in no option of $U(M)$.
\item Some count has $u(e,o)>v(e)+m(e,L)$.
\end{itemize}
Use the sets at the start of the round for both tests.
Repeat to stability and reject if a set becomes empty.
The actual option at $M$ must support its shared sets.
The other actual options contribute at least the sum of their minima.
Thus each round preserves all actual choices.
There remain $35$ tables with $12610$ options.

\paragraph{The test in both directions.}
For each table use all $15$ choices of $Q$.
Number the four extra rows by $0,1,2,3$ at the first column of $Q$.
Number the four extra columns from zero in order of column index.
Make a list $A$ of four known column decorations and a list $B$ of four sets of possible row decorations.
For each row use the next rule.
\begin{itemize}
\item If the row meets extra columns, give it the single decoration of their indices.
\item Otherwise take all options at its block.
For each option put the four absent pairs in order, with repetitions, on the extra column indices.
This multiset is its decoration.
\end{itemize}
Encode a decoration with loops by its nonempty fixed set,
and all others by their multiset of pairs.
Permutations act on the indices of a set or both ends of each edge of a multiset.

Take every current table and pair for an opposite description $(A',B')$.
Include the original table.
Try each bijection $g$ from opposite rows to original columns and each bijection $h$ from opposite columns to original rows.
For each $b,k$ we require
\[
   A(g(b))\in h(B'(b)),\qquad
   g(A'(k))\in B(h(k)).
\]
Here a bijection acts on each decoration in a set of choices.
The two orders of either initial pair give inverse permutations up to labels.
Inversion preserves each decoration.
Thus the $24^2$ choices cover every identification.

To index this test, store each tuple $D$ with its tuple $E$ of sets, where
\[
 D(h(k))=g(A'(k)),\qquad E(g(b))=h(B'(b)).
\]
For the original description try each $D$ in $\prod_b B(b)$.
Keep $D$ if some stored $E$ for this key has $A(k)\in E(k)$ for every $k$.
Repeated keys and values need only one copy.

Reject a table if some $Q$ has no such tuple.
Each block of size two specifies a unique $Q$ and one extra row.
Delete an option if no retained tuple for $Q$ gives its decoration there.
An actual opposite pair supplies both tests with its real options.
Thus no deletion loses an actual option.

Use all descriptions at the start of a round.
After all deletions repeat the capacity test to stability, then repeat the exchange.
Stop when neither count changes because the sets only decrease.
The counts before each exchange are
\[
\begin{array}{c|rrrrrrrrr}
\text{Round}&0&1&2&3&4&5&6&7&8\\ \hline
\text{Tables}&35&31&26&23&19&18&16&6&5\\
\text{Options}&12610&9137&7434&6479&6060&5714&4670&2236&1696
\end{array}
\]
The nine rounds give $1546560$ orders before removal of duplicates.
The five codes in Lemma~\ref{f:5} retain $576,576,324,40,180$ options in that order.

\subsection{Checks on examples}\label{test:control}
We use the five examples to check parts of the tests.
These checks play no role in the exclusions.
The program \texttt{controls.py} constructs their lines from the forms of Proposition~\ref{g:models}, duality and the formula of Proposition~\ref{m:AS}.
For each example it checks point and line counts, pencil sizes, degrees and projection from every point off every line.

\begin{itemize}
\item For $W(5)$ take a skew pair and transport from the first column.
Try the 24 orders of the initial labels until the code equals $\mathtt{hhhhhhhhhh}$.
This code occurs in the list of 109.
The capacity and exchange tests with this table alone retain the actual choices for all 60 blocks among 180 options.
\item In the dual $Q(4,5)$ take two skew rows and complete the grid by their span.
The exterior points give 60 permutations twice each.
Fix a cell and permute the other rows and columns to give $T,T,S,S$ at that cell.
Order each pair of equal copies both ways.
The sets of 100 descriptions give each of the two successful completions twice.
\item In $\mathrm{AS}(5)$ take the grid $y=0$.
All 25 stars are constant.
At each cell we check the partitions on 80 lines from star points to interior cells.
We also check the 40 lines off the grid.
\item Take one frame from each of the four orbits below for $\mathrm{AS}(5)$ and one for $H(4,4)$.
Keep the actual contact sets and the actual partitions on partial traces.
All survive P and satisfy both systems with their actual counts.
The frame codes and numbers of points outside the frames are
\[
\begin{array}{c|cc|r}
 t&\text{columns}&\text{rows}&\text{points}\\ \hline
 6&000000&000000&100\\
 6&034430&111111&94\\
 6&034434&111111&94\\
 6&334303&334430&91\\
 8&125521&125521&134
\end{array}
\]
\item In $Q^-(5,4)$ start with a triad, its centres and their
common neighbours. This gives a $K_{5,5}$. Check
\eqref{eq:contactweight} on all 32 subsets of one side, keeping
the other side fixed. On five columns of a full grid, the actual
counts satisfy the 1250 equations of \eqref{q:triple}. For every
one of the 300 exterior points the actual neighbourhood satisfies
the 300 pair equations of \eqref{q:neighbours}.
\end{itemize}

The examples do not exercise all cases.
In particular the frame orbits at six lie outside the schedule.
We have no positive control for a grid at eight or for a nonclassical table at sixteen.
\fi
\ifproofextract\Needspace{.34\textheight}\fi

\end{document}